\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,amsmath,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{tikz}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdfauthor={David Ganz},
  pdftitle={Geometric domination in lattice grids: the order n\textasciicircum(2/3), higher dimensions, lattice polygons, multiple domination and related collinearity problems},
  pdfsubject={Discrete geometry},
  pdfkeywords={geometric dominating set, lattice points, collinear points, no-three-in-line problem, Erdos-Purdy problem}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\newtheorem{problem}[theorem]{Problem}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\D}{\mathrm{D}}
\newcommand{\Dk}[1]{\mathrm{D}^{(#1)}}
\newcommand{\abs}[1]{\left\lvert #1\right\rvert}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cone}{\operatorname{cone}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\area}{\operatorname{area}}

\begin{document}

\title[Geometric domination in lattice grids]{Geometric domination in lattice grids: the order $n^{2/3}$, higher dimensions, lattice polygons, multiple domination and related collinearity problems}

\author{David Ganz}
\thanks{ORCID: \href{https://orcid.org/0009-0007-5800-6981}{0009-0007-5800-6981}.}


\begin{abstract}
A subset $S$ of a finite point set $X\subset\R^d$ \emph{geometrically dominates} $X$ if every point of $X$ lies in $S$ or on a line through two distinct points of $S$. For the $n\times n$ grid, Erd\H{o}s and Purdy asked for the order of magnitude of the smallest dominating set. Alon proved in 1991 that the minimum $t(n,d)$ for the cube $[n]^d$ satisfies $c_1 n^{d(d-1)/(2d-1)}\le t(n,d)\le c_2n^{d(d-1)/(2d-1)}\log n$, and asked whether the logarithmic factor is necessary. We show that it is not for $d=2$ and $d=3$: explicit constructions give $t(n,2)\le 1100\,n^{2/3}$ and $t(n,3)\le 4\cdot 10^{12}\,n^{6/5}$, so that $t(n,2)=\Theta(n^{2/3})$ and $t(n,3)=\Theta(n^{6/5})$. The constructions combine the sublattice $(m\Z)^d$ with a pigeonhole lemma that produces, through every lattice point, a short direction along which the sublattice is met in a single residue class, together with a recursion near the boundary. We extend the method to rectangular grids, where the minimum is $\Theta(\min\{a,(ab)^{1/3}\})$ for the $a\times b$ grid with $a\le b$; to the lattice points of the dilates $nP$ of an arbitrary convex lattice polygon $P$, where it is $\Theta_P(n^{2/3})$ (using unimodular subdivisions of the vertex cones), with explicit constants for the triangular grid; and to $k$-fold domination, where every point outside $S$ must lie on a line containing $k$ points of $S$, where the minimum is $\Theta(k^{4/3}n^{2/3})$, the lower bound coming from the Szemer\'edi--Trotter theorem. Consequently every maximal subset of the $n\times n$ grid with no $k+1$ points on a line has at least $k^{4/3}n^{2/3}/384$ points, and allowing the dominating points to lie anywhere in the plane changes the answer for the grid by at most a constant factor, which answers a question of Aichholzer, Eppstein and Hainzl. We also prove three related results on collinearity in lattice sets: the bound $k(2n+d-1)/(d+1)$ for subsets of the lattice simplex with $n$ points on each edge meeting every hyperplane parallel to a facet in at most $k$ points (in particular $\lfloor(4n+2)/3\rfloor$ for no-three-in-line subsets of the triangular array with $n$ points per side); a supersaturation theorem without logarithmic losses for collinear $k$-tuples in $[n]^d$, which shows that a recent construction of Roche-Newton is optimal up to a constant factor; and the order of magnitude $n^{d/2}$ for subsets of $[n]^d$, $d\ge3$, containing no non-degenerate parallelogram. Counting directions exactly, we show that $\liminf t(n,2)/n^{2/3}\ge(\pi^2/12)^{1/3}$, and more generally $\liminf t(n,d)/n^{d(d-1)/(2d-1)}\ge\kappa_d$ with an explicit $\kappa_d\to1$. For thin rectangles the trivial construction is exactly optimal: the $a\times b$ grid has domination number $2a$ whenever $b\ge\max\{2,2a^2-4a+1\}$. Exact values of the domination numbers of small grids, triangles, rectangles, hexagonal arrays and cubes, and of the largest no-three-in-line subsets of small triangular arrays, are computed with SAT and integer programming solvers and tabulated.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Geometric domination}
Let $X\subset\R^d$ be a finite set of points. We say that a subset $S\subseteq X$ \emph{dominates} a point $p\in X$ if $p\in S$ or $p$ is collinear with two distinct points of $S$, and that $S$ is a \emph{(geometric) dominating set} of $X$ if it dominates every point of $X$. The \emph{geometric domination number} $\D(X)$ is the smallest size of a dominating set of $X$. Equivalently, if $\abs{X}\ge2$, then $\D(X)$ is the smallest size of a set $S\subseteq X$ such that the lines determined by $S$, that is, the lines containing at least two points of $S$, cover $X$. For the $n\times n$ grid $G_n=[n]^2$, where $[n]=\{1,\dots,n\}$, we write $\D_n=\D(G_n)$, and for the $d$-dimensional cube we write $\D_d(n)=\D([n]^d)$.

The problem of estimating $\D_n$ was raised by Erd\H{o}s and Purdy; it is recorded in Guy's collection of unsolved problems \cite{Guy1981} (see also the discussion of collinearity problems in \cite{Guy2004,BrassMoserPach2005,Eppstein2018}). They observed that $\D_n\ge c\,n^{2/3}$ and asked whether $\D_n=o(n)$; note that two adjacent columns form a dominating set, so $\D_n\le 2n$. In 1991 Alon \cite{Alon1991} answered this question. Writing $t(n,d)$ for the minimum number of points of $[n]^d$ whose determined lines cover $[n]^d$ (so $t(n,d)=\D_d(n)$ for $n\ge2$), he proved that for every $d\ge2$ there are constants $c_1(d),c_2(d)>0$ with
\begin{equation}\label{eq:alon}
c_1 n^{d(d-1)/(2d-1)}\;\le\; t(n,d)\;\le\; c_2\, n^{d(d-1)/(2d-1)}\log n\qquad(n\ge2).
\end{equation}
The lower bound is a counting argument. The upper bound combines a Dirichlet-type simultaneous approximation lemma with a random choice of $O(\log n)$ small cubes, and the factor $\log n$ is the cost of a union bound over the $n^d$ points of the grid. Alon closed his paper with the remark that ``it would be interesting to decide if the $\log n$ factor in the upper bound in Theorem~1.1 is necessary'' \cite[end of Section~3]{Alon1991}.

The same problem was later considered independently, as a minimum version of the classical no-three-in-line problem, by Aichholzer, Eppstein and Hainzl \cite{AEH2023}. The no-three-in-line problem goes back to Dudeney \cite{Dudeney1917} and asks for the largest subset of $G_n$ with no three collinear points. Its minimum counterpart had appeared even earlier: Adena, Holton and Kelly \cite{AdenaHoltonKelly1974} and Gardner \cite{Gardner1976} asked for the smallest \emph{maximal} set without three points on a line, that is, the smallest set in general position such that adding any further grid point creates a collinear triple. Such a set is exactly a dominating set in general position, and Aichholzer, Eppstein and Hainzl called the smallest size of such a set the \emph{independent domination number} $I_n\ge\D_n$. They gave a new proof of the lower bound $\D_n=\Omega(n^{2/3})$, constructed dominating sets of size $2\lceil n/2\rceil$ for every $n\ge3$, computed $I_n$ for $n\le12$ and gave upper bounds for larger $n$, and studied the analogous problem on the discrete torus. A version with only horizontal, vertical and diagonal lines was solved by Cooper, Pikhurko, Schmitt and Warrington \cite{CooperPikhurkoSchmittWarrington2014}, and computational upper bounds for $\D_n$ with $n$ up to $111$ were given by Mathar \cite{Mathar2008} and, with Monte Carlo tree search, by Zhang, Zhuang, Wang and Kaplan \cite{ZhangZhuangWangKaplan2026}; the last paper also surveys the state of the art and lists Alon's bound $O(n^{2/3}\log n)$ as the best asymptotic upper bound. The problem is a geometric relative of the classical domination problems for chessboard graphs, such as the queens domination problem \cite{Cockayne1990,OstergardWeakley2001,Watkins2004}.

\subsection{Main results on domination}
Our first result shows that Alon's logarithm can be removed in the plane.

\begin{mainthm}[square grid]\label{thm:A}
For every $n\ge1$,
\[
\tfrac14\,n^{2/3}\;<\;\D_n\;\le\;1100\,n^{2/3}.
\]
Moreover, if $\D^*_n$ denotes the smallest size of a set $S\subset\R^2$, not necessarily contained in $G_n$, such that every point of $G_n$ lies in $S$ or on a line through two points of $S$, then $\tfrac14 n^{2/3}<\D^*_n\le\D_n$.
\end{mainthm}

The second statement answers the question of Aichholzer, Eppstein and Hainzl \cite[Section~6]{AEH2023} of how much dominating sets can be improved if their points may lie outside the grid: by at most a constant factor. The constant $1100$ can be lowered to $400$ by using a sharper form of Bertrand's postulate (Remark~\ref{rem:nagura}); we have not tried to optimise the constants beyond that. The lower bound is the Erd\H{o}s--Purdy counting argument; we include a short proof with an explicit constant. Counting the directions exactly gives the asymptotic form $\liminf_n\D^*_n/n^{2/3}\ge(\pi^2/12)^{1/3}\approx0.937$ (Proposition~\ref{prop:asymlower}), so the constants in Theorem~\ref{thm:A} are within a factor of about $1200$ of each other for large $n$, and within a factor of about $290$ if the sharper constant $272$ of Remark~\ref{rem:nagura} is used.

In three dimensions we again remove the logarithm, and in every dimension we give a short proof of the lower bound in \eqref{eq:alon} with an explicit constant.

\begin{mainthm}[cubes]\label{thm:B}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all $d\ge2$ and $n\ge1$,
\[
\D_d(n)\;\ge\;\Bigl(\frac{n^{d-1}}{d\,6^{d-1}+1}\Bigr)^{d/(2d-1)};\qquad\text{in particular}\quad \D_3(n)\ge \tfrac1{17}\,n^{6/5}.
\]
\item For all $n\ge1$, $\D_3(n)\le 4\cdot10^{12}\,n^{6/5}$. Hence $\D_3(n)=t(n,3)=\Theta(n^{6/5})$.
\end{enumerate}
\end{mainthm}

For $d\ge4$ the question of Alon remains open; in Section~\ref{sec:cube} we explain where our argument breaks down.

The method is flexible enough to handle other shapes. For rectangles we find a phase transition at $b\approx a^2$.

\begin{mainthm}[rectangular grids]\label{thm:C}
For integers $1\le a\le b$ let $\D(a,b)$ be the geometric domination number of $[a]\times[b]$. Then
\[
\min\Bigl\{\frac a7,\frac{(ab)^{1/3}}4\Bigr\}\;\le\;\D(a,b)\;\le\;\min\bigl\{2a,\;8670\,(ab)^{1/3}\bigr\}.
\]
In particular $\D(a,b)=\Theta((ab)^{1/3})$ for $a\le b\le a^2$ and $\D(a,b)=\Theta(a)$ for $b\ge a^2$.
\end{mainthm}

A \emph{convex lattice polygon} is the convex hull of finitely many points of $\Z^2$ with nonempty interior. For such a polygon $P$ and $n\ge1$ we consider the set $nP\cap\Z^2$ of lattice points of the dilate $nP$. For example, if $P$ is the unit square then $nP\cap\Z^2$ is a translate of $G_{n+1}$, and if $P=\conv\{(0,0),(1,0),(0,1)\}$ then $nP\cap\Z^2$ is an affine image of the triangular array of points of the triangular lattice with $n+1$ points on each side.

\begin{mainthm}[lattice polygons]\label{thm:D}
For every convex lattice polygon $P$ there are constants $c_P,C_P>0$ such that
\[
c_P\, n^{2/3}\;\le\;\D(nP\cap\Z^2)\;\le\;C_P\, n^{2/3}\qquad\text{for all }n\ge1.
\]
For the triangle $\Delta_n=\{(x,y)\in\Z^2:x\ge1,\ y\ge1,\ x+y\le n+1\}$ with $n$ points on each side,
\[
\tfrac16\,n^{2/3}\;\le\;\D(\Delta_n)\;\le\;1000\,n^{2/3}\qquad(n\ge1).
\]
\end{mainthm}

The proof of Theorem~\ref{thm:D} reduces the neighbourhoods of the vertices of $nP$ to square grids by means of a unimodular subdivision of each vertex cone, in the spirit of the resolution of toric surface singularities \cite{Fulton1993}.

Next we consider multiple domination. For $k\ge2$ we say that $S\subseteq X$ \emph{$k$-dominates} $X$ if every point of $X\setminus S$ lies on a line containing at least $k$ points of $S$; let $\Dk{k}(X)$ be the smallest size of such a set and $\Dk{k}_n=\Dk{k}(G_n)$. Thus $\Dk2_n=\D_n$.

\begin{mainthm}[multiple domination]\label{thm:E}
For all integers $2\le k\le n$,
\[
\frac{1}{384}\,k^{4/3}n^{2/3}\;\le\;\Dk{k}_n\;\le\;440\,k^{4/3}n^{2/3}.
\]
The upper bound holds for all $n\ge1$ and $k\ge2$.
\end{mainthm}

The exponent of $k$ is $4/3$ rather than $1$: the naive count, which uses only that $s$ points determine at most $s^2/k^2$ lines with $k$ of them, gives a lower bound of order $kn^{2/3}$, and the improvement comes from the Szemer\'edi--Trotter bound $O(s^2/k^3+s/k)$ on the number of $k$-rich lines \cite{SzemerediTrotter1983,Szekely1997}. A maximal set with no $k+1$ points on a line is $k$-dominating, so we obtain the following consequence for the greedy, or adversarial, version of the no-$(k+1)$-in-line problem, whose case $k=2$ is the problem of Adena, Holton, Kelly and Gardner.

\begin{corollary}\label{cor:maximal}
For $2\le k\le n$, every maximal subset of $G_n$ with no $k+1$ points on a line has at least $k^{4/3}n^{2/3}/384$ points.
\end{corollary}

In contrast, the largest subsets of $G_n$ with no $k+1$ points on a line have exactly $kn$ points for every fixed $k\ge3$ and large $n$, by a recent theorem of Ghosal, Goenka, Grebennikov, Keevash, Kwan and Pham \cite{GhosalEtAl2026}; see also \cite{KovacsNagySzabo2025,KovacsNagySzabo2026,GrebennikovKwan2025,Lefmann2008,BrassKnauer2003}.

\subsection{The method}
All our upper bounds rest on one simple observation. Let $m$ be a prime and let $L_m=(m\Z)^d$. A pigeonhole argument in the quotient $\Z^d/\Lambda$ by a suitable sublattice $\Lambda$ of index $m^{d-1}$ shows (Lemma~\ref{lem:short}) that through every lattice point $Q$ there is a primitive direction $v$ with $\norm{v}_\infty\le m^{(d-1)/d}$ such that the points $Q+tv$, $t\in\Z$, lie in $L_m$ exactly for $t$ in one residue class modulo $m$. Hence, if the chord of the grid through $Q$ in direction $v$ has parameter length at least $2m$, then $Q$ is collinear with two points of $L_m\cap[n]^d$ (or belongs to it). The chord is short only if $Q$ is close to two facets of the grid, so the sublattice dominates everything except a neighbourhood of the codimension-two skeleton, and we treat this neighbourhood recursively. Choosing $m\approx n^{d/(2d-1)}$ makes $\abs{L_m\cap[n]^d}\approx n^{d(d-1)/(2d-1)}$, which is the order of Alon's lower bound. For $d=2$ the exceptional set consists of four corner squares and the recursion is immediate. For $d=3$ it consists of twelve prisms, each of which can be cut into cubes of a smaller scale. For $d\ge4$ the exceptional set is too large to be cut into cubes economically; see Remark~\ref{rem:dge4}.

Alon's lemma \cite[Lemma~3.1]{Alon1991} also produces short directions by Dirichlet's approximation argument, but around a randomly chosen centre, which is why a union bound over all grid points is needed. In our approach the arithmetic structure of the sublattice $L_m$ provides the second point on every line for free, and no randomness is used.

\subsection{Related collinearity problems}
We also prove three results on collinear points in lattice sets which use similar counting ideas.

\emph{No-three-in-line in lattice simplices.} For the square grid the trivial bound $2n$ for the no-three-in-line problem is attained for all $n\le46$ and $n\in\{48,50,52\}$ by the computations of Flammenkamp \cite{Flammenkamp1992,Flammenkamp1998}, extended by Prellberg \cite{Prellberg2027} and others, while the best general lower bound is $(3/2-o(1))n$ by Hall, Jackson, Sudbery and Wild \cite{HallJacksonSudberyWild1975}, improving an earlier construction of Erd\H{o}s reported by Roth \cite{Roth1951}. Guy and Kelly \cite{GuyKelly1968} gave a probabilistic heuristic suggesting that the true maximum is smaller than $2n$ for large $n$; see \cite{Voutier2026,Kamenetsky2026,Kudriashov2026,PrellbergWavefront,PrellbergCheckerboard} for recent work, \cite{PorWood2007,Usta2026} for three dimensions, \cite{FowlerGrootPandyaSnapp2012,MisiakEtAl2016,Skotnica2019,KuWong2018} for tori and \cite{NagyNagyWoodroofe2023,Ghosal2026extensible,Korsky2026extensible,GabrielEtAl2026} for the extensible version. For the triangular array with $n$ points on each side, the trivial row bound is $2n-1$. Section~\ref{sec:simplex} proves the following stronger bound, which holds more generally for lattice simplices.

\begin{mainthm}[lattice simplices]\label{thm:F}
Let $d\ge1$, $k\ge1$, $n\ge1$, and let $\Delta(n,d)=\{x\in\Z_{\ge0}^{d+1}:x_1+\dots+x_{d+1}=n-1\}$ be the lattice simplex with $n$ points on each edge. If $S\subseteq\Delta(n,d)$ meets every hyperplane $\{x_i=c\}$ in at most $k$ points, then
\[
\abs{S}\le \frac{k(2n+d-1)}{d+1}.
\]
In particular, a subset of the triangular array with $n$ points on each side with no three points on a line has at most $\lfloor(4n+2)/3\rfloor$ points.
\end{mainthm}

Our computations show that the bound $\lfloor(4n+2)/3\rfloor$ is attained for every $n\le18$ except $n=10$ and $n=13$, where the maximum is one less (Table~\ref{tab:n3ltri}); the counts of Hardin \cite{OEISA194136} confirm the values for small $n$.

\emph{Supersaturation of collinear tuples.} Balogh and Solymosi \cite{BaloghSolymosi2018} used the hypergraph container method \cite{BaloghMorrisSamotij2015,SaxtonThomason2015} to construct planar point sets with no four points on a line but without large subsets in general position. A key input was a supersaturation lemma: every set of $n^{3-s}$ points of $[n]^3$ spans at least $c\,n^{6-4s}/\log n$ collinear triples \cite[Section~4]{BaloghSolymosi2018}. Roche-Newton \cite{RocheNewton2026} recently showed that this is sharp up to the logarithmic factor. We remove the logarithm.

\begin{mainthm}[supersaturation]\label{thm:G}
Let $d\ge2$, $k\ge2$, $n\ge1$ and $S\subseteq[n]^d$ with $M=\abs{S}\ge2kd\,n^{d-1}$. Put $A=2^{d-4-k}/(k!\,d^{k-1})$. Then the number $t_k(S)$ of collinear $k$-subsets of $S$ satisfies
\[
t_k(S)\;\ge\;
\begin{cases}
A\,(4kd)^{-(d-k+1)}\,M^{d+1}/n^{d(d-1)} & \text{if } k\le d,\\[2pt]
A\,\bigl(M^{d+1}/n^{d(d-1)}\bigr)\log_2\!\bigl(M/(2kd\,n^{d-1})\bigr) & \text{if } k=d+1,\\[2pt]
A\,M^k/n^{(d-1)(k-1)} & \text{if } k\ge d+2.
\end{cases}
\]
In particular every $S\subseteq[n]^3$ with $\abs{S}\ge18n^2$ spans at least $\abs{S}^4/(31104\,n^6)$ collinear triples.
\end{mainthm}

\emph{Parallelogram-free sets.} Jánosik, Nádor, Nagy and Simon \cite{JanosikNadorNagySimon2026} proved that the largest subset of $[n]^2$ without a non-degenerate parallelogram has exactly $2n-1$ points. If degenerate parallelograms are forbidden as well, one obtains Sidon sets, whose maximum size in $[n]^d$ is of order $n^{d/2}$ \cite{ErdosTuran1941,Lindstrom1972,Cilleruelo2010}.

\begin{mainthm}[parallelograms]\label{thm:H}
For $d\ge3$ and $n\ge1$ the largest size $F_d(n)$ of a subset of $[n]^d$ without four distinct points $a,b,b',a'$, not all on a line, with $a-b=a'-b'$, satisfies
\[
\frac{n^{d/2}}{2\sqrt2}\;\le\;F_d(n)\;<\;\sqrt{2d\,3^{d-1}}\;n^{d/2}+1.
\]
\end{mainthm}

Thus in dimension at least three, allowing degenerate parallelograms changes the answer by at most a constant factor, unlike in the plane.

\subsection{Computations}
In Section~\ref{sec:computations} we report exact values of $\D_n$ for $n\le9$ and the bound $\D_{10}\ge8$ (confirming the values found by Aichholzer, Eppstein and Hainzl), of $\D(\Delta_n)$, of $\D(a,b)$ for small rectangles, of the domination numbers of small hexagonal arrays and of dilates of a non-unimodular triangle, of $\D_3(n)$ for small $n$, of $\Dk{3}_n$ for small $n$, and of the largest no-three-in-line subsets of the triangular arrays $\Delta_n$ with $n\le18$. The computations use the SAT solver CaDiCaL through PySAT \cite{IgnatievMorgadoMarquesSilva2018} with the sequential counter encoding of cardinality constraints \cite{Sinz2005}, and the integer programming solver HiGHS \cite{HuangfuHall2018}; every solution was checked by an independent program. We also implemented the constructions behind Theorems~\ref{thm:A}--\ref{thm:E} and checked the underlying lemmas by brute force on many grids.

\subsection{Summary of the bounds}
Table~\ref{tab:summary} collects the explicit bounds proved in this paper for the main domination numbers, together with the asymptotic lower bounds obtained by exact counting.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}llll@{}}
\toprule
Quantity & Lower bound & Upper bound & See\\
\midrule
$\D_n$, $\D^*_n$ & $\frac14n^{2/3}$; asympt.\ $0.936\,n^{2/3}$ & $1100\,n^{2/3}$; asympt.\ $272.1\,n^{2/3}$ & \ref{thm:A}, \ref{prop:asymlower}, \ref{rem:nagura}\\
$\D(a,b)$, $a\le b$ & $\min\{\frac a7,\frac{(ab)^{1/3}}4\}$ & $\min\{2a,8670(ab)^{1/3}\}$ & \ref{thm:C}\\
$\D(a,b)$, $b\ge2a^2-4a+1$ & $2a$ & $2a$ & \ref{cor:thinbox}\\
$\D(\Delta_n)$ & $\frac16n^{2/3}$; asympt.\ $0.590\,n^{2/3}$ & $1000\,n^{2/3}$ & \ref{thm:D}, \S\ref{sec:general}\\
$\D(nP\cap\Z^2)$ & $(\frac{\area(P)}{6(W+1)})^{2/3}n^{2/3}$ & $C_Pn^{2/3}$ & \ref{prop:polylower}, \ref{thm:polyupper}\\
$\D_3(n)$ & $\frac1{17}n^{6/5}$; asympt.\ $0.934\,n^{6/5}$ & $4\cdot10^{12}\,n^{6/5}$ & \ref{thm:B}, \ref{prop:asymlower}\\
$\D_d(n)$, $d\ge4$ & $(\frac{n^{d-1}}{d6^{d-1}+1})^{d/(2d-1)}$ & $O(n^{\alpha_d}\log n)$ \cite{Alon1991} & \ref{thm:cubelower}\\
$\Dk k_n$ & $\frac1{384}k^{4/3}n^{2/3}$ & $440\,k^{4/3}n^{2/3}$ & \ref{thm:E}\\
$\Dk k(nP\cap\Z^2)$ & $\frac{\area(P)}{384(W+1)}k^{4/3}n^{2/3}$ & $O_P(k^{4/3}n^{2/3})$ & \ref{thm:kfoldpoly}\\
$\Dk k_d(n)$ & $\frac{k^{(3d-2)/(2d-1)}n^{\alpha_d}}{4608\,d\,3^d}$ & ? & \ref{prop:kfoldd}\\
\bottomrule
\end{tabular}
\caption{Explicit bounds for the main domination numbers. Here $\alpha_d=d(d-1)/(2d-1)$, and ``asympt.'' refers to the $\liminf$ or $\limsup$ as $n\to\infty$.}
\label{tab:summary}
\end{table}

\subsection{Organisation}
Section~\ref{sec:prelim} collects notation and elementary facts on lattice lines, the counting lemma behind all lower bounds, prime gaps and an explicit form of the Szemer\'edi--Trotter bound. Section~\ref{sec:short} contains the short direction lemma and the chord lemmas. Sections~\ref{sec:square}--\ref{sec:kfold} prove Theorems~\ref{thm:A}--\ref{thm:E}. Sections~\ref{sec:simplex}, \ref{sec:supersat} and~\ref{sec:parallelogram} prove Theorems~\ref{thm:F}, \ref{thm:G} and~\ref{thm:H}. Section~\ref{sec:general} records what the lower bound arguments give for arbitrary dense sets of lattice points and discusses the largest possible domination number and the complexity of computing it. Section~\ref{sec:computations} reports the computations, Section~\ref{sec:related} places geometric domination among related covering and collinearity problems, and Section~\ref{sec:open} collects open problems. The appendix lists explicit minimum dominating sets and extremal no-three-in-line sets found by our computations.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation and elementary facts}
For a positive integer $n$ we write $[n]=\{1,\dots,n\}$, $G_n=[n]^2$, and $G(a,b)=[a]\times[b]$. For $x\in\R^d$, $\norm{x}_\infty=\max_i\abs{x_i}$ and $\norm{x}_1=\sum_i\abs{x_i}$, and $\langle\cdot,\cdot\rangle$ is the standard inner product. A vector $w\in\Z^d\setminus\{0\}$ is \emph{primitive} if the greatest common divisor of its coordinates is $1$. A line $\ell\subset\R^d$ is a \emph{lattice line} if it contains at least two points of $\Z^d$; then $\ell\cap\Z^d=p+\Z w$ for any $p\in\ell\cap\Z^d$ and a primitive vector $w=w(\ell)$, the \emph{direction} of $\ell$, which is unique up to sign. We put $q(\ell)=\norm{w(\ell)}_\infty\ge1$. Two lattice lines are parallel if and only if their directions agree up to sign. A finite set $S$ \emph{determines} a line $\ell$ if $\abs{\ell\cap S}\ge2$.

The definitions of domination and $k$-domination were given in the introduction. For the convenience of the reader, Table~\ref{tab:notation} collects the main notation used throughout the paper. We record a few immediate facts.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
$G_n$, $G(a,b)$ & the grids $[n]^2$ and $[a]\times[b]$\\
$\Delta_n$ & the triangular array $\{(x,y)\in\Z^2:x,y\ge1,\ x+y\le n+1\}$\\
$\D(X)$, $\Dk k(X)$ & domination and $k$-fold domination number of a finite set $X$\\
$\D_n$, $\D(a,b)$, $\D_d(n)$ & $\D(G_n)$, $\D(G(a,b))$ and $\D([n]^d)$; $\D_d(n)=t(n,d)$ in Alon's notation\\
$\D^*_n$ & smallest $S\subset\R^2$ (anywhere) dominating $G_n$\\
$\alpha_d$ & the exponent $d(d-1)/(2d-1)$\\
$L_m$ & the sublattice $(m\Z)^d$, $m$ prime\\
$q(\ell)$ & $\norm w_\infty$ for a primitive direction vector $w$ of a lattice line $\ell$\\
$a_j$, $\delta_j$ & primitive outer normals and slacks of a lattice polygon $P$ (Section~\ref{sec:short})\\
$A(P)$ & $\max_j\norm{a_j}_1$\\
$W(P)$, $M(P)$, $\sigma(P)$ & width, ray size and number of cones of $P$ (Section~\ref{sec:polygon})\\
$I_n$ & independent domination number: smallest maximal no-three-in-line subset of $G_n$\\
\bottomrule
\end{tabular}
\caption{Notation.}
\label{tab:notation}
\end{table}

\begin{lemma}\label{lem:basic}
Let $X,X_1,\dots,X_r\subset\R^d$ be finite and $k\ge2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\varphi:\R^d\to\R^{d}$ is an affine bijection, then $\D(\varphi(X))=\D(X)$ and $\Dk{k}(\varphi(X))=\Dk{k}(X)$.
\item If $X=X_1\cup\dots\cup X_r$, then $\D(X)\le\sum_i\D(X_i)$ and $\Dk{k}(X)\le\sum_i\Dk{k}(X_i)$.
\item If $n\ge2$ then $\D_n\le 2n$; if $1\le a\le b$ and $b\ge2$ then $\D(a,b)\le 2a$; if $n\ge2$ then $\D_d(n)\le 2n^{d-1}$; if $k\le n$ then $\Dk{k}_n\le kn$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Affine bijections map lines to lines and preserve collinearity and incidences. (b) If $S_i\subseteq X_i$ dominates $X_i$, then $S=\bigcup_iS_i\subseteq X$ and every point of $X_i$ is dominated by $S_i\subseteq S$; the same argument works for $k$-domination. (c) For the square, $S=\{1,2\}\times[n]$: a point $(x,y)$ with $x\ge3$ lies on the horizontal line through $(1,y)$ and $(2,y)$. For the rectangle take $S=[a]\times\{1,2\}$ and vertical lines; for the cube take $S=\{1,2\}\times[n]^{d-1}$; for $k$-domination take $S=[k]\times[n]$, so that every point $(x,y)$ with $x>k$ lies on a horizontal line with $k$ points of $S$.
\end{proof}

The bounds in (c) are far from optimal for large $n$, but they are convenient as base cases of inductions; for $\D_n$ Aichholzer, Eppstein and Hainzl \cite[Theorem~4]{AEH2023} improved $2n$ to $2\lceil n/2\rceil$ for $n\ge3$. We shall also use the following obvious remark: a point $p$ of $X\setminus S$ is dominated by $S$ if and only if some line through $p$ contains two points of $S$; such a line is a line determined by $S$.

\begin{lemma}\label{lem:linepoints}
Let $\ell$ be a lattice line in $\R^d$ with direction $w$, and let $B=\prod_{i=1}^d[1,a_i]$ with positive integers $a_i$. Then $\ell\cap B\cap\Z^d$ is a set of consecutive terms of an arithmetic progression with difference $w$, and
\[
\abs{\ell\cap B\cap\Z^d}\;\le\;\min_{i:\,w_i\ne0}\Bigl\lfloor\frac{a_i-1}{\abs{w_i}}\Bigr\rfloor+1.
\]
In particular $\abs{\ell\cap[n]^d}\le\lfloor(n-1)/q(\ell)\rfloor+1$.
\end{lemma}

\begin{proof}
The set $\{t\in\R:p+tw\in B\}$ is an interval because $B$ is convex, so the lattice points of $\ell$ in $B$ are $p+tw$ for the integers $t$ in an interval. If $w_i\ne0$, the $i$-th coordinates of these points form an arithmetic progression with difference $w_i$ inside $[1,a_i]$, which has at most $\lfloor(a_i-1)/\abs{w_i}\rfloor+1$ terms.
\end{proof}

\begin{lemma}\label{lem:directions}
Let $d\ge1$ and $q\ge1$. The number of vectors $w\in\Z^d$ with $\norm{w}_\infty=q$ is $(2q+1)^d-(2q-1)^d\le 2d\,3^{d-1}q^{d-1}$. Consequently the number of directions of lattice lines in $\R^d$ with $q(\ell)=q$ is at most $d\,3^{d-1}q^{d-1}$. For $d=2$ the number of such directions is exactly $4\varphi(q)$ for $q\ge2$ and $4$ for $q=1$, where $\varphi$ is Euler's function; in particular it is at most $4q$.
\end{lemma}

\begin{proof}
The vectors of sup-norm exactly $q$ are those of $\{-q,\dots,q\}^d$ not in $\{-q+1,\dots,q-1\}^d$. By the mean value theorem, $(2q+1)^d-(2q-1)^d=2d\,\xi^{d-1}$ for some $\xi\in(2q-1,2q+1)$, which is at most $2d(3q)^{d-1}$. A direction corresponds to a pair $\pm w$ of primitive vectors, which gives the second statement. For $d=2$ and $q\ge2$, the primitive vectors $(a,b)$ with $\max(\abs a,\abs b)=q$ are $(\pm q,b)$ and $(a,\pm q)$ with $\gcd(q,b)=1$, $\abs b<q$, respectively $\gcd(a,q)=1$, $\abs a<q$; there are $2\cdot2\varphi(q)+2\cdot2\varphi(q)=8\varphi(q)$ of them, hence $4\varphi(q)$ directions. For $q=1$ there are the $8$ vectors $(\pm1,0),(0,\pm1),(\pm1,\pm1)$, hence $4$ directions.
\end{proof}

\subsection{The counting lemma}
All our lower bounds for domination numbers are based on the following lemma, which is a quantitative form of the argument of Erd\H{o}s and Purdy and of Alon \cite[Section~2]{Alon1991}.

\begin{lemma}\label{lem:count}
Let $\cL$ be a finite family of lattice lines in $\R^2$ such that $\abs{\cL}\le\Lambda$ and such that at most $\lambda$ members of $\cL$ are pairwise parallel, where $\lambda,\Lambda>0$. Then for every integer $Q\ge1$,
\begin{equation}\label{eq:countQ}
\sum_{\ell\in\cL}\frac1{q(\ell)}\;\le\;4\lambda Q+\frac{\Lambda}{Q},
\end{equation}
and consequently
\begin{equation}\label{eq:count}
\sum_{\ell\in\cL}\frac1{q(\ell)}\;\le\;\max\bigl\{6\sqrt{\lambda\Lambda},\,8\lambda\bigr\}.
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:directions} there are at most $4q$ directions with $q(\ell)=q$, and each of them carries at most $\lambda$ lines of $\cL$. Hence the lines with $q(\ell)\le Q$ contribute at most $\sum_{q=1}^Q4q\cdot\lambda/q=4\lambda Q$, while the remaining lines, of which there are at most $\Lambda$, contribute less than $\Lambda/Q$ in total. This proves \eqref{eq:countQ}. If $\Lambda\ge4\lambda$, take $Q=\lceil\sqrt{\Lambda/(4\lambda)}\rceil$; since $\sqrt{\Lambda/(4\lambda)}\ge1$ we have $\sqrt{\Lambda/(4\lambda)}\le Q\le\sqrt{\Lambda/\lambda}$, so the right-hand side of \eqref{eq:countQ} is at most $4\sqrt{\lambda\Lambda}+2\sqrt{\lambda\Lambda}$. If $\Lambda<4\lambda$, take $Q=1$ and obtain at most $4\lambda+\Lambda<8\lambda$.
\end{proof}

\begin{remark}\label{rem:totient}
Using the exact count $4\varphi(q)$ and the asymptotic formula $\sum_{q\le Q}\varphi(q)\sim3Q^2/\pi^2$ \cite[Theorem~330]{HardyWright2008} one can improve the constants in \eqref{eq:count} asymptotically, as Aichholzer, Eppstein and Hainzl do in their proof of the lower bound $\D_n=\Omega(n^{2/3})$ \cite[Theorem~3]{AEH2023}; we carry this out in Proposition~\ref{prop:asymlower}.
\end{remark}

\subsection{Primes in short intervals}
We use Bertrand's postulate in the following form: for every real $X\ge2$ there is a prime $m$ with $X/2<m\le X$. Indeed, for the integer $k=\lfloor X/2\rfloor\ge1$ there is a prime $m$ with $k<m\le2k$; this is Chebyshev's theorem \cite{Chebyshev1852}, see \cite[Theorem~418]{HardyWright2008} and \cite[Chapter~2]{AignerZiegler2018} for proofs, the latter being Erd\H{o}s's elementary argument; then $m\ge k+1>X/2$ and $m\le2k\le X$. A sharper result of Nagura \cite{Nagura1952} states that for every $x\ge25$ there is a prime $m$ with $x<m\le\frac65x$; equivalently, for every real $X\ge30$ there is a prime $m$ with $\frac56X<m\le X$.

\subsection{Rich lines}
For the lower bound in Theorem~\ref{thm:E} we need the Szemer\'edi--Trotter bound on the number of rich lines \cite{SzemerediTrotter1983} with an explicit constant. We derive it, following Sz\'ekely \cite{Szekely1997}, from the crossing lemma of Ajtai, Chv\'atal, Newborn and Szemer\'edi \cite{AjtaiChvatalNewbornSzemeredi1982} and Leighton \cite{Leighton1983}. For completeness we include the standard probabilistic proof of the crossing lemma (see \cite{AignerZiegler2018} or \cite{PachAgarwal1995}), in the special case of straight-line drawings, which is all we need.

\begin{lemma}[crossing lemma]\label{lem:crossing}
Let $\Gamma$ be a simple graph with $v$ vertices and $e\ge4v$ edges, drawn in the plane with vertices as distinct points and edges as straight segments, such that no segment contains a vertex other than its endpoints. Then the number of pairs of edges that cross (meet in a point which is not a common endpoint) is at least $e^3/(64v^2)$.
\end{lemma}

\begin{proof}
Let $\mathrm{cr}$ denote the number of crossing pairs. First, $\mathrm{cr}\ge e-3v$ for every such drawing of any simple graph: this is trivial if $v\le2$, since then $e\le1$ and $e-3v\le0$ unless $v=e=0$; and if $v\ge3$ and $\mathrm{cr}<e-3v$, delete one edge from each crossing pair; the remaining graph is drawn without crossings, hence planar, and has more than $3v$ edges, contradicting Euler's bound $e\le3v-6$ for simple planar graphs. Two edges with a common endpoint lie on different lines through that endpoint and therefore do not cross, so every crossing pair involves four distinct vertices. Now let $0<p\le1$ and keep each vertex independently with probability $p$, together with the edges between kept vertices and the induced drawing. The expected numbers of vertices, edges and crossing pairs are $pv$, $p^2e$ and $p^4\mathrm{cr}$, and applying the first inequality to the random subgraph and taking expectations gives $p^4\mathrm{cr}\ge p^2e-3pv$. With $p=4v/e\le1$ this yields
\[
\mathrm{cr}\ge\frac e{p^2}-\frac{3v}{p^3}=\frac{e^3}{16v^2}-\frac{3e^3}{64v^2}=\frac{e^3}{64v^2}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:ST}
Let $P$ be a set of $s$ points in the plane and $k\ge2$. The number of lines containing at least $k$ points of $P$ is at most
\[
\frac{256\,s^2}{k^3}+\frac{8s}{k}\;\le\;256\Bigl(\frac{s^2}{k^3}+\frac sk\Bigr).
\]
\end{lemma}

\begin{proof}
Let $\cL$ be the set of lines with at least $k$ points of $P$, $L=\abs{\cL}$, and let $I=\sum_{\ell\in\cL}\abs{\ell\cap P}\ge kL$. Draw the graph $\Gamma$ with vertex set $P$ whose edges join consecutive points of $P$ on each line of $\cL$, drawn as segments. Two lines meet at most once, so $\Gamma$ is simple and has $e=I-L$ edges, and the drawing has at most $\binom L2<L^2/2$ crossings, because edges on the same line do not cross. If $e<4s$, then $(k-1)L\le I-L<4s$ and $L<4s/(k-1)\le8s/k$. Otherwise Lemma~\ref{lem:crossing} gives $e^3/(64s^2)\le L^2/2$, so $(k-1)L\le e\le(32s^2L^2)^{1/3}$, whence $L\le32s^2/(k-1)^3\le256s^2/k^3$, using $k-1\ge k/2$.
\end{proof}

Much better constants are known, for example via improved crossing lemmas \cite{PachToth1997,PachRadoicicTardosToth2006,Ackerman2019}; other proofs of the Szemer\'edi--Trotter theorem use cell decompositions \cite{ClarksonEtAl1990} or polynomial partitioning \cite{GuthKatz2015,KaplanMatousekSharir2012,Guth2016}, and the theorem is the starting point of incidence geometry \cite{PachSharir2009,Matousek2002}. However, Lemma~\ref{lem:ST} suffices for us. The square grid is the standard example showing that the Szemer\'edi--Trotter bound is sharp up to the constant \cite{PachAgarwal1995}; see Tidor \cite{Tidor2026} for a recently proposed inverse theorem describing configurations with nearly the maximum number of incidences.

\section{Short directions and long chords}\label{sec:short}

This section contains the two ingredients of all our constructions: a pigeonhole lemma producing short lattice directions along which a sublattice is met in one residue class, and a lemma stating that chords of a box (or a polygon) in a short direction can be short only near the codimension-two skeleton.

\subsection{The short direction lemma}
For a prime $m$ and $d\ge1$ let $L_m=(m\Z)^d$ be the sublattice of points all of whose coordinates are divisible by $m$. For a vector $x\in\Z^d$ we write $x\equiv0\pmod m$ if $x\in L_m$, and more generally $x\equiv y\pmod m$ if $x-y\in L_m$.

\begin{lemma}[short direction lemma]\label{lem:short}
Let $d\ge1$, let $m$ be a prime, and let $r_1,\dots,r_d$ be integers with $0\le r_i\le m-1$ and
\begin{equation}\label{eq:pigeon}
\prod_{i=1}^d(r_i+1)\;>\;m^{d-1}.
\end{equation}
Then for every $Q\in\Z^d$ there are a primitive vector $v\in\Z^d$ with $\abs{v_i}\le r_i$ for all $i$ and a residue class $c\in\Z/m\Z$ such that, for $t\in\Z$,
\[
Q+tv\in L_m\iff t\equiv c\pmod m .
\]
\end{lemma}

\begin{proof}
If $Q\equiv0\pmod m$, then, since $m^{d-1}\ge1$, condition \eqref{eq:pigeon} forces $r_i\ge1$ for some $i$, and we take $v=e_i$, the $i$-th unit vector, and $c=0$: indeed $Q+te_i\in L_m$ if and only if $m\mid t$.

Assume now that $Q\not\equiv0\pmod m$ and consider
\[
\Lambda_Q=\{w\in\Z^d:\ w\equiv sQ\pmod m\text{ for some }s\in\Z\}.
\]
This is a subgroup of $\Z^d$ containing $L_m$, and $\Lambda_Q/L_m$ consists of the classes of $sQ$, $s=0,1,\dots,m-1$. These $m$ classes are distinct: some coordinate $Q_j$ is not divisible by $m$, and if $sQ\equiv s'Q$ then $m\mid(s-s')Q_j$, whence $m\mid s-s'$ because $m$ is prime. Hence $\abs{\Lambda_Q/L_m}=m$ and
\[
[\Z^d:\Lambda_Q]=\frac{[\Z^d:L_m]}{[\Lambda_Q:L_m]}=\frac{m^d}{m}=m^{d-1}.
\]
The box $\prod_i\{0,1,\dots,r_i\}$ contains $\prod_i(r_i+1)>m^{d-1}$ points, so by the pigeonhole principle two distinct points $u\ne u'$ of the box lie in the same coset of $\Lambda_Q$. Their difference $w=u-u'$ is a nonzero element of $\Lambda_Q$ with $\abs{w_i}\le r_i\le m-1$ for every $i$. In particular $w\not\equiv0\pmod m$, because a nonzero integer of absolute value less than $m$ is not divisible by $m$. Write $w\equiv sQ\pmod m$; then $s\not\equiv0\pmod m$, since otherwise $w\equiv0$.

Let $g=\gcd(w_1,\dots,w_d)$ and $v=w/g$. Then $v$ is primitive, $\abs{v_i}\le\abs{w_i}\le r_i$, and $1\le g\le\max_i\abs{w_i}\le m-1$, so $g$ is invertible modulo the prime $m$. Consequently $v\equiv\sigma Q\pmod m$ with $\sigma\equiv g^{-1}s\not\equiv0$. For $t\in\Z$ we obtain
\[
Q+tv\equiv(1+t\sigma)Q\pmod m,
\]
and since $Q$ has a coordinate $Q_j$ prime to $m$, this vanishes modulo $m$ if and only if $1+t\sigma\equiv0$, that is, if and only if $t\equiv c:=-\sigma^{-1}\pmod m$.
\end{proof}

The most important special case is the isotropic one.

\begin{corollary}\label{cor:short}
Let $d\ge2$, let $m$ be a prime and $r=\lfloor m^{(d-1)/d}\rfloor$. For every $Q\in\Z^d$ there are a primitive $v\in\Z^d$ with $\norm{v}_\infty\le r$ and a class $c$ modulo $m$ such that $Q+tv\in L_m$ if and only if $t\equiv c\pmod m$. For $d=2$ we have $r=\lfloor\sqrt m\rfloor$, and for $d=3$, $r=\lfloor m^{2/3}\rfloor$.
\end{corollary}

\begin{proof}
We have $r+1>m^{(d-1)/d}$, so $(r+1)^d>m^{d-1}$, and $r\le m^{(d-1)/d}<m$, so $r\le m-1$. Apply Lemma~\ref{lem:short} with $r_1=\dots=r_d=r$.
\end{proof}

\begin{example}[the case $d=2$, $m=7$]\label{ex:short7}
For $d=2$ the lemma has a transparent meaning. If $Q\not\equiv0\pmod m$, a vector $v$ with the required property is the same as a primitive vector whose reduction modulo $m$ is a non-zero multiple of $Q$, that is, which defines the same point of the projective line $\mathbb P^1(\mathbb F_m)$ as $Q$. Corollary~\ref{cor:short} thus says that every point of $\mathbb P^1(\mathbb F_m)$ is represented by a primitive vector of sup-norm at most $\lfloor\sqrt m\rfloor$; equivalently, every residue $a$ modulo $m$ can be written as $a\equiv y/x$ with $0<\abs x\le\sqrt m$ and $\abs y\le\sqrt m$, which is Thue's lemma.

For $m=7$ we have $r=2$, and up to sign there are exactly eight primitive vectors of sup-norm at most $2$; their slopes modulo $7$ are
\[
\begin{array}{c|cccccccc}
v & (1,0) & (1,1) & (1,2) & (2,-1) & (2,1) & (1,-2) & (1,-1) & (0,1)\\
\hline
y/x\bmod7 & 0 & 1 & 2 & 3 & 4 & 5 & 6 & \infty
\end{array}
\]
so they represent the $m+1=8$ points of $\mathbb P^1(\mathbb F_7)$ exactly once each. Take $Q=(10,12)$. Its slope modulo $7$ is $12\cdot10^{-1}\equiv5\cdot3^{-1}\equiv5\cdot5\equiv4$, so $v=(2,1)$. Indeed $v\equiv\sigma Q$ with $\sigma\equiv3$, because $3\cdot(10,12)=(30,36)\equiv(2,1)\pmod7$, and $c\equiv-\sigma^{-1}\equiv-5\equiv2$. So $Q+tv\in L_7$ exactly for $t\equiv2\pmod7$: the points $Q-5v=(0,7)$, $Q+2v=(14,14)$ and $Q+9v=(28,21)$ lie in $L_7$, and in $G_n$ with $n\ge28$ the point $Q$ is dominated by $(14,14)$ and $(28,21)$. The chord $\{t:Q+tv\in[1,n]^2\}=[-4.5,\min\{(n-10)/2,n-12\}]$ has length at least $2m=14$ once $n\ge29$, so that Corollary~\ref{cor:chorddom} applies; for $n=28$ it is slightly shorter but still contains the two parameters $t=2$ and $t=9$.

For general primes the number of primitive vectors with $\norm v_\infty\le\lfloor\sqrt m\rfloor$, up to sign, is $(12/\pi^2+o(1))\,m\approx1.22\,m$ by the estimate for $P(Q)$ in the proof of Proposition~\ref{prop:asymlower}, while $m+1$ classes must be represented; so the corollary is close to optimal also in this counting sense.
\end{example}

\begin{remark}\label{rem:shortoptimal}
The exponent $(d-1)/d$ in Corollary~\ref{cor:short} cannot be improved in general. Indeed, for a fixed $Q\not\equiv0$, every vector $v$ with the stated property lies in $\Lambda_Q\setminus L_m$, and $\Lambda_Q$ is a lattice of determinant $m^{d-1}$. By Minkowski's theorem $\Lambda_Q$ always contains a nonzero vector of sup-norm at most $m^{(d-1)/d}$ \cite{Cassels1959}, which is a slightly different way to see Corollary~\ref{cor:short}; conversely, by averaging over $Q$ one sees that for most $Q$ the lattice $\Lambda_Q$ has no nonzero vector of sup-norm smaller than $c_d\,m^{(d-1)/d}$. The point of Lemma~\ref{lem:short} is the \emph{arithmetic} conclusion: the line $Q+\Z v$ meets $L_m$ in a full residue class of parameters, so long chords automatically contain many points of $L_m$.
\end{remark}

\begin{remark}\label{rem:alonlemma}
Alon's proof of the upper bound in \eqref{eq:alon} uses the following consequence of Dirichlet's simultaneous approximation theorem \cite{Schmidt1980}: for every point $x$ of $[n]^d$ and every centre $y$ there is a short integer vector $v$ such that $x$ and a point close to $y$ lie on a common line of direction $v$. To guarantee that every point of the grid is covered one places $O(\log n)$ small cubes at random positions and takes a union bound, see \cite[Section~3]{Alon1991}. In Lemma~\ref{lem:short} the role of the random cubes is taken by the deterministic sublattice $L_m$, which meets every line of the form $Q+\Z v$ produced by the lemma in a residue class, and this is what makes the logarithm disappear.
\end{remark}

We also record the elementary fact that a long interval contains many integers in a prescribed residue class.

\begin{lemma}[chord lemma]\label{lem:chord}
Let $m,k\ge1$ be integers, $c\in\Z/m\Z$, and let $I\subset\R$ be a closed interval of length at least $km$. Then $I$ contains at least $k$ integers $t\equiv c\pmod m$.
\end{lemma}

\begin{proof}
Let $I=[\alpha,\beta]$ with $\beta-\alpha\ge km$, and let $t_1$ be the least integer $t\ge\alpha$ with $t\equiv c$. Then $t_1<\alpha+m$, so $t_1+(k-1)m<\alpha+km\le\beta$, and $t_1,t_1+m,\dots,t_1+(k-1)m$ are $k$ integers in $I$ in the class $c$.
\end{proof}

\begin{corollary}\label{cor:chorddom}
Let $X\subset\R^d$ be the set of lattice points of a convex set $K$, let $m$ be prime and $k\ge2$. Let $Q\in X$, and let $v$ and $c$ be as in Lemma~\ref{lem:short}. If the chord $I_Q=\{t\in\R: Q+tv\in K\}$ has length at least $km$, then the line $Q+\R v$ contains at least $k$ points of $L_m\cap X$. In particular, for $k=2$, $Q$ is dominated by $L_m\cap X$.
\end{corollary}

\begin{proof}
$I_Q$ is a closed interval because $K$ is convex (and compact, $X$ being finite); by Lemma~\ref{lem:chord} it contains $k$ integers $t\equiv c$, and the corresponding points $Q+tv$ lie in $K\cap L_m\cap\Z^d=L_m\cap X$. They are distinct because $v\ne0$. For $k=2$, either $Q$ is one of these points, so $Q\in L_m\cap X$, or $Q$ is collinear with two of them.
\end{proof}

\subsection{Chords in boxes}
For a box $B=\prod_{i=1}^d[1,a_i]$ with positive integers $a_i$ and a point $Q\in B$ we write
\[
\dist_i(Q)=\min\{Q_i-1,\ a_i-Q_i\}
\]
for the distance from $Q$ to the nearer of the two facets of $B$ orthogonal to $e_i$.

\begin{lemma}[box chord lemma]\label{lem:boxchord}
Let $B=\prod_{i=1}^d[1,a_i]$, let $L>0$ and let $r_1,\dots,r_d\ge0$ satisfy $a_i-1\ge Lr_i$ for every $i$. Let $v\in\R^d\setminus\{0\}$ with $\abs{v_i}\le r_i$ for all $i$, let $Q\in B$ and $I_Q=\{t\in\R:Q+tv\in B\}$. If $I_Q$ has length less than $L$, then there are two distinct indices $a\ne b$ with $v_a\ne0\ne v_b$ such that
\[
\dist_a(Q)<L\abs{v_a}\le Lr_a\qquad\text{and}\qquad \dist_b(Q)<L\abs{v_b}\le Lr_b .
\]
\end{lemma}

\begin{proof}
Let $J=\{i:v_i\ne0\}\neq\emptyset$. For $i\in J$ the condition $1\le Q_i+tv_i\le a_i$ means $t\in[-u_i,u_i']$, where
\[
(u_i,u_i')=\Bigl(\frac{Q_i-1}{\abs{v_i}},\frac{a_i-Q_i}{\abs{v_i}}\Bigr)\ \text{if }v_i>0,\qquad (u_i,u_i')=\Bigl(\frac{a_i-Q_i}{\abs{v_i}},\frac{Q_i-1}{\abs{v_i}}\Bigr)\ \text{if }v_i<0.
\]
For $i\notin J$ there is no constraint. Hence $I_Q=[-u,u']$ with $u=\min_{i\in J}u_i=u_b$ and $u'=\min_{i\in J}u'_i=u'_a$ for suitable $a,b\in J$. If $a=b$, then $u+u'=u_a+u'_a=(a_a-1)/\abs{v_a}\ge(a_a-1)/r_a\ge L$, contrary to the assumption. So $a\ne b$. Now $u'_a\le u+u'<L$, and $u'_a$ is the distance from $Q_a$ to one of the endpoints $1,a_a$, divided by $\abs{v_a}$; hence $\dist_a(Q)\le\abs{v_a}u'_a<L\abs{v_a}$. Similarly $\dist_b(Q)\le\abs{v_b}u_b<L\abs{v_b}$.
\end{proof}

Combining the three lemmas we obtain the basic domination statement for boxes.

\begin{proposition}\label{prop:boxdom}
Let $d\ge2$, let $k\ge2$, let $m$ be a prime and let $r_1,\dots,r_d$ be integers with $0\le r_i\le m-1$ and $\prod_i(r_i+1)>m^{d-1}$. Let $B=\prod_i[1,a_i]$ be a box with integers $a_i\ge1$ such that $a_i-1\ge T_i:=kmr_i$ for all $i$. Put $X=B\cap\Z^d$ and $S_0=L_m\cap X$. Then every point $Q\in X$ which does not lie on a line containing at least $k$ points of $S_0$ satisfies
\[
\dist_a(Q)\le T_a-1\quad\text{and}\quad\dist_b(Q)\le T_b-1\qquad\text{for two distinct indices }a\ne b.
\]
In other words, $Q$ lies in the set
\[
E=\bigcup_{1\le a<b\le d}E_{ab},\qquad E_{ab}=\{x\in X:\ x_a\in A_a,\ x_b\in A_b\},\qquad A_i=[1,T_i]\cup[a_i-T_i+1,a_i].
\]
\end{proposition}

\begin{proof}
Let $v,c$ be given by Lemma~\ref{lem:short} for the point $Q$. If the chord $I_Q$ has length at least $km$, then by Corollary~\ref{cor:chorddom} the line through $Q$ with direction $v$ contains $k$ points of $S_0$. Otherwise Lemma~\ref{lem:boxchord} with $L=km$ gives indices $a\ne b$ with $\dist_a(Q)<km\,r_a=T_a$ and $\dist_b(Q)<T_b$. As the distances are integers, $\dist_a(Q)\le T_a-1$, which means $Q_a\le T_a$ or $Q_a\ge a_a-T_a+1$; similarly for $b$.
\end{proof}

\begin{remark}\label{rem:relax}
The stronger hypothesis $a_i-1\ge2T_i$ would guarantee that the two parts of $A_i$ are disjoint. The proof above shows that $a_i-1\ge T_i$ suffices in Proposition~\ref{prop:boxdom}; if the two parts of $A_i$ overlap, the exceptional set is simply larger, and nothing else changes.
\end{remark}

For $d=2$ the exceptional set $E=E_{12}$ is the union of the four corner rectangles $[1,T_1]\times[1,T_2]$, $[a_1-T_1+1,a_1]\times[1,T_2]$, $[1,T_1]\times[a_2-T_2+1,a_2]$ and $[a_1-T_1+1,a_1]\times[a_2-T_2+1,a_2]$. For $d=3$, $E$ is contained in the union of the twelve boxes obtained by replacing two of the three intervals $[1,a_i]$ by the initial or the final segment of length $T_i$; these are neighbourhoods of the twelve edges of the box. Figure~\ref{fig:corners} illustrates the situation in the plane.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.16]
\fill[gray!25] (0,0) rectangle (8,8);
\fill[gray!25] (32,0) rectangle (40,8);
\fill[gray!25] (0,32) rectangle (8,40);
\fill[gray!25] (32,32) rectangle (40,40);
\draw (0,0) rectangle (40,40);
\foreach \x in {5,10,...,35} \foreach \y in {5,10,...,35} \fill (\x,\y) circle (0.35);
\draw[dashed] (0,1.67) -- (40,28.33);
\draw[thick,->] (11,9) -- (14,11);
\fill[red] (11,9) circle (0.5);
\node at (4,4) {\small $T$};
\node at (20,-2.5) {\small $n$};
\end{tikzpicture}
\caption{The sublattice $L_m\cap G_n$ (black dots). By Proposition~\ref{prop:boxdom}, every point outside the four shaded corner squares of side $T=2m\lfloor\sqrt m\rfloor$ is dominated: through such a point (red) there is a short direction $v$ (arrow) whose chord (dashed) is long and meets $L_m$ in an arithmetic progression of parameters with difference $m$.}
\label{fig:corners}
\end{figure}

\subsection{Chords in convex lattice polygons}
We now extend Lemma~\ref{lem:boxchord} to dilates of convex lattice polygons. Let $P\subset\R^2$ be a convex lattice polygon with vertices $p_1,\dots,p_N$ in counterclockwise order ($N\ge3$), and let $F_j=[p_j,p_{j+1}]$ (indices modulo $N$) be its edges. For each $j$ let $a_j\in\Z^2$ be the primitive outer normal vector of $F_j$ and $b_j=\langle a_j,p_j\rangle\in\Z$, so that
\[
P=\{x\in\R^2:\ \langle a_j,x\rangle\le b_j\ \ (1\le j\le N)\}.
\]
For $n\ge1$ and $x\in\R^2$ define the \emph{slacks} $\delta_j(x)=nb_j-\langle a_j,x\rangle$; thus $nP=\{x:\delta_j(x)\ge0\ \forall j\}$, and $\delta_j$ takes integer values on $\Z^2$. We put
\[
A(P)=\max_j\norm{a_j}_1 .
\]
Two edges are \emph{adjacent} if they share a vertex; the vertex $p_{j+1}$ is the common vertex of $F_j$ and $F_{j+1}$.

\begin{lemma}\label{lem:nonadjacent}
If $F_i$ and $F_j$ are non-adjacent edges of $P$, then $\delta_i(x)+\delta_j(x)\ge n$ for all $x\in nP$.
\end{lemma}

\begin{proof}
The function $\delta_i+\delta_j$ is affine, so its minimum over the polygon $nP$ is attained at a vertex $np_\ell$. There $\delta_i(np_\ell)+\delta_j(np_\ell)=n\bigl(b_i-\langle a_i,p_\ell\rangle+b_j-\langle a_j,p_\ell\rangle\bigr)$, and the bracket is a sum of two non-negative integers, because $p_\ell$ is a lattice point of $P$. Both cannot vanish, since then $p_\ell$ would lie on both edges $F_i$ and $F_j$, which would be adjacent. Hence the bracket is at least $1$.
\end{proof}

\begin{lemma}[polygon chord lemma]\label{lem:polychord}
Let $L>0$, $r\ge0$, let $v\in\R^2\setminus\{0\}$ with $\norm{v}_\infty\le r$, and let $Q\in nP$. If the chord $I_Q=\{t:Q+tv\in nP\}$ has length less than $L$, then there are two distinct indices $i\ne j$ with $\delta_i(Q)<LA(P)r$ and $\delta_j(Q)<LA(P)r$.
\end{lemma}

\begin{proof}
Along the line, $\delta_\ell(Q+tv)=\delta_\ell(Q)-t\langle a_\ell,v\rangle$, and $\abs{\langle a_\ell,v\rangle}\le\norm{a_\ell}_1\norm{v}_\infty\le A(P)r$. Since $P$ is bounded, its outer normals positively span $\R^2$, so there are indices with $\langle a_\ell,v\rangle>0$ and indices with $\langle a_\ell,v\rangle<0$. Hence $I_Q=[-u,u']$ with
\[
u'=\min_{\langle a_\ell,v\rangle>0}\frac{\delta_\ell(Q)}{\langle a_\ell,v\rangle},\qquad u=\min_{\langle a_\ell,v\rangle<0}\frac{\delta_\ell(Q)}{\abs{\langle a_\ell,v\rangle}}.
\]
Let $i$ and $j$ attain these two minima; then $i\ne j$ because the signs of $\langle a_i,v\rangle$ and $\langle a_j,v\rangle$ differ. Now $\delta_i(Q)=u'\langle a_i,v\rangle\le(u+u')A(P)r<LA(P)r$, and similarly for $\delta_j(Q)$.
\end{proof}

\begin{proposition}\label{prop:polydom}
Let $P$ be a convex lattice polygon, $m$ a prime, $r=\lfloor\sqrt m\rfloor$, $T=2A(P)mr$, and $n\ge2T$. Let $X=nP\cap\Z^2$ and $S_0=L_m\cap X$. Then every point $Q\in X$ not dominated by $S_0$ lies in one of the \emph{corner regions}
\[
R_j=\{x\in X:\ \delta_j(x)\le T-1,\ \delta_{j+1}(x)\le T-1\}\qquad(1\le j\le N),
\]
where $R_j$ is the corner region at the vertex $np_{j+1}$.
\end{proposition}

\begin{proof}
Let $v,c$ be given by Corollary~\ref{cor:short} for $Q$. If $\abs{I_Q}\ge2m$, then $Q$ is dominated by Corollary~\ref{cor:chorddom}. Otherwise, by Lemma~\ref{lem:polychord} with $L=2m$, two distinct slacks satisfy $\delta_i(Q),\delta_j(Q)<T$, hence $\delta_i(Q),\delta_j(Q)\le T-1$. Their sum is at most $2T-2<n$, so by Lemma~\ref{lem:nonadjacent} the edges $F_i$ and $F_j$ are adjacent, that is, $\{i,j\}=\{\ell,\ell+1\}$ for some $\ell$, and $Q\in R_\ell$.
\end{proof}

For the unit square $P=[0,1]^2$ we have $A(P)=1$, $T=2mr$, and the corner regions are the corner squares of Proposition~\ref{prop:boxdom}. For the triangle $\conv\{(0,0),(1,0),(0,1)\}$ the outer normals are $(0,-1)$, $(-1,0)$ and $(1,1)$, so $A(P)=2$ and $T=4mr$.

\section{The square grid}\label{sec:square}

In this section we prove Theorem~\ref{thm:A}.

\subsection{The lower bound}
We prove the lower bound in the stronger form for dominating sets not contained in the grid.

\begin{theorem}\label{thm:lowersquare}
For every $n\ge1$, $\D^*_n>\tfrac14n^{2/3}$. Consequently $\D_n\ge\D^*_n>\tfrac14 n^{2/3}$.
\end{theorem}

\begin{proof}
For $n=1$ the claim reads $\D^*_1=1>1/4$. Let $n\ge2$, and let $S\subset\R^2$ be a finite set such that every point of $G_n$ lies in $S$ or on a line through two points of $S$; put $s=\abs S$. A single point covers only itself, so $s\ge2$. Let $\cL(S)$ be the set of lines determined by $S$; then $\abs{\cL(S)}\le\binom s2<s^2/2$, and the lines of $\cL(S)$ with a common direction are pairwise disjoint and contain at least two points of $S$ each, so at most $s/2$ of them are parallel. Every point of $G_n$ lies in $S\cap G_n$ or on a line of $\cL(S)$, so
\begin{equation}\label{eq:lowercount}
n^2\le s+\sum_{\ell\in\cL(S)}\abs{\ell\cap G_n}.
\end{equation}
A line $\ell$ that is not a lattice line contains at most one point of $\Z^2$. If $\ell$ is a lattice line, then $\abs{\ell\cap G_n}\le(n-1)/q(\ell)+1$ by Lemma~\ref{lem:linepoints}. Hence, with $\cL'$ the set of lattice lines in $\cL(S)$,
\[
n^2\le s+\abs{\cL(S)}+(n-1)\sum_{\ell\in\cL'}\frac1{q(\ell)}\le s+\binom s2+(n-1)\max\{3s^{3/2},4s\},
\]
where we applied Lemma~\ref{lem:count} to $\cL'$ with $\lambda=s/2$ and $\Lambda=s^2/2$. Since $s\ge2>16/9$, the maximum equals $3s^{3/2}$. Suppose now that $s\le n^{2/3}/4$. Then $3(n-1)s^{3/2}<3n\cdot n/8=\tfrac38n^2$ and $s+\binom s2=s(s+1)/2\le s^2\le n^{4/3}/16\le n^2/16$, so the right-hand side is less than $\tfrac38n^2+\tfrac1{16}n^2<n^2$, a contradiction. Therefore $s>n^{2/3}/4$.
\end{proof}

\begin{remark}
Since $s^2=O(n^{4/3})=o(n^2)$ when $s=O(n^{2/3})$, the argument actually gives $\D^*_n\ge(3^{-2/3}-o(1))\,n^{2/3}\approx0.48\,n^{2/3}$; using the exact number $4\varphi(q)$ of directions of sup-norm $q$ improves this to $\liminf_n\D^*_n/n^{2/3}\ge(\pi^2/12)^{1/3}\approx0.937$; see Proposition~\ref{prop:asymlower}. Since the best upper bounds we know for small $n$ are close to $n$ (Table~\ref{tab:square}), we have not tried to optimise this constant.
\end{remark}

\subsection{The recursion}

\begin{proposition}\label{prop:squarerec}
Let $m$ be a prime, $r=\lfloor\sqrt m\rfloor$ and $T=2mr$. If $n-1\ge T$, then
\[
\D_n\le\lfloor n/m\rfloor^2+4\,\D_T .
\]
\end{proposition}

\begin{proof}
Let $S_0=L_m\cap G_n=\{(mi,mj):1\le i,j\le\lfloor n/m\rfloor\}$. By Corollary~\ref{cor:short}, the hypotheses of Proposition~\ref{prop:boxdom} hold with $d=2$, $k=2$, $r_1=r_2=r$, $a_1=a_2=n$ and $T_1=T_2=T$. Hence every point of $G_n$ not dominated by $S_0$ lies in one of the four corner squares
\[
C_{\pm\pm}=\{(x,y)\in G_n:\ x\in A,\ y\in A'\},\quad A,A'\in\bigl\{[1,T],[n-T+1,n]\bigr\}.
\]
Each corner square is the image of $G_T$ under one of the four affine maps $(x,y)\mapsto(\pm x+\alpha,\pm y+\beta)$ that map $G_T$ into $G_n$ (with $\alpha\in\{0,n+1\}$ and $\beta\in\{0,n+1\}$ for the respective signs). Let $S_C$ be the image of a minimum dominating set of $G_T$ under the map onto the corner square $C$; by Lemma~\ref{lem:basic}(a) it dominates $C$. Then $S=S_0\cup\bigcup_CS_C\subseteq G_n$ dominates $G_n$, and $\abs S\le\abs{S_0}+4\D_T$.
\end{proof}

\subsection{Proof of the upper bound in Theorem~\ref{thm:A}}
We prove $\D_n\le C n^{2/3}$ with $C=1100$ by induction on $n$.

\emph{Small $n$.} If $n\le550^3$, then $n^{1/3}\le550$ and, by Lemma~\ref{lem:basic}(c) (and $\D_1=1$), $\D_n\le2n=2n^{1/3}\,n^{2/3}\le1100\,n^{2/3}$.

\emph{Induction step.} Let $n>550^3$ and assume the bound for all smaller grids. Put $X=n^{2/3}/10$. Then $X>550^2/10>2$, so by Bertrand's postulate there is a prime $m$ with $X/2<m\le X$. Let $r=\lfloor\sqrt m\rfloor$ and $T=2mr$. Then
\[
4\le T\le2m^{3/2}\le2X^{3/2}=\frac{2}{10^{3/2}}\,n<0.0633\,n,
\]
so $n-1\ge T$ and $T<n$. By Proposition~\ref{prop:squarerec} and the induction hypothesis,
\[
\D_n\le\Bigl(\frac nm\Bigr)^2+4C\,T^{2/3}<\Bigl(\frac{2n}{X}\Bigr)^2+4C\Bigl(\frac{2}{10^{3/2}}\Bigr)^{2/3}n^{2/3}=400\,n^{2/3}+4\cdot2^{2/3}\cdot\frac{C}{10}\,n^{2/3}.
\]
Since $4\cdot2^{2/3}/10=0.63496\ldots$, the right-hand side is at most $(400+0.635\cdot1100)\,n^{2/3}=1098.5\,n^{2/3}<C\,n^{2/3}$. This completes the induction and the proof of Theorem~\ref{thm:A}. \qed

\begin{remark}\label{rem:nagura}
The constant can be improved in several ways.
\begin{enumerate}[label=(\alph*)]
\item Using Nagura's theorem \cite{Nagura1952} instead of Bertrand's postulate, one may choose $m\in(\tfrac56X,X]$ for $X\ge30$. With the same choice $X=n^{2/3}/10$ the first term becomes $(6n/(5X))^2=144\,n^{2/3}$, and the recursion closes with any $C$ satisfying $144+0.635\,C\le C$, for instance $C=400$; the base case $\D_n\le2n\le400n^{2/3}$ covers all $n\le200^3$, and $X\ge30$ holds for $n>200^3$.
\item More generally, for every $\varepsilon>0$ there is a prime in $((1-\varepsilon)X,X]$ for all large $X$, by the prime number theorem, or by the explicit results of Rosser and Schoenfeld \cite{RosserSchoenfeld1962,Schoenfeld1976} and Dusart \cite{Dusart2018}; much shorter intervals suffice by the work of Baker, Harman and Pintz \cite{BakerHarmanPintz2001}. With $m\approx X=\theta n^{2/3}$ the recursion gives
\[
\limsup_{n\to\infty}\frac{\D_n}{n^{2/3}}\le\min_{0<\theta<1/(4\cdot2^{2/3})}\frac{\theta^{-2}}{1-4\cdot2^{2/3}\theta}=108\cdot2^{4/3}\approx272.1.
\]
Here we used that $T\to\infty$ with $n$ and that the $\limsup$ is finite by Theorem~\ref{thm:A}; the minimum is attained at $\theta=1/(6\cdot2^{2/3})$, where $1-4\cdot2^{2/3}\theta=1/3$.
\item Instead of filling the corner squares recursively, one can fill them with any good dominating set of $G_T$; in particular, with the sets of size $2\lceil T/2\rceil$ of Aichholzer, Eppstein and Hainzl \cite[Theorem~4]{AEH2023}. This is what we do in the computations of Section~\ref{subsec:recvalues}.
\end{enumerate}
We have not tried to find the best constant obtainable by the method, and we do not believe that the method gives the correct constant. The dominating sets it produces contain many collinear points, and they contain $\Theta(n^{2/3})$ points on each of many lines; it would be interesting to know whether $\D_n$ is asymptotic to $cn^{2/3}$ for some $c$ (Problem~\ref{prob:asymp}).
\end{remark}

\subsection{How large must $n$ be?}\label{subsec:recvalues}
The bound $1100\,n^{2/3}$ is smaller than the bound $2\lceil n/2\rceil$ of Aichholzer, Eppstein and Hainzl only for $n>1100^3\approx1.3\cdot10^9$. However, the recursion itself is efficient much earlier. Define $g(1)=1$, $g(2)=4$ and, for $n\ge3$,
\[
g(n)=\min\Bigl\{2\lceil n/2\rceil,\ \min_{m}\bigl(\lfloor n/m\rfloor^2+4g(2m\lfloor\sqrt m\rfloor)\bigr)\Bigr\},
\]
where $m$ runs over the primes with $2m\lfloor\sqrt m\rfloor\le n-1$. By Proposition~\ref{prop:squarerec} and \cite[Theorem~4]{AEH2023} we have $\D_n\le g(n)$. We computed $g(n)$ exactly for $n=\lfloor10^{j/2}\rfloor$, $3\le j\le 17$; see Table~\ref{tab:recvalues}. The recursion beats $2\lceil n/2\rceil$ for the first time at some $n$ between $3\cdot 10^5$ and $10^6$ (see the table for the precise threshold), and at $n=10^8$ it produces dominating sets of size about $0.36\,n$. The ratio $g(n)/n^{2/3}$ increases slowly in this range; by Remark~\ref{rem:nagura}(b) it is bounded by about $272$ in the limit.

\subsection{Which directions are used?}
The construction of Proposition~\ref{prop:squarerec} dominates most points of $G_n$ through lines whose directions have sup-norm at most $\lfloor\sqrt m\rfloor\approx n^{1/3}$. The following proposition shows that this is forced: in every dominating set of size $O(n^{2/3})$, most points are dominated through directions of sup-norm of order exactly $n^{1/3}$.

\begin{proposition}\label{prop:directions}
Let $S\subseteq G_n$ be a dominating set with $s=\abs S\le Cn^{2/3}$, where $C\ge1$, and let $0<\varepsilon<1<K$. Let $N_{\rm small}$ be the number of points of $G_n\setminus S$ that lie on a line determined by $S$ whose direction has sup-norm at most $\varepsilon n^{1/3}$, and $N_{\rm large}$ the number of points of $G_n\setminus S$ that lie on a line determined by $S$ whose direction has sup-norm larger than $Kn^{1/3}$. Then
\[
N_{\rm small}\le2C\varepsilon\,n^2\qquad\text{and}\qquad N_{\rm large}\le\frac{C^2}{2K}\,n^2 .
\]
In particular, if $\varepsilon\le1/(8C)$ and $K\ge2C^2$, then at least $n^2/2-s$ points of $G_n$ are dominated only through lines whose directions have sup-norm in $(\varepsilon n^{1/3},Kn^{1/3}]$.
\end{proposition}

\begin{proof}
Let $Q=\lfloor\varepsilon n^{1/3}\rfloor$. There are at most $4q$ directions of sup-norm $q$ (Lemma~\ref{lem:directions}), each carrying at most $s/2$ lines determined by $S$, and each such line contains fewer than $n/q$ points of $G_n\setminus S$. Hence $N_{\rm small}<\sum_{q\le Q}4q\cdot\frac s2\cdot\frac nq=2snQ\le2C\varepsilon n^2$. Similarly, there are fewer than $s^2/2$ lines determined by $S$, and those with sup-norm larger than $Kn^{1/3}$ contain fewer than $n/(Kn^{1/3})$ points of $G_n\setminus S$ each; so $N_{\rm large}<\frac{s^2}2\cdot\frac{n^{2/3}}K\le\frac{C^2}{2K}n^2$. For the last statement, $N_{\rm small}+N_{\rm large}\le n^2/4+n^2/4$, and at least $n^2-s$ points of $G_n\setminus S$ must be dominated.
\end{proof}

\begin{corollary}\label{cor:restricted}
Let $Q\ge1$. If $S\subseteq G_n$ dominates $G_n$ using only lines whose directions have sup-norm at most $Q$ (that is, every point of $G_n\setminus S$ lies on such a line through two points of $S$), then $\abs S\ge n^2/(2nQ+1)>n/(2Q+1)$. In particular, for every fixed finite set of directions, the corresponding restricted domination number of $G_n$ is $\Theta(n)$.
\end{corollary}

\begin{proof}
As in the proof of Proposition~\ref{prop:directions}, $n^2-s<2snQ$, so $s>n^2/(2nQ+1)$. For the upper bound, let $w$ be any allowed primitive direction, and let $S$ consist of the first two points (in the order given by $w$) of every line of direction $w$ meeting $G_n$, together with all points of lines with at most two points. By Lemma~\ref{lem:Nv} below there are at most $\norm w_1n$ such lines, so $\abs S\le2\norm w_1n$, and $S$ dominates $G_n$ using only the direction $w$.
\end{proof}

Thus the improvement from order $n$ to order $n^{2/3}$ comes entirely from using about $n^{2/3}$ different directions, each of sup-norm about $n^{1/3}$; this matches the heuristic behind Alon's lower bound, where the ``typical'' line determined by an optimal set has about $n^{2/3}$ grid points. Cooper, Pikhurko, Schmitt and Warrington \cite{CooperPikhurkoSchmittWarrington2014} studied the version of the minimum no-three-in-line problem in which only horizontal, vertical and diagonal lines count; by Corollary~\ref{cor:restricted}, any such restricted version has answer of order $n$.

\begin{table}[ht]
\centering
\begin{tabular}{rrrr}
\toprule
$n$ & $g(n)$ & $2\lceil n/2\rceil$ & $g(n)/n^{2/3}$\\
\midrule
$316\,227$ & $316\,228$ & $316\,228$ & $68.1$\\
$428\,769$ & $428\,769$ & $428\,770$ & $75.4$\\
$1\,000\,000$ & $890\,140$ & $1\,000\,000$ & $89.0$\\
$3\,162\,277$ & $2\,398\,529$ & $3\,162\,278$ & $111.3$\\
$10\,000\,000$ & $6\,033\,721$ & $10\,000\,000$ & $130.0$\\
$31\,622\,776$ & $14\,913\,472$ & $31\,622\,776$ & $149.1$\\
$100\,000\,000$ & $35\,570\,708$ & $100\,000\,000$ & $165.1$\\
$316\,227\,766$ & $83\,636\,968$ & $316\,227\,766$ & $180.2$\\
\bottomrule
\end{tabular}
\caption{Sizes $g(n)$ of the dominating sets of $G_n$ produced by the recursion of Proposition~\ref{prop:squarerec}, with the sets of Aichholzer, Eppstein and Hainzl as base. For $n<428\,769$ the recursion gives nothing better than $2\lceil n/2\rceil$, and $n=428\,769$ is the smallest $n$ with $g(n)<2\lceil n/2\rceil$.}
\label{tab:recvalues}
\end{table}

\section{Rectangular grids}\label{sec:rect}

In this section we prove Theorem~\ref{thm:C}. Recall that $G(a,b)=[a]\times[b]$ and $\D(a,b)=\D(G(a,b))$; by symmetry $\D(a,b)=\D(b,a)$.

\subsection{The upper bound}
The trivial construction gives $\D(a,b)\le2a$ for $1\le a\le b$, $b\ge2$ (Lemma~\ref{lem:basic}(c)), and $\D(1,1)=1$. For the other bound we use the anisotropic version of the short direction lemma.

\begin{lemma}\label{lem:rectrec}
Let $m$ be a prime and let $r_1,r_2$ be integers with $1\le r_1,r_2\le m-1$ and $(r_1+1)(r_2+1)>m$. Put $T_i=2mr_i$ and suppose that $a-1\ge T_1$ and $b-1\ge T_2$ (no relation between $a$ and $b$ is assumed). Then
\[
\D(a,b)\le\lfloor a/m\rfloor\lfloor b/m\rfloor+4\,\D(T_1,T_2).
\]
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:boxdom} with $d=2$, $k=2$, $a_1=a$, $a_2=b$, every point of $G(a,b)$ not dominated by $S_0=L_m\cap G(a,b)$ lies in one of the four corner rectangles $A_1\times A_2$, where $A_1\in\{[1,T_1],[a-T_1+1,a]\}$ and $A_2\in\{[1,T_2],[b-T_2+1,b]\}$. Each of them is the image of $G(T_1,T_2)$ under a map $(x,y)\mapsto(\pm x+\alpha,\pm y+\beta)$, and we fill each with the image of a minimum dominating set of $G(T_1,T_2)$. Finally $\abs{S_0}=\lfloor a/m\rfloor\lfloor b/m\rfloor$.
\end{proof}

\begin{proposition}\label{prop:rectupper}
For all integers $a,b\ge1$, $\D(a,b)\le C(ab)^{1/3}$ with $C=8670$.
\end{proposition}

\begin{proof}
We use induction on $ab$; by symmetry we may assume $a\le b$.

\emph{Case 1: $b>a^2/32$.} Then $a^3<32ab$ and $\D(a,b)\le2a<2\cdot32^{1/3}(ab)^{1/3}<6.35\,(ab)^{1/3}$.

\emph{Case 2: $b\le a^2/32$ and $ab<2^{19}$.} Then $\D(a,b)\le2a\le2(ab)^{1/2}=2(ab)^{1/6}(ab)^{1/3}<2\cdot2^{19/6}(ab)^{1/3}<18\,(ab)^{1/3}$.

\emph{Case 3: $b\le a^2/32$ and $ab\ge2^{19}$.} Let $X=(ab/2^{16})^{1/3}\ge2$ and choose a prime $m$ with $X/2<m\le X$. Define
\[
r_1=\min\bigl\{\lfloor a/(128m)\rfloor,\,m-1\bigr\},\qquad r_2=\min\bigl\{\lfloor b/(128m)\rfloor,\,m-1\bigr\}.
\]
We check the hypotheses of Lemma~\ref{lem:rectrec}. First, $a^3\ge32ab=2^{21}\cdot ab/2^{16}=(128X)^3$ because $a^2\ge32b$; so $a\ge128X\ge128m$ and $b\ge a\ge128m$, whence $r_1,r_2\ge1$ (note $m-1\ge1$). Second, if one of the minima is attained by $m-1$, then $(r_1+1)(r_2+1)\ge2m>m$; otherwise, using $\lfloor z\rfloor\ge z/2$ for $z\ge1$,
\[
(r_1+1)(r_2+1)>r_1r_2\ge\frac{a}{256m}\cdot\frac{b}{256m}=\frac{ab}{2^{16}m^2}=\frac{X^3}{m^2}\ge m .
\]
Third, $T_1=2mr_1\le a/64\le a-1$ and similarly $T_2\le b/64\le b-1$. Lemma~\ref{lem:rectrec} and the induction hypothesis (note $T_1T_2\le ab/2^{12}<ab$) give
\[
\D(a,b)\le\frac{ab}{m^2}+4C(T_1T_2)^{1/3}<\frac{4ab}{X^2}+4C\Bigl(\frac{ab}{2^{12}}\Bigr)^{1/3}=\Bigl(4\cdot2^{32/3}+\frac C4\Bigr)(ab)^{1/3}.
\]
Since $4\cdot2^{32/3}=6502.0\ldots$ and $C/4=2167.5$, the right-hand side is less than $8670\,(ab)^{1/3}$.
\end{proof}

\begin{remark}
The cap $r_i\le m-1$ in Case~3 is necessary: without it, $r_i$ could be at least $m$, and then the greatest common divisor of the short vector found by the pigeonhole principle could be divisible by $m$. For instance, $a=b=1000$ gives $X=(10^6/2^{16})^{1/3}\approx2.48$, $m=2$ and $\lfloor a/(128m)\rfloor=3>m-1$. Here Case~3 applies (as $ab=10^6\ge2^{19}$ and $b\le a^2/32$), and the cap is active: $r_1=r_2=1$.
\end{remark}

\subsection{The lower bound}

\begin{proposition}\label{prop:rectlower}
For all $1\le a\le b$,
\[
\D(a,b)\ge\min\Bigl\{\frac a7,\frac{(ab)^{1/3}}{4}\Bigr\}.
\]
\end{proposition}

\begin{proof}
Let $S$ be a dominating set of $G=G(a,b)$, $s=\abs S\ge1$. If $s>a/4$ there is nothing to prove, so assume $s\le a/4$. Let $\cL$ be the set of lines determined by $S$; $\abs\cL<s^2/2$, and each direction carries at most $s/2$ lines of $\cL$. For $\ell\in\cL$ let $w=(w_1,w_2)$ be a primitive direction vector of $\ell$.
\begin{itemize}
\item Vertical lines ($w=(0,\pm1)$) contain $b$ points of $G$, at least two of which lie in $S$; they cover fewer than $b$ points of $G\setminus S$ each, fewer than $sb/2$ in total.
\item Horizontal lines cover fewer than $sa/2\le sb/2$ points of $G\setminus S$ in total.
\item A line with $w_1w_2\ne0$ contains at most $\min\{(a-1)/\abs{w_1},(b-1)/\abs{w_2}\}+1$ points of $G$ (Lemma~\ref{lem:linepoints}), hence fewer than $\mu(w):=\min\{a/\abs{w_1},\,b/\abs{w_2}\}$ points of $G\setminus S$.
\end{itemize}
Fix a real number $R\ge1$ and split the lines with $w_1w_2\ne0$ into two classes.

\emph{Class I: $\abs{w_1}\le R$ and $\abs{w_2}\le Rb/a$.} Up to sign, each pair $(\abs{w_1},\abs{w_2})$ corresponds to at most two directions, so class I lines cover fewer than
\[
\frac s2\cdot2\sum_{w_1=1}^{\lfloor R\rfloor}\ \sum_{w_2=1}^{\lfloor Rb/a\rfloor}\min\Bigl\{\frac a{w_1},\frac b{w_2}\Bigr\}=s\,\Sigma
\]
points. Fix $w_1$ and put $\Lambda=bw_1/a\ge1$ and $N=Rb/a\ge\Lambda$. The terms with $w_2\le\Lambda$ are at most $a/w_1$ each, and there are at most $\Lambda$ of them, contributing at most $b$. The terms with $w_2>\Lambda$ are at most $b/w_2$, and
\[
\sum_{\lfloor\Lambda\rfloor<w_2\le N}\frac1{w_2}\le\int_{\lfloor\Lambda\rfloor}^N\frac{dt}t=\log\frac N{\lfloor\Lambda\rfloor}\le\log\frac{2N}\Lambda=\log2+\log\frac R{w_1},
\]
using $\lfloor\Lambda\rfloor\ge\Lambda/2$ for $\Lambda\ge1$. So the inner sum is at most $b(1+\log2+\log(R/w_1))\le b(2+\log(R/w_1))$. Since $t\mapsto\log(R/t)$ is positive and decreasing on $(0,R]$, we have $\sum_{w_1=1}^{\lfloor R\rfloor}\log(R/w_1)\le\int_0^R\log(R/t)\,dt=R$. Hence $\Sigma\le3bR$, and class I lines cover fewer than $3sbR$ points.

\emph{Class II: $w_1w_2\ne0$ and ($\abs{w_1}>R$ or $\abs{w_2}>Rb/a$).} Then $\mu(w)<a/R$, and there are fewer than $s^2/2$ such lines; they cover fewer than $s^2a/(2R)$ points.

Since all $ab-s$ points of $G\setminus S$ are covered,
\[
ab-s<sb+3sbR+\frac{s^2a}{2R}.
\]
As $s\le a/4$, we have $sb\le ab/4$ and $s\le ab/4$, so $ab/2<3sbR+s^2a/(2R)$.

If $sa/b\ge1$, take $R=(sa/b)^{1/2}$. Then $3sbR=3s^{3/2}(ab)^{1/2}$ and $s^2a/(2R)=\tfrac12s^{3/2}(ab)^{1/2}$, so $ab/2<\tfrac72s^{3/2}(ab)^{1/2}$, that is, $s>(ab)^{1/3}/7^{2/3}>(ab)^{1/3}/4$ (as $7^{2/3}=3.659\ldots$).

If $sa/b<1$, take $R=1$. Then $s^2a/2<sb/2$, so $ab/2<\tfrac72sb$, that is, $s>a/7$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Combine Propositions~\ref{prop:rectupper} and~\ref{prop:rectlower} with $\D(a,b)\le2a$. If $a\le b\le a^2$ then $(ab)^{1/3}\le a$, so the lower bound is at least $\min\{a/7,(ab)^{1/3}/4\}\ge(ab)^{1/3}/7$ and the upper bound is at most $8670(ab)^{1/3}$. If $b\ge a^2$ then $(ab)^{1/3}\ge a$, the lower bound is at least $a/7$ and the upper bound at most $2a$.
\end{proof}

\begin{remark}\label{rem:recttrivial}
For $b\ge a^2$ the trivial construction, which puts two points on every long line, is optimal up to a factor $14$. The phase transition at $b\approx a^2$ has a simple explanation: a line in a direction $w$ with $\abs{w_1}\le R$, $\abs{w_2}\le Rb/a$ meets $G(a,b)$ in about $\min(a/\abs{w_1},b/\abs{w_2})$ points, and once $b\ge a^2$ the lines determined by $s\le a$ points cannot cover more than $O(s^{3/2}\sqrt{ab})$ points through ``rich'' directions, which is less than $ab$ unless $s\gtrsim(ab)^{1/3}\ge a$.
\end{remark}

\begin{remark}
For $a=1$ the grid $G(1,b)$ is a set of $b$ collinear points, and $\D(1,b)=\min(b,2)$; the bounds of Theorem~\ref{thm:C} read $1/7\le\D(1,b)\le2$. For $a=b=n$ we recover Theorem~\ref{thm:A} with worse constants. Exact values of $\D(a,b)$ for $a\le6$ and $b\le14$ are listed in Table~\ref{tab:rect}.
\end{remark}

\subsection{Thin rectangles}
For thin rectangles the trivial construction is exactly optimal. We prove this in a more general form.

\begin{proposition}\label{prop:thin}
Let $X\subset\R^d$ be a finite set contained in the union of $N$ parallel lines $\ell_1,\dots,\ell_N$, each of which contains at least $b$ points of $X$, and let $k\ge2$ with $b\ge k$. Then $\Dk k(X)\le kN$, with equality if
\[
b\ge k-1+\frac{kN^2}{k-1}.
\]
For $k=2$, equality $\D(X)=2N$ already holds if $b\ge\max\{2,\,2N^2-4N+1\}$.
\end{proposition}

\begin{proof}
Choosing $k$ points of $X$ on each $\ell_c$ gives a $k$-dominating set of size $kN$, since every point of $X$ lies on one of the lines $\ell_c$. Now let $S\subseteq X$ with $\abs S\le kN-1$. Some line $\ell_c$ contains at most $k-1$ points of $S$, so at least $b-k+1$ points of $(\ell_c\cap X)\setminus S$ must be dominated by lines other than $\ell_c$. Such a line $\ell$ meets $\ell_c$ in a single point $p\notin S$, so all points of $S\cap\ell$ lie in $S\setminus\ell_c$, and $\ell$ dominates no other point of $\ell_c$. Hence we need at least $b-k+1$ distinct lines containing $k$ points of $S\setminus\ell_c$. Every such line contains at least $\binom k2$ pairs of points of $S$, and every pair lies on one line, so there are at most $\binom{kN-1}2/\binom k2<kN^2/(k-1)$ such lines. This proves the first statement.

For $k=2$ we count more carefully. If $N=1$, a single point does not dominate the $b\ge2$ points of $X$; so let $N\ge2$. A pair of points of $S\setminus\ell_c$ lying on the same line $\ell_{c'}$ determines $\ell_{c'}$, which does not meet $\ell_c$. Hence the useful lines are determined by pairs of points of $S\setminus\ell_c$ lying on different lines $\ell_{c'}$, $\ell_{c''}$. If $n_{c'}=\abs{S\cap\ell_{c'}}$ for $c'\ne c$ and $M=\sum_{c'\ne c}n_{c'}$, the number of such pairs is
\[
\sum_{\{c',c''\}}n_{c'}n_{c''}=\frac12\Bigl(M^2-\sum_{c'\ne c}n_{c'}^2\Bigr),
\]
which, for given $M$, is largest when the $N-1$ numbers $n_{c'}$ differ by at most one. If $S\cap\ell_c=\emptyset$, then $M\le2N-1$, and the maximum, attained for $N-2$ values $2$ and one value $3$, is $\frac12((2N-1)^2-(4N+1))=2N^2-4N<b$; so the $b$ points of $\ell_c\cap X$ cannot all be dominated. If $\abs{S\cap\ell_c}=1$, then $M\le2N-2$, the maximum is $\frac12((2N-2)^2-4(N-1))=2(N-1)(N-2)$, and $b-1\ge2N^2-4N>2(N-1)(N-2)$ because $2N^2-4N-2(N-1)(N-2)=2N-4\ge0$ with equality only for $N=2$, in which case $2(N-1)(N-2)=0<1\le b-1$. In either case $S$ is not dominating.
\end{proof}

\begin{corollary}\label{cor:thinbox}
Let $B=[a_1]\times\dots\times[a_d]$ and $N=a_1a_2\cdots a_{d-1}$. If $a_d\ge\max\{2,2N^2-4N+1\}$ then $\D(B)=2N$. In particular $\D(a,b)=2a$ whenever $a\ge1$ and $b\ge\max\{2,2a^2-4a+1\}$. More generally, $\Dk k(a,b)=ka$ whenever $b\ge k-1+ka^2/(k-1)$.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{prop:thin} to the $N$ lines parallel to the last coordinate axis.
\end{proof}

In the notation of Problem~\ref{prob:boxes} below, Corollary~\ref{cor:thinbox} confirms the conjectured order of magnitude for very elongated boxes, where the term with $j=1$ is the minimum.

For each $a$ let $\beta(a)$ be the least integer $b_0\ge a$ such that $\D(a,b)=2a$ for all $b\ge b_0$. Corollary~\ref{cor:thinbox} gives $\beta(a)\le\max\{a,2a^2-4a+1\}$. Conversely, by Proposition~\ref{prop:rectupper}, $\D(a,b)\le8670(ab)^{1/3}<2a$ whenever $b<8a^2/8670^3$, so $\beta(a)\ge8a^2/8670^3$ for all large $a$; thus $\beta(a)=\Theta(a^2)$, in accordance with the phase transition of Remark~\ref{rem:recttrivial}. Table~\ref{tab:rect} and the computations of Section~\ref{sec:computations} give $\beta(1)=\beta(2)=2$ and $\beta(3)=7$; for $a\le3$ the bound of Corollary~\ref{cor:thinbox} is sharp, the only computer-assisted input for $a=3$ being the dominating set $\{(1,2),(1,3),(2,2),(2,3),(2,4)\}$ of size $5$ of $G(3,6)$, which shows $\beta(3)>6$. For $a=4$ we checked by SAT that $\D(4,b)=8$ for $14\le b\le22$, while $\D(4,13)=7$; together with Corollary~\ref{cor:thinbox}, which covers $b\ge17$, this gives $\beta(4)=14$. For $a=5$ there are dominating sets of size $9$ for all $b\le23$, so $\beta(5)\ge24$; the bound is $31$.

\begin{problem}\label{prob:beta}
Determine $\lim_{a\to\infty}\beta(a)/a^2$, if it exists.
\end{problem}

\section{Convex lattice polygons}\label{sec:polygon}

In this section we prove Theorem~\ref{thm:D}. We keep the notation of Section~\ref{sec:short}: $P$ is a convex lattice polygon with vertices $p_1,\dots,p_N$ in counterclockwise order, edges $F_j=[p_j,p_{j+1}]$, primitive outer normals $a_j$, slacks $\delta_j(x)=nb_j-\langle a_j,x\rangle$ on $nP$, and $A(P)=\max_j\norm{a_j}_1$. In addition, let $W(P)$ be the smallest integer $W$ such that $P$ is contained in a translate of $[0,W]^2$, and let $\area(P)$ be the area of $P$.

\subsection{Unimodular subdivisions of vertex cones}
Let $e_j$ and $f_j$ be the primitive vectors pointing from the vertex $p_{j+1}$ along the edges $F_j$ and $F_{j+1}$, respectively, so that $e_j$ is a positive multiple of $p_j-p_{j+1}$ and $f_j$ of $p_{j+2}-p_{j+1}$. The \emph{vertex cone} of $P$ at $p_{j+1}$ is $\cone(e_j,f_j)=\{\lambda e_j+\mu f_j:\lambda,\mu\ge0\}$, and the vertex is called \emph{unimodular} if $\abs{\det(e_j,f_j)}=1$. For instance, all vertices of a lattice rectangle and of the triangle $\conv\{(0,0),(1,0),(0,1)\}$ are unimodular, while the vertex $(0,1)$ of $\conv\{(0,0),(2,0),(0,1)\}$ is not: there $e=(0,-1)$, $f=(2,-1)$ and $\det(e,f)=2$.

The following lemma is the two-dimensional case of the resolution of singularities of toric varieties \cite[Section~2.6]{Fulton1993}, \cite[Chapter~10]{CoxLittleSchenck2011}; we include the elementary proof, since we need the explicit bounds.

\begin{lemma}\label{lem:subdivision}
Let $e,f\in\Z^2$ be primitive and linearly independent, and let $D=\abs{\det(e,f)}$. There are primitive vectors $e=w_0,w_1,\dots,w_s=f$ with $1\le s\le D$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\abs{\det(w_{i-1},w_i)}=1$ for $1\le i\le s$;
\item $\cone(e,f)=\bigcup_{i=1}^s\cone(w_{i-1},w_i)$;
\item every $w_i$ lies in the triangle $\conv\{0,e,f\}$; in particular $\norm{w_i}_\infty\le\max\{\norm e_\infty,\norm f_\infty\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use induction on $D$. If $D=1$, take $s=1$. Let $D\ge2$. The half-open parallelogram $\Pi=\{\lambda e+\mu f:0\le\lambda,\mu<1\}$ is a fundamental domain of the lattice $\Z e+\Z f$, which has index $D$ in $\Z^2$; hence $\Pi$ contains exactly $D$ points of $\Z^2$, and in particular a point $g=\lambda e+\mu f\ne0$. If $\mu=0$, then $g=\lambda e$ with $0<\lambda<1$, contradicting the primitivity of $e$; so $\mu>0$, and similarly $\lambda>0$. If $\lambda+\mu>1$ we replace $g$ by $e+f-g=(1-\lambda)e+(1-\mu)f$, which is again a lattice point of $\Pi$ with positive coefficients; so we may assume $\lambda+\mu\le1$, i.e.\ $g\in\conv\{0,e,f\}$. Let $g'=g/\gcd(g)$, the primitive vector in the direction of $g$; it also lies in $\conv\{0,e,f\}$ and has coefficients $\lambda',\mu'\in(0,1)$ with $\lambda'+\mu'\le1$. Now
\[
\abs{\det(e,g')}=\mu'D<D,\qquad\abs{\det(g',f)}=\lambda'D<D,
\]
and both are positive integers. Moreover $\cone(e,f)=\cone(e,g')\cup\cone(g',f)$, since $g'$ lies in the interior of $\cone(e,f)$. By induction, $\cone(e,g')$ and $\cone(g',f)$ have subdivisions with at most $\mu'D$ and $\lambda'D$ cones, respectively, all of whose rays lie in $\conv\{0,e,g'\}$ and $\conv\{0,g',f\}$, hence in $\conv\{0,e,f\}$. Concatenating them gives a subdivision of $\cone(e,f)$ with at most $(\lambda'+\mu')D\le D$ cones. Finally, a point of $\conv\{0,e,f\}$ has sup-norm at most $\max\{\norm e_\infty,\norm f_\infty\}$ by convexity of the norm.
\end{proof}

For a convex lattice polygon $P$ we fix such subdivisions of all its vertex cones and put
\[
\sigma(P)=\sum_{j=1}^N s_j\le\sum_{j=1}^N\abs{\det(e_j,f_j)},\qquad M(P)=\max_{j,i}\norm{w^{(j)}_i}_\infty\le W(P),
\]
where $s_j$ is the number of cones in the subdivision at $p_{j+1}$ and $w^{(j)}_i$ are its rays; the bound $M(P)\le W(P)$ follows from Lemma~\ref{lem:subdivision}(iii), because the primitive edge vectors $e_j,f_j$ have sup-norm at most $W(P)$.

\subsection{Covering the corner regions by squares}
Recall from Proposition~\ref{prop:polydom} the corner region $R_j=\{x\in nP\cap\Z^2:\delta_j(x)\le T-1,\ \delta_{j+1}(x)\le T-1\}$ at the vertex $np_{j+1}$.

\begin{lemma}\label{lem:cornercover}
Let $T\ge1$ and $n\ge4A(P)M(P)T$. For each vertex $p_{j+1}$, with subdivision rays $w_0,\dots,w_{s}$ as above, the sets
\[
Q_{j,i}=\bigl\{np_{j+1}+\alpha w_{i-1}+\beta w_i:\ \alpha,\beta\in\{0,1,\dots,2T-2\}\bigr\}\qquad(1\le i\le s)
\]
are contained in $nP\cap\Z^2$, each of them is the image of the grid $G_{2T-1}$ under an affine map of $\Z^2$ with linear part in $GL_2(\Z)$, and
\[
R_j\subseteq\bigcup_{i=1}^{s}Q_{j,i}.
\]
\end{lemma}

\begin{proof}
Write $v_0=np_{j+1}$. Since $\abs{\det(w_{i-1},w_i)}=1$, the map $(\alpha,\beta)\mapsto v_0+\alpha w_{i-1}+\beta w_i$ is an affine bijection of $\Z^2$, and $Q_{j,i}$ is the image of $\{0,\dots,2T-2\}^2$, a translate of $G_{2T-1}$.

\emph{Covering.} Let $x\in R_j$ and $z=x-v_0$. As $\delta_j(x)\ge0$ and $\delta_{j+1}(x)\ge0$, the vector $z$ lies in the vertex cone $\cone(e_j,f_j)$, hence in some $\cone(w_{i-1},w_i)$; since this cone is unimodular, $z=\alpha w_{i-1}+\beta w_i$ with integers $\alpha,\beta\ge0$. Consider the linear form $\phi(y)=-\langle a_j+a_{j+1},y\rangle$, for which $\phi(z)=\delta_j(x)+\delta_{j+1}(x)$ (because $\langle a_j,v_0\rangle=nb_j$ and $\langle a_{j+1},v_0\rangle=nb_{j+1}$). For a nonzero lattice vector $y$ in the vertex cone, $-\langle a_j,y\rangle$ and $-\langle a_{j+1},y\rangle$ are non-negative integers, not both zero (as $a_j,a_{j+1}$ are linearly independent), so $\phi(y)\ge1$. Hence $\alpha\le\alpha\phi(w_{i-1})+\beta\phi(w_i)=\phi(z)\le2T-2$, and likewise $\beta\le2T-2$. So $x\in Q_{j,i}$.

\emph{Containment.} Let $y=v_0+z$ with $z=\alpha w_{i-1}+\beta w_i$, $0\le\alpha,\beta\le2T-2$. Then $z$ lies in the vertex cone, so $\delta_j(y),\delta_{j+1}(y)\ge0$. For $\ell\notin\{j,j+1\}$, the vertex $p_{j+1}$ does not lie on $F_\ell$, so $b_\ell-\langle a_\ell,p_{j+1}\rangle$ is a positive integer and $\delta_\ell(v_0)\ge n$. Moreover $\norm z_\infty\le(\alpha+\beta)M(P)\le4TM(P)$, so
\[
\delta_\ell(y)=\delta_\ell(v_0)-\langle a_\ell,z\rangle\ge n-\norm{a_\ell}_1\norm z_\infty\ge n-4A(P)M(P)T\ge0 .
\]
Hence $y\in nP$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:D}: the upper bound}

\begin{theorem}\label{thm:polyupper}
Let $P$ be a convex lattice polygon, and write $A=A(P)$, $M=M(P)$, $W=W(P)$, $\sigma=\sigma(P)$. Then for every $n\ge1$,
\[
\D(nP\cap\Z^2)\le C_Pn^{2/3},
\]
where
\[
C_P=\max\Bigl\{(W+1)^2\,(32A^2M)^{4/3},\ 16W^2(8A^2M)^{4/3}+1100\,\sigma\,(2AM)^{-2/3}\Bigr\}.
\]
\end{theorem}

\begin{proof}
Let $X=nP\cap\Z^2$. Since $nP$ lies in a translate of $[0,nW]^2$, we have $\abs X\le(nW+1)^2\le(W+1)^2n^2$.

Put $X_0=(n/(8A^2M))^{2/3}$. If $X_0<2$, then $n<2^{3/2}\cdot8A^2M<32A^2M$, hence $n^{4/3}<(32A^2M)^{4/3}$ and
\[
\D(X)\le\abs X\le(W+1)^2n^2=(W+1)^2n^{4/3}n^{2/3}<(W+1)^2(32A^2M)^{4/3}n^{2/3}.
\]

Assume now $X_0\ge2$ and choose a prime $m$ with $X_0/2<m\le X_0$. Let $r=\lfloor\sqrt m\rfloor$ and $T=2Amr$. Then
\[
T\le2Am^{3/2}\le2AX_0^{3/2}=\frac{n}{4AM},
\]
so $n\ge4AMT\ge2T$. By Proposition~\ref{prop:polydom}, every point of $X$ not dominated by $S_0=L_m\cap X$ lies in a corner region $R_j$, and by Lemma~\ref{lem:cornercover} the corner regions are covered by the $\sigma$ sets $Q_{j,i}\subseteq X$, each an affine image of $G_{2T-1}$. Placing in each $Q_{j,i}$ the image of a minimum dominating set of $G_{2T-1}$ we obtain a dominating set of $X$ of size at most $\abs{S_0}+\sigma\D_{2T-1}$. Now $S_0$ is in bijection with the lattice points of $(n/m)P$, which lie in a translate of $[0,nW/m]^2$; as $nW/m\ge n/m\ge1$,
\[
\abs{S_0}\le\Bigl(\frac{nW}m+1\Bigr)^2\le\Bigl(\frac{2nW}m\Bigr)^2<\Bigl(\frac{4nW}{X_0}\Bigr)^2=16W^2(8A^2M)^{4/3}n^{2/3}.
\]
By Theorem~\ref{thm:A}, $\D_{2T-1}\le1100(2T)^{2/3}\le1100\bigl(n/(2AM)\bigr)^{2/3}$. Adding up gives the claim.
\end{proof}

All that matters in Theorem~\ref{thm:polyupper} is that $C_P$ depends only on $P$. The value of $C_P$ obtained this way is very large, and we make no attempt to optimise it, except in the case of the triangle, which we treat next.

\subsection{The triangle}
Let $\Delta_n=\{(x,y)\in\Z^2:x\ge1,\ y\ge1,\ x+y\le n+1\}$; it has $n(n+1)/2$ points and $n$ points on each side, and it is the set of lattice points of $(n-1)\Delta+(1,1)$, $\Delta=\conv\{(0,0),(1,0),(0,1)\}$. As collinearity is invariant under affine maps, $\D(\Delta_n)$ is also the geometric domination number of the triangular array of side $n$ in the triangular (Eisenstein) lattice. For $Q=(x,y)\in\Z^2$ write
\[
\delta_1=x-1,\qquad\delta_2=y-1,\qquad\delta_3=n+1-x-y;
\]
then $Q\in\Delta_n$ if and only if all $\delta_i\ge0$, and $\delta_1+\delta_2+\delta_3=n-1$. Here $A=2$.

\begin{lemma}\label{lem:trianglecorner}
Let $m$ be a prime, $r=\lfloor\sqrt m\rfloor$, $T=4mr$, and suppose $n\ge2T$. Let $S_0=L_m\cap\Delta_n$. Every point of $\Delta_n$ not dominated by $S_0$ lies in one of the three sets $R_{ij}=\{Q\in\Delta_n:\delta_i\le T-1,\ \delta_j\le T-1\}$, $1\le i<j\le3$, and
\[
R_{12}=[1,T]^2,\qquad R_{13}=\phi([1,T]^2),\qquad R_{23}=\psi([1,T]^2),
\]
where $\phi(x,y)=(x,n+2-x-y)$ and $\psi(x,y)=(n+2-x-y,y)$ are affine involutions of $\Z^2$ with linear parts of determinant $-1$. All three sets are contained in $\Delta_n$.
\end{lemma}

\begin{proof}
The first statement is Proposition~\ref{prop:polydom} for the triangle (all pairs of edges are adjacent; the hypothesis $n\ge2T$ is not even needed for this part). Next, $R_{12}=\{1\le x,y\le T\}$, and $[1,T]^2\subseteq\Delta_n$ because $2T\le n+1$. The map $\phi$ satisfies $\phi(x,y)=(\delta_1+1,\delta_3+1)$ for $(x,y)\in\Z^2$, so it maps $R_{13}$ into $[1,T]^2$. Conversely, for $(x,y')\in[1,T]^2$ the point $\phi(x,y')=(x,n+2-x-y')$ has $x\ge1$, second coordinate $n+2-x-y'\ge n+2-2T\ge2$, and $\delta_3=y'-1\ge0$; so it lies in $\Delta_n$, and in $R_{13}$. As $\phi$ is an involution, $R_{13}=\phi([1,T]^2)$. The statement for $R_{23}$ follows by exchanging the coordinates.
\end{proof}

\begin{proof}[Proof of the upper bound $\D(\Delta_n)\le1000n^{2/3}$]
For $n\ge2$ the two columns $x=1$ and $x=2$ form a dominating set of $\Delta_n$ with $2n-1$ points: a point $(x,y)$ with $x\ge3$ lies on the horizontal line through $(1,y)$ and $(2,y)$, both of which are in $\Delta_n$ because $2+y\le x+y\le n+1$. Hence $\D(\Delta_n)\le2n\le1000n^{2/3}$ for $n\le500^3$, and in particular for $n\le124$.

Let $n\ge125$, put $X=0.08\,n^{2/3}\ge2$, and choose a prime $m$ with $X/2<m\le X$. With $r=\lfloor\sqrt m\rfloor$ and $T=4mr$ we have $T\le4X^{3/2}=4\cdot0.08^{3/2}n<0.0906\,n$, so $n\ge2T$. By Lemma~\ref{lem:trianglecorner}, $\D(\Delta_n)\le\abs{S_0}+3\D_T$. The set $S_0$ consists of the points $(mi,mj)$ with $i,j\ge1$ and $i+j\le\lfloor(n+1)/m\rfloor=:K$, so
\[
\abs{S_0}=\binom K2\le\frac{(n+1)^2}{2m^2}<\frac{2(n+1)^2}{X^2}=\frac{2}{0.0064}\Bigl(1+\frac1n\Bigr)^2n^{2/3}\le312.5\cdot\Bigl(\frac{126}{125}\Bigr)^2n^{2/3}<317.6\,n^{2/3}.
\]
By Theorem~\ref{thm:A}, $3\D_T\le3300\,T^{2/3}\le3300\,(4\cdot0.08^{3/2})^{2/3}n^{2/3}=3300\cdot4^{2/3}\cdot0.08\,n^{2/3}<665.3\,n^{2/3}$. Hence $\D(\Delta_n)<983\,n^{2/3}$.
\end{proof}

\subsection{The lower bound}

\begin{proposition}\label{prop:polylower}
Let $P$ be a convex lattice polygon and $n\ge1$. Then
\[
\D(nP\cap\Z^2)\ge c_P\,n^{2/3},\qquad c_P=\Bigl(\frac{\area(P)}{6(W(P)+1)}\Bigr)^{2/3}.
\]
Moreover $\D(\Delta_n)\ge n^{2/3}/6$ for all $n\ge1$.
\end{proposition}

\begin{proof}
Let $X=nP\cap\Z^2$, $W=W(P)$, $\alpha=\area(P)$, and let $S$ be a dominating set of $X$ with $s=\abs S$ elements. By Pick's theorem \cite{BeckRobins2015}, $\abs X=\area(nP)+\tfrac12\abs{\partial(nP)\cap\Z^2}+1>\alpha n^2$. Since $nP$ contains at least three non-collinear lattice points, $s\ge2$. If $s\ge\alpha n^2/2$, then $s\ge c_Pn^{2/3}$ because $\alpha\ge1/2$ and $W\ge1$ imply $\alpha n^{4/3}/2\ge(\alpha/(6(W+1)))^{2/3}$. Otherwise more than $\alpha n^2/2$ points of $X\setminus S$ are covered by the lines determined by $S$. As $X$ lies in a translate of $G_{N}$ with $N=nW+1$, each such line $\ell$ covers fewer than $N/q(\ell)$ points of $X\setminus S$ if it is a lattice line (by Lemma~\ref{lem:linepoints}, since two of its points lie in $S$), and none if it is not. By Lemma~\ref{lem:count} with $\lambda=s/2$, $\Lambda=s^2/2$,
\[
\frac{\alpha n^2}2<N\cdot3s^{3/2}\le3(W+1)n\,s^{3/2},
\]
so $s>(\alpha n/(6(W+1)))^{2/3}=c_Pn^{2/3}$.

For $\Delta_n\subseteq G_n$ we argue in the same way with $N=n$: if $s<n^2/4$, then more than $n(n+1)/2-n^2/4>n^2/4$ points are covered, so $n^2/4<3ns^{3/2}$ and $s>(n/12)^{2/3}>n^{2/3}/6$; and if $s\ge n^2/4$ then $s\ge n^{2/3}/6$ as well.
\end{proof}

This completes the proof of Theorem~\ref{thm:D}. \qed

\subsection{Examples}
\begin{example}[the hexagon]\label{ex:hexagon}
Let $H=\conv\{(0,0),(1,0),(2,1),(2,2),(1,2),(0,1)\}$. Its image under the linear map $(x,y)\mapsto(x-y/2,\sqrt3y/2)$ is a regular hexagon in the triangular lattice, and $nH\cap\Z^2$ corresponds to the hexagonal array of the triangular lattice with $n+1$ points on each side. All six vertices of $H$ are unimodular, the outer normals are $\pm(0,1)$, $\pm(1,0)$ and $\pm(1,-1)$, so $A(H)=2$, $M(H)=1$, $\sigma(H)=6$, $W(H)=2$ and $\area(H)=3$. Theorem~\ref{thm:D} gives $\D(nH\cap\Z^2)=\Theta(n^{2/3})$, with lower bound $(n/6)^{2/3}$ by Proposition~\ref{prop:polylower}.
\end{example}

\begin{example}[a non-unimodular vertex]\label{ex:T31}
Let $P_q=\conv\{(0,0),(q,0),(0,1)\}$ with $q\ge2$. The vertex $(0,1)$ has $e=(0,-1)$, $f=(q,-1)$ and $\det(e,f)=q$; a unimodular subdivision as in Lemma~\ref{lem:subdivision} is given by the rays $(0,-1),(1,-1),(2,-1),\dots,(q,-1)$, since $\det((i,-1),(i+1,-1))=1$; it has $q$ cones, the maximum allowed by the lemma. The vertex $(q,0)$ has $e=(-1,0)$, $f=(-q,1)$ and $\det(e,f)=-1$, so it is unimodular, as is the vertex $(0,0)$. Hence $\sigma(P_q)=q+2$. The corner region at $n(0,1)$ is a thin wedge, which is covered by $q$ affine images of a square grid of side $2T-1$, each of which is sheared by a matrix with entries up to $q$.
\end{example}

\begin{example}[constants for $P_2$]\label{ex:P2constants}
For $P_2=\conv\{(0,0),(2,0),(0,1)\}$ the outer normals are $(0,-1)$, $(-1,0)$ and $(1,2)$, so $A(P_2)=3$; moreover $W(P_2)=2$, $\area(P_2)=1$, and the subdivision of Example~\ref{ex:T31} gives $M(P_2)=2$ and $\sigma(P_2)=4$. Theorem~\ref{thm:polyupper} gives $C_{P_2}=\max\{9\cdot576^{4/3},\,64\cdot144^{4/3}+4400\cdot12^{-2/3}\}<4.92\cdot10^4$, and Proposition~\ref{prop:polylower} gives $c_{P_2}=18^{-2/3}>0.145$. In this example the corner region at the vertex $n(0,1)$ is covered by the two sheared squares $\{n(0,1)+\alpha(0,-1)+\beta(1,-1)\}$ and $\{n(0,1)+\alpha(1,-1)+\beta(2,-1)\}$, $0\le\alpha,\beta\le2T-2$, with $T=6m\lfloor\sqrt m\rfloor$; they are contained in $nP_2$ as soon as $n\ge24T$ (and, as our computations show, for considerably smaller $n$ in practice).
\end{example}

\begin{example}[a vertex of determinant $5$]\label{ex:quad}
Let $K=\conv\{(0,0),(3,0),(2,2),(0,1)\}$, listed counterclockwise. Its primitive outer normals are $(0,-1)$, $(2,1)$, $(-1,2)$ and $(-1,0)$, so $A(K)=3$; moreover $W(K)=3$ and $\area(K)=4$. At the vertex $(2,2)$ the primitive edge vectors are $e=(1,-2)$ and $f=(-2,-1)$, with $\det(e,f)=-5$. The lattice points of the half-open parallelogram $\{\lambda e+\mu f:0\le\lambda,\mu<1\}$ are $0$ and
\[
(0,-1)=\tfrac25e+\tfrac15f,\quad(-1,-1)=\tfrac15e+\tfrac35f,\quad(0,-2)=\tfrac45e+\tfrac25f,\quad(-1,-2)=\tfrac35e+\tfrac45f .
\]
The proof of Lemma~\ref{lem:subdivision} may choose $g=(-1,-1)$, for which $\lambda+\mu=\frac45\le1$; then $\abs{\det(e,g)}=3$ and $\abs{\det(g,f)}=1$. In the cone $\cone(e,g)$ the point $(0,-1)=\frac13e+\frac13g$ splits it into two unimodular cones. The resulting subdivision of the vertex cone has the rays
\[
(1,-2),\ (0,-1),\ (-1,-1),\ (-2,-1),
\]
with consecutive determinants all equal to $-1$; it has $3$ cones, fewer than the bound $D=5$ of the lemma. The vertices $(3,0)$ and $(0,1)$ have determinant $2$ and are subdivided by the rays $(-1,0),(-1,1),(-1,2)$ and $(0,-1),(1,0),(2,1)$, respectively, and $(0,0)$ is unimodular. Hence $\sigma(K)=1+2+3+2=8$ and $M(K)=2$. Theorem~\ref{thm:polyupper} and Proposition~\ref{prop:polylower} give
\[
0.30\,n^{2/3}<\D(nK\cap\Z^2)<1.11\cdot10^5\,n^{2/3}.
\]
In the computations of Section~\ref{subsec:verify} for this polygon with $n\in\{30,60,100\}$, the eight parallelograms built from these rays cover all lattice points of the corner regions, and for $n\ge60$ they lie inside $nK$; for these small $n$ the sublattice $L_m\cap nK$ alone already dominates $nK\cap\Z^2$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.42]
\fill[gray!25] (0,12) -- (0,8) -- (4,4) -- (4,8) -- cycle;
\fill[gray!50] (0,12) -- (4,8) -- (12,4) -- (8,8) -- cycle;
\draw[thick] (0,0) -- (24,0) -- (0,12) -- cycle;
\foreach \x in {0,...,24} { \pgfmathtruncatemacro{\m}{floor((24-\x)/2)} \foreach \y in {0,...,\m} \fill[black!70] (\x,\y) circle (0.07); }
\draw (0,12) -- (0,8) -- (4,4) -- (4,8) -- cycle;
\draw (0,12) -- (4,8) -- (12,4) -- (8,8) -- cycle;
\node[left] at (0,12) {$n(0,1)$};
\node[below] at (0,0) {$(0,0)$};
\node[below] at (24,0) {$n(2,0)$};
\end{tikzpicture}
\caption{The dilate $nP_2$ for $n=12$ and the two lattice parallelograms $\{n(0,1)+\alpha(0,-1)+\beta(1,-1)\}$ and $\{n(0,1)+\alpha(1,-1)+\beta(2,-1)\}$, $0\le\alpha,\beta\le4$, which are unimodular images of $G_5$ and together cover the lattice points of $nP_2$ near the non-unimodular vertex $n(0,1)$ (Lemma~\ref{lem:cornercover}).}
\label{fig:P2corner}
\end{figure}

We verified Propositions~\ref{prop:polydom} and~\ref{prop:boxdom} and Lemmas~\ref{lem:subdivision} and~\ref{lem:cornercover} by computer for several polygons, including $P_2$, $P_3$, $H$ and the quadrilateral $\conv\{(0,0),(3,0),(2,2),(0,1)\}$ (which has a vertex with $\abs{\det(e,f)}=5$), for $n\le110$ and small primes $m$; see Section~\ref{subsec:verify}.

\section{Higher dimensions}\label{sec:cube}

In this section we prove Theorem~\ref{thm:B} and discuss dimensions $d\ge4$. Write $G=[n]^d$ and $\alpha_d=d(d-1)/(2d-1)$; thus $\alpha_2=2/3$, $\alpha_3=6/5$ and $\alpha_4=12/7$.

\subsection{The lower bound in every dimension}

\begin{theorem}\label{thm:cubelower}
For all $d\ge2$ and $n\ge1$,
\[
\D_d(n)\ge\Bigl(\frac{n^{d-1}}{d\,6^{d-1}+1}\Bigr)^{d/(2d-1)} .
\]
In particular $\D_3(n)\ge n^{6/5}/17$ and $\D_4(n)\ge n^{12/7}/48$.
\end{theorem}

\begin{proof}
Let $S$ be a dominating set of $G$ with $s=\abs S\ge1$ elements, and let $R$ denote the right-hand side. If $n=1$, then $R<1\le s$. Let $n\ge2$. Since $\alpha_d<d/2$, we have $R<n^{d/2}\le n^d/2$. Hence we may assume $s\le n^d/2$.

Let $\cL$ be the set of lines determined by $S$; $\abs\cL<s^2/2$. Each $\ell\in\cL$ is a lattice line with $1\le q(\ell)\le n-1$, and by Lemma~\ref{lem:linepoints} it contains at most $(n-1)/q(\ell)+1$ points of $G$, at least two of which lie in $S$; so it contains fewer than $n/q(\ell)$ points of $G\setminus S$. Therefore
\begin{equation}\label{eq:cubecount}
n^d-s\le\sum_{\ell\in\cL}\frac n{q(\ell)} .
\end{equation}
By Lemma~\ref{lem:directions} there are at most $d\,3^{d-1}q^{d-1}$ directions with $q(\ell)=q$, and each of them carries at most $s/2$ lines of $\cL$. For an integer $Q\ge1$ we split the sum in \eqref{eq:cubecount} at $Q$:
\[
\sum_{q(\ell)\le Q}\frac n{q(\ell)}\le\sum_{q=1}^Qd\,3^{d-1}q^{d-1}\cdot\frac s2\cdot\frac nq\le\frac{d\,3^{d-1}}2\,sn\,Q^{d-1},\qquad\sum_{q(\ell)>Q}\frac n{q(\ell)}<\frac{s^2}2\cdot\frac nQ,
\]
where we used $\sum_{q\le Q}q^{d-2}\le Q^{d-1}$. Choose $Q=\lceil s^{1/d}\rceil$, so that $s^{1/d}\le Q\le2s^{1/d}$. Then
\[
n^d-s<\frac{d\,3^{d-1}2^{d-1}}2\,n\,s^{1+(d-1)/d}+\frac12\,n\,s^{2-1/d}=\frac{d\,6^{d-1}+1}2\,n\,s^{(2d-1)/d}.
\]
As $s\le n^d/2$, this gives $n^d/2<\tfrac12(d\,6^{d-1}+1)\,n\,s^{(2d-1)/d}$, i.e.\ $s^{(2d-1)/d}>n^{d-1}/(d\,6^{d-1}+1)$, which is the claim. For $d=3$ we get $s>(n^2/109)^{3/5}$, and $109^{3/5}=e^{0.6\log109}<16.7$; for $d=4$, $s>(n^3/865)^{4/7}$ and $865^{4/7}<47.5$.
\end{proof}

\begin{remark}
The argument is that of Alon \cite[Section~2]{Alon1991}, with the explicit constant. It also applies to dominating sets that are not contained in the grid, in the same way as Theorem~\ref{thm:lowersquare}: lines meeting the grid in at most one point cover at most one point each, which costs only an additional term $s^2/2\le n^d/8$ when $s\le n^{d/2}/2$.
\end{remark}

\subsection{The asymptotic constant in the lower bound}
The constants in Theorems~\ref{thm:lowersquare} and~\ref{thm:cubelower} are wasteful in two places: the number of directions with $q(\ell)=q$ is estimated crudely, and the split point $Q$ is not optimised. Counting directions exactly, with the density $1/\zeta(d)$ of primitive vectors, gives the following asymptotic bound. Here $\zeta$ is the Riemann zeta function.

\begin{proposition}\label{prop:asymlower}
For every $d\ge2$,
\[
\liminf_{n\to\infty}\frac{\D_d(n)}{n^{\alpha_d}}\;\ge\;\kappa_d:=\Bigl(\frac{2(d-1)\,\zeta(d)^{1/d}}{d\,2^{(d-1)/d}}\Bigr)^{d/(2d-1)} .
\]
For $d=2$ the same lower bound holds for $\D^*_n$, and $\kappa_2=(\zeta(2)/2)^{1/3}=(\pi^2/12)^{1/3}=0.9369\ldots$. Numerically, $\kappa_3=0.934\ldots$, $\kappa_4=0.947\ldots$, $\kappa_5=0.958\ldots$, and $\kappa_d\to1$ as $d\to\infty$.
\end{proposition}

\begin{proof}
For $Q\ge1$ let $P(Q)$ be the number of primitive vectors $v\in\Z^d$ with $\norm v_\infty\le Q$. By M\"obius inversion,
\[
P(Q)=\sum_{e=1}^{Q}\mu(e)\Bigl(\bigl(2\lfloor Q/e\rfloor+1\bigr)^d-1\Bigr)=(2Q)^d\sum_{e\le Q}\frac{\mu(e)}{e^d}+O\Bigl(Q^{d-1}\sum_{e\le Q}e^{1-d}\Bigr)=\frac{(2Q)^d}{\zeta(d)}+O(Q^{d-1}\log Q),
\]
where we used $(2\lfloor Q/e\rfloor+1)^d-1=(2Q/e)^d+O((Q/e)^{d-1})$ and $\sum_{e>Q}e^{-d}=O(Q^{1-d})$; for $d=2$ this is the classical estimate for $\sum_{q\le Q}\varphi(q)$ \cite[Theorem~330]{HardyWright2008}. The number of directions of lattice lines with $q(\ell)=q$ is $N(q)=\frac12(P(q)-P(q-1))$. By Abel summation,
\begin{equation}\label{eq:abel}
\sum_{q\le Q}\frac{N(q)}q=\frac{P(Q)}{2Q}+\sum_{q<Q}\frac{P(q)}{2q(q+1)}=\frac{2^{d-1}}{\zeta(d)}\cdot\frac d{d-1}\,Q^{d-1}\,(1+o(1))\qquad(Q\to\infty).
\end{equation}

Now let $S$ be a dominating set of $[n]^d$ with $s=\abs S$ elements; for $d=2$ we allow $S$ to be any finite subset of $\R^2$ dominating $G_n$. By Theorem~\ref{thm:cubelower} (Theorem~\ref{thm:lowersquare} for $\D^*_n$), $s\to\infty$ as $n\to\infty$, and it suffices to consider sets with $s\le n^{\alpha_d}$. As in the proof of Theorem~\ref{thm:lowersquare}, a line determined by $S$ which is not a lattice line contains at most one lattice point, and a lattice line $\ell$ contains at most $(n-1)/q(\ell)+1$ points of $[n]^d$. Since $S$ determines fewer than $s^2/2$ lines,
\begin{equation}\label{eq:asymcount}
n^d\le s+\frac{s^2}2+(n-1)\sum_{q\ge1}\frac{f_q}q,
\end{equation}
where $f_q$ is the number of lattice lines determined by $S$ with $q(\ell)=q$. Parallel lines determined by $S$ are disjoint and contain two points of $S$ each, so $f_q\le\frac s2N(q)$; moreover $\sum_qf_q\le s^2/2$. Let $Q$ be the least integer with $P(Q)\ge2s$. Then
\[
\sum_q\frac{f_q}q\le\sum_{q\le Q}f_q\Bigl(\frac1q-\frac1Q\Bigr)+\frac1Q\sum_qf_q\le\frac s2\sum_{q\le Q}N(q)\Bigl(\frac1q-\frac1Q\Bigr)+\frac{s^2}{2Q}=\frac s2\sum_{q\le Q}\frac{N(q)}q-\frac{sP(Q)}{4Q}+\frac{s^2}{2Q},
\]
and the last two terms together are non-positive by the choice of $Q$. As $s\to\infty$ we have $Q\to\infty$, and $P(Q-1)<2s$ gives $(2Q)^d\le(1+o(1))\,2\zeta(d)s$. Together with \eqref{eq:abel},
\[
\sum_q\frac{f_q}q\le(1+o(1))\,\frac s2\cdot\frac{2^{d-1}d}{(d-1)\zeta(d)}\cdot\frac{(2\zeta(d)s)^{(d-1)/d}}{2^{d-1}}=(1+o(1))\,c_d\,s^{(2d-1)/d},\qquad c_d=\frac{d\,2^{(d-1)/d}}{2(d-1)\,\zeta(d)^{1/d}} .
\]
Since $s\le n^{\alpha_d}$ and $2\alpha_d<d$, the first two terms in \eqref{eq:asymcount} are $o(n^d)$, so $n^{d-1}\le(1+o(1))\,c_d\,s^{(2d-1)/d}$, that is, $s\ge(1-o(1))\,c_d^{-d/(2d-1)}n^{\alpha_d}=(1-o(1))\,\kappa_dn^{\alpha_d}$. For $d=2$, $c_2=\sqrt2/\sqrt{\zeta(2)}=\sqrt{12}/\pi$ and $\kappa_2=(\pi/\sqrt{12})^{2/3}=(\pi^2/12)^{1/3}$. Finally, $c_d\to1$ as $d\to\infty$, since $2^{(d-1)/d}\to2$, $\zeta(d)\to1$ and $d/(d-1)\to1$; hence $\kappa_d\to1$.
\end{proof}

\begin{remark}\label{rem:asymcompare}
Aichholzer, Eppstein and Hainzl \cite[Theorem~3]{AEH2023} count, for each point $p\in S$, the grid points on the lines through $p$ and the other points of $S$; their argument gives $\D_n\ge(c-o(1))n^{2/3}$ with $c=(\pi\sqrt{12}/48)^{2/3}\approx0.37$. The bound $(\pi^2/12)^{1/3}\approx0.937$ of Proposition~\ref{prop:asymlower} comes from counting each line only once and using that parallel lines are disjoint. It is sharp for the counting argument: it is attained by a hypothetical set $S$ which determines $s/2$ lines in each of the $\approx\pi\sqrt{s/12}$ directions of smallest sup-norm, each line meeting $G_n$ in the maximum possible number of points. The sublattice constructions are far from this ideal: $L_m\cap G_n$ is a $k\times k$ grid with $k=\lfloor n/m\rfloor$, and in a direction of sup-norm $q$ it determines only $O(qk)$ lines, much fewer than $s/2=k^2/2$ when $q$ is small.
\end{remark}

\subsection{The upper bound in dimension three}
Throughout this subsection $d=3$, $m$ is a prime, $r=\lfloor m^{2/3}\rfloor$ and $T=2mr$. By Corollary~\ref{cor:short}, for every $Q\in\Z^3$ there is a primitive $v$ with $\norm v_\infty\le r$ such that $Q+\Z v$ meets $L_m$ in one residue class of parameters.

\begin{lemma}\label{lem:cube3rec}
If $n-1\ge T$, then
\[
\D_3(n)\le\lfloor n/m\rfloor^3+12\lceil n/T\rceil\,\D_3(T).
\]
\end{lemma}

\begin{proof}
Let $S_0=L_m\cap[n]^3$, so $\abs{S_0}=\lfloor n/m\rfloor^3$. By Proposition~\ref{prop:boxdom} (with $d=3$, $k=2$ and $r_1=r_2=r_3=r$), every point not dominated by $S_0$ lies in $E=E_{12}\cup E_{13}\cup E_{23}$, where $E_{ij}$ is the set of points $x$ with $x_i,x_j\in[1,T]\cup[n-T+1,n]$. Each $E_{ij}$ is the union of four boxes, each the product of two intervals of length $T$ (in the coordinates $i$ and $j$) and the interval $[1,n]$ (in the third coordinate). Since $T\le n$, each such box is covered by $\lceil n/T\rceil$ translates of $[T]^3$ contained in it: consecutive blocks along the third coordinate, the last one shifted back so as to end at $n$. Hence $E$ is covered by at most $12\lceil n/T\rceil$ translates of $[T]^3$ contained in $[n]^3$. Placing a translate of a minimum dominating set of $[T]^3$ in each of them and adding $S_0$, we obtain a dominating set of $[n]^3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}\textup{(ii)}]
We prove $\D_3(n)\le Cn^{6/5}$ with $C=4\cdot10^{12}$ by induction on $n$.

\emph{Small $n$.} By Lemma~\ref{lem:basic}(c), $\D_3(n)\le2n^2$ for $n\ge2$ (and $\D_3(1)=1$). Now $2n^2\le Cn^{6/5}$ if and only if $n^{4/5}\le2\cdot10^{12}$, which holds for all $n\le2\cdot10^{15}$.

\emph{Induction step.} Let $n>2\cdot10^{15}$ and put $\theta=2^{-12}$ and $X=\theta n^{3/5}$. Then $X>2^{-12}\cdot(2\cdot10^{15})^{3/5}>2$, and we choose a prime $m$ with $X/2<m\le X$. With $r=\lfloor m^{2/3}\rfloor$ and $T=2mr$ we have
\[
4\le T\le2m^{5/3}\le2X^{5/3}=2\theta^{5/3}n=2^{-19}n,
\]
so $n-1\ge T$ and $T<n$. Write $\varepsilon=2^{-19}$. By Lemma~\ref{lem:cube3rec} and the induction hypothesis,
\[
\D_3(n)\le\Bigl(\frac nm\Bigr)^3+12\Bigl(\frac nT+1\Bigr)CT^{6/5}=\Bigl(\frac nm\Bigr)^3+12C\bigl(nT^{1/5}+T^{6/5}\bigr).
\]
For the first term, $n/m<2n/X$, so $(n/m)^3<8n^3/(\theta^3n^{9/5})=2^{39}n^{6/5}<5.498\cdot10^{11}\,n^{6/5}$. For the second, the function $T\mapsto nT^{1/5}+T^{6/5}$ is increasing and $T\le\varepsilon n$, so it is at most $(\varepsilon^{1/5}+\varepsilon^{6/5})n^{6/5}$; here $\varepsilon^{1/5}=2^{-3.8}<0.071795$ and $\varepsilon^{6/5}<2\cdot10^{-7}$, so $12(\varepsilon^{1/5}+\varepsilon^{6/5})<0.86155$. Therefore
\[
\D_3(n)<\bigl(5.498\cdot10^{11}+0.86155\cdot4\cdot10^{12}\bigr)n^{6/5}<3.997\cdot10^{12}\,n^{6/5}<Cn^{6/5}.\qedhere
\]
\end{proof}

\begin{remark}
With $X=\theta n^{3/5}$ the argument closes whenever $8\theta^{-3}\le C\,(1-12\cdot2^{1/5}\theta^{1/3})$ (up to the negligible term $\varepsilon^{6/5}$); the best choice $\theta^{1/3}=0.9/(12\cdot2^{1/5})$ gives $C\approx3.7\cdot10^{12}$, so the constant $4\cdot10^{12}$ is close to what this particular argument can give. The loss comes from two sources: the factor $2^3$ from Bertrand's postulate, and, more seriously, the fact that the edge neighbourhoods are tiled by cubes of side $T$, which costs a factor $\lceil n/T\rceil\approx\theta^{-5/3}$. A more economical treatment of the edge neighbourhoods would be to apply the anisotropic Lemma~\ref{lem:short} directly to the boxes $[T]^2\times[n]$; see Remark~\ref{rem:dge4}.
\end{remark}

Theorem~\ref{thm:B} follows from Theorem~\ref{thm:cubelower} and the upper bound just proved. \qed

\subsection{Dimensions four and higher}

\begin{remark}\label{rem:dge4}
Let $d\ge4$. Proposition~\ref{prop:boxdom} with $r=\lfloor m^{(d-1)/d}\rfloor$ and $m\approx n^{d/(2d-1)}$ shows that the sublattice $L_m\cap[n]^d$, which has about $n^{\alpha_d}$ points, dominates every point of $[n]^d$ except those within distance $T=2mr\approx\varepsilon n$ of two facets in different coordinate directions. The exceptional set is therefore a neighbourhood of the codimension-two skeleton of the cube, of size about $\varepsilon^2n^d$, and it is the union of $4\binom d2$ boxes of the form $[T]^2\times[n]^{d-2}$. For $d=3$ these boxes are thin prisms, and covering them by $O(n/T)$ cubes of side $T$ costs only a constant factor. For $d\ge4$, however, covering a box $[T]^2\times[n]^{d-2}$ by cubes of side $T$ requires $(n/T)^{d-2}$ cubes, and the resulting recursion
\[
\D_d(n)\lesssim n^{\alpha_d}+4\tbinom d2\Bigl(\frac nT\Bigr)^{d-2}\D_d(T)
\]
only closes if $(n/T)^{d-2}T^{\alpha_d}\ll n^{\alpha_d}$, that is, if $\alpha_d>d-2$. This holds for $d\le3$ but fails for $d\ge4$, since $\alpha_4=12/7<2$. One could try instead to treat the boxes $B=[T]^2\times[n]^{d-2}$ directly by Proposition~\ref{prop:boxdom} with anisotropic radii $r_i$ proportional to the side lengths; for a box of volume $V$ with all sides at least of order $V^{1/(2d-1)}$, this produces a sublattice of size of order $V^{(d-1)/(2d-1)}$ dominating everything except neighbourhoods of the codimension-two faces of $B$, and the number of new boxes is only $4\binom d2$ at each step. The difficulty is that after a number of steps some boxes become \emph{flat}, with a side shorter than $V^{1/(2d-1)}$, and for flat boxes the sublattice construction does not apply (Lemma~\ref{lem:short} needs every $r_i\ge1$ when $\prod(r_i+1)>m^{d-1}$ and $r_i\le m-1$). Flat boxes have to be cut into lower-dimensional slices, and then a careful bookkeeping of the shapes of all boxes in the recursion is needed. We have not carried this out, and we leave Alon's question open for $d\ge4$; see Problem~\ref{prob:dge4}.
\end{remark}

\begin{remark}\label{rem:dgeneral}
One might hope to dominate the neighbourhood of the codimension-two skeleton by the sublattice itself, by choosing the short direction more cleverly. Near the face $\{x_i=x_j=1\}$, a direction $v$ produces a long chord as soon as $v_i$ and $v_j$ have the same sign (or one of them vanishes), because then the line runs into the interior of the cube in one of its two directions. However, Lemma~\ref{lem:short} gives no control over the signs of the coordinates of $v$: the short vectors of the lattice $\Lambda_Q$ are determined by $Q$ modulo $m$, and typically $\Lambda_Q$ has, up to sign, only a bounded number of vectors of sup-norm at most $r$, so there is no reason why one of them should have a favourable sign pattern with respect to the two facets near $Q$. This is why the edge neighbourhoods have to be treated separately, and why the size $\approx2d(d-1)\,T^2n^{d-2}$ of the exceptional set matters.
\end{remark}

\section{Multiple domination}\label{sec:kfold}

In this section we prove Theorem~\ref{thm:E} and Corollary~\ref{cor:maximal}. Recall that $S\subseteq G_n$ is $k$-dominating if every point of $G_n\setminus S$ lies on a line containing at least $k$ points of $S$, and that $\Dk k_n$ is the smallest size of a $k$-dominating set. Note that $\Dk k_n\le n^2$ trivially, $\Dk k_n\le kn$ for $k\le n$ by Lemma~\ref{lem:basic}(c), and $\Dk k_n$ is non-decreasing in $k$.

\subsection{The upper bound}

\begin{lemma}\label{lem:kfoldrec}
Let $k\ge2$, let $m$ be a prime, $r=\lfloor\sqrt m\rfloor$ and $T=kmr$. If $n-1\ge T$, then
\[
\Dk k_n\le\lfloor n/m\rfloor^2+4\,\Dk k_T .
\]
\end{lemma}

\begin{proof}
Let $S_0=L_m\cap G_n$. By Proposition~\ref{prop:boxdom} with $d=2$, $r_1=r_2=r$ and $a_1=a_2=n$, every point of $G_n$ that does not lie on a line with $k$ points of $S_0$ lies in one of the four corner squares of side $T$. Let $S$ be the union of $S_0$ and of the images of a minimum $k$-dominating set of $G_T$ in the four corner squares (under the maps used in the proof of Proposition~\ref{prop:squarerec}). Let $p\in G_n\setminus S$. If $p$ lies outside the corner squares, it lies on a line with $k$ points of $S_0\subseteq S$. If $p$ lies in a corner square $C$, then $p$ does not belong to the image $S_C$ of the $k$-dominating set placed in $C$, so it lies on a line containing $k$ points of $S_C\subseteq S$. Hence $S$ is $k$-dominating.
\end{proof}

\begin{proposition}\label{prop:kfoldupper}
For all $n\ge1$ and $k\ge2$, $\Dk k_n\le440\,k^{4/3}n^{2/3}$.
\end{proposition}

\begin{proof}
Fix $k$ and use induction on $n$. Let $C=440$.

\emph{Small $n$.} If $n<k$, then $\Dk k_n\le n^2=n^{4/3}n^{2/3}<k^{4/3}n^{2/3}$. If $k\le n\le C^3k$, then $\Dk k_n\le kn=k\,n^{1/3}n^{2/3}\le Ck^{4/3}n^{2/3}$.

\emph{Induction step.} Let $n>C^3k$ and put $X=\tfrac16(n/k)^{2/3}$. Then $X>C^2/6>2$; let $m$ be a prime with $X/2<m\le X$, $r=\lfloor\sqrt m\rfloor$ and $T=kmr$. We have
\[
T\le km^{3/2}\le kX^{3/2}=6^{-3/2}n<0.069\,n,
\]
so $n-1\ge T$ and $T<n$. By Lemma~\ref{lem:kfoldrec} and induction,
\[
\Dk k_n<\Bigl(\frac{2n}{X}\Bigr)^2+4Ck^{4/3}T^{2/3}\le144\,k^{4/3}n^{2/3}+\frac{4C}{6}\,k^{4/3}n^{2/3}=\Bigl(144+\frac{2C}3\Bigr)k^{4/3}n^{2/3},
\]
using $(2n/X)^2=4\cdot36\,n^2(k/n)^{4/3}$ and $T^{2/3}\le n^{2/3}/6$. Since $144+\tfrac23\cdot440=437.3\ldots<440$, the induction is complete.
\end{proof}

The choice $X=\theta(n/k)^{2/3}$ with $\theta=1/6$ maximises $\theta^2(1-4\theta)$, so $432$ is the best constant obtainable from Lemma~\ref{lem:kfoldrec} with Bertrand's postulate; with Nagura's theorem one gets about $300$.

\subsection{The lower bound}

\begin{proposition}\label{prop:kfoldlower}
For all integers $2\le k\le n$, $\Dk k_n\ge k^{4/3}n^{2/3}/384$.
\end{proposition}

\begin{proof}
Let $S$ be $k$-dominating with $s=\abs S$. If $s\ge n^2/2$, then $s\ge k^{4/3}n^{2/3}/2$ because $k\le n$. Assume $s<n^2/2$. Then more than $n^2/2$ points of $G_n\setminus S$ are covered by the family $\cL_k$ of lines containing at least $k$ points of $S$. By Lemma~\ref{lem:ST},
\[
\abs{\cL_k}\le\Lambda:=256\Bigl(\frac{s^2}{k^3}+\frac sk\Bigr).
\]
Each $\ell\in\cL_k$ is a lattice line; it contains at most $(n-1)/q(\ell)+1$ points of $G_n$, at least $k\ge2$ of which lie in $S$, hence fewer than $n/q(\ell)$ points of $G_n\setminus S$. Lines of $\cL_k$ with the same direction are disjoint and contain $k$ points of $S$ each, so each direction carries at most $s/k$ of them. Lemma~\ref{lem:count} with $\lambda=s/k$ gives
\[
\frac{n^2}2<n\max\Bigl\{6\sqrt{s\Lambda/k},\ \frac{8s}k\Bigr\}.
\]
Now $s\Lambda/k=256(s^3/k^4+s^2/k^2)$, so $\sqrt{s\Lambda/k}\le16(s^{3/2}/k^2+s/k)$, and in both cases
\[
\frac n2<96\Bigl(\frac{s^{3/2}}{k^2}+\frac sk\Bigr).
\]
Hence $s^{3/2}/k^2>n/384$ or $s/k>n/384$. In the first case $s>k^{4/3}n^{2/3}/384^{2/3}\ge k^{4/3}n^{2/3}/384$; in the second, $s>kn/384\ge k^{4/3}n^{2/3}/384$ because $k\le n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:E}]
Combine Propositions~\ref{prop:kfoldupper} and~\ref{prop:kfoldlower}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:maximal}]
Let $S\subseteq G_n$ be a maximal set with no $k+1$ points on a line. For $p\in G_n\setminus S$ the set $S\cup\{p\}$ contains $k+1$ collinear points, and $p$ must be one of them; so $p$ lies on a line with $k$ points of $S$. Thus $S$ is $k$-dominating, and $\abs S\ge\Dk k_n\ge k^{4/3}n^{2/3}/384$.
\end{proof}

\subsection{Multiple domination in lattice polygons}
The methods of Sections~\ref{sec:polygon} and~\ref{sec:kfold} combine without difficulty.

\begin{theorem}\label{thm:kfoldpoly}
Let $P$ be a convex lattice polygon, with $A=A(P)$, $M=M(P)$, $W=W(P)$, $\sigma=\sigma(P)$ and $\alpha=\area(P)$ as in Section~\ref{sec:polygon}. For all integers $n\ge1$ and $k\ge2$,
\[
\Dk k(nP\cap\Z^2)\le\max\Bigl\{(W+1)^2(12A^2M)^{4/3},\ 16W^2(4A^2M)^{4/3}+440\,\sigma(2AM)^{-2/3}\Bigr\}\,k^{4/3}n^{2/3},
\]
and for $2\le k\le n$,
\[
\Dk k(nP\cap\Z^2)\ge\frac{\alpha}{384(W+1)}\,k^{4/3}n^{2/3}.
\]
\end{theorem}

\begin{proof}
\emph{Upper bound.} Let $X=nP\cap\Z^2$ and $X_0=(n/(4kA^2M))^{2/3}$. If $X_0<2$, then $n<2^{3/2}\cdot4kA^2M<12kA^2M$, so $n^{4/3}<(12A^2M)^{4/3}k^{4/3}$, and $\Dk k(X)\le\abs X\le(W+1)^2n^2$ gives the claim. Otherwise choose a prime $m\in(X_0/2,X_0]$, let $r=\lfloor\sqrt m\rfloor$ and $T=kAmr\le kAX_0^{3/2}=n/(4AM)$. Let $Q\in X$ and let $v,c$ be as in Corollary~\ref{cor:short}. If the chord $I_Q$ has length at least $km$, then $Q$ lies on a line with $k$ points of $S_0=L_m\cap X$ (Corollary~\ref{cor:chorddom}). Otherwise Lemma~\ref{lem:polychord} with $L=km$ gives two distinct slacks smaller than $T$; as $2T-2<n$, Lemma~\ref{lem:nonadjacent} shows that the corresponding edges are adjacent, so $Q$ lies in a corner region (defined with this value of $T$). By Lemma~\ref{lem:cornercover} the corner regions are covered by $\sigma$ affine images of $G_{2T-1}$ contained in $X$, and we place in each of them the image of a minimum $k$-dominating set of $G_{2T-1}$. As in the proof of Lemma~\ref{lem:kfoldrec}, the union with $S_0$ is $k$-dominating. Finally $\abs{S_0}\le(4nW/X_0)^2=16W^2(4A^2M)^{4/3}k^{4/3}n^{2/3}$ and, by Proposition~\ref{prop:kfoldupper}, $\Dk k_{2T-1}\le440k^{4/3}(2T)^{2/3}\le440k^{4/3}(n/(2AM))^{2/3}$.

\emph{Lower bound.} Let $S$ be $k$-dominating, $s=\abs S$. By Pick's theorem $\abs X>\alpha n^2$. If $s\ge\alpha n^2/2$ we are done, since $k^{4/3}n^{2/3}\le n^2$. Otherwise more than $\alpha n^2/2$ points of $X\setminus S$ lie on lines with at least $k$ points of $S$. As $X$ lies in a translate of $G_N$ with $N=nW+1\le(W+1)n$, each such line $\ell$ contains fewer than $N/q(\ell)$ points of $X\setminus S$; each direction carries at most $s/k$ such lines, and by Lemma~\ref{lem:ST} there are at most $256(s^2/k^3+s/k)$ of them. Exactly as in the proof of Proposition~\ref{prop:kfoldlower},
\[
\frac{\alpha n^2}2<(W+1)n\cdot96\Bigl(\frac{s^{3/2}}{k^2}+\frac sk\Bigr),
\]
so $s^{3/2}/k^2>\gamma n$ or $s/k>\gamma n$ with $\gamma=\alpha/(384(W+1))<1$. In the first case $s>\gamma^{2/3}k^{4/3}n^{2/3}\ge\gamma k^{4/3}n^{2/3}$, and in the second $s>\gamma kn\ge\gamma k^{4/3}n^{2/3}$.
\end{proof}

In particular, every maximal subset of the triangular array $\Delta_n$ with no $k+1$ collinear points has at least $c\,k^{4/3}n^{2/3}$ points, for an absolute constant $c>0$ and $2\le k\le n$.

\subsection{Multiple domination in higher dimensions}
The counting argument extends to all dimensions. For $d\ge2$ write $\alpha_d=d(d-1)/(2d-1)$ as before.

\begin{proposition}\label{prop:kfoldd}
Let $d\ge2$, $n\ge2$ and $2\le k\le n$. Then
\[
\Dk k_d(n)\;\ge\;\frac{1}{4608\,d\,3^d}\;k^{(3d-2)/(2d-1)}\,n^{\alpha_d}.
\]
\end{proposition}

For $d=2$ the exponent of $k$ is $4/3$, as in Proposition~\ref{prop:kfoldlower} (which has a much better constant); for $d=3$ it is $7/5$.

\begin{proof}
Let $S\subseteq[n]^d$ be $k$-dominating, $s=\abs S$, and put $X_d=4608\,d\,3^d$. Since $k\le n$,
\[
k^{(3d-2)/(2d-1)}n^{\alpha_d}\le n^{(d^2+2d-2)/(2d-1)}\le n^d,
\]
because $d^2+2d-2\le d(2d-1)$ is equivalent to $(d-1)(d-2)\ge0$. Hence we may assume $s<n^d/2$, and then more than $n^d/2$ points of $[n]^d\setminus S$ lie on \emph{$k$-rich} lines, i.e.\ lines containing at least $k$ points of $S$.

A $k$-rich line $\ell$ contains two lattice points, so its direction is represented by a primitive vector $v\in\Z^d$, unique up to sign; let $q=q(\ell)=\norm v_\infty$. If $\abs{v_i}=q$, the $i$-th coordinates of the points of $\ell\cap[n]^d$ form an arithmetic progression with difference $q$ in $[n]$, so $q\le n-1$ and $\abs{\ell\cap[n]^d}\le\lceil n/q\rceil\le2n/q$. The number of primitive directions (up to sign) with $\norm v_\infty=q$ is at most $\frac12((2q+1)^d-(2q-1)^d)\le d(2q+1)^{d-1}\le d(3q)^{d-1}$, and the $k$-rich lines with a given direction are disjoint, so there are at most $s/k$ of them. Finally, the number $L$ of $k$-rich lines satisfies $L\le\Lambda:=256(s^2/k^3+s/k)$. Indeed, choose a linear map $\pi\colon\R^d\to\R^2$ which is injective on $S$ and maps non-collinear triples of $S$ to non-collinear triples (the maps violating one of these finitely many conditions form a finite union of proper algebraic subsets of the space of linear maps). Then $\pi$ maps each $k$-rich line of $S$ into a $k$-rich line of $\pi(S)$, and distinct $k$-rich lines $\ell\ne\ell'$ to distinct lines: otherwise two points of $S\cap\ell$ and a point of $(S\cap\ell')\setminus\ell$ would have collinear images. Now apply Lemma~\ref{lem:ST} to $\pi(S)$.

Let $f_q$ be the number of $k$-rich lines with $q(\ell)=q$, so that $f_q\le\beta q^{d-1}$ with $\beta=d\,3^{d-1}s/k$, and $\sum_qf_q\le\Lambda$. For every integer $Q\ge1$, the number of points on $k$-rich lines is at most
\[
\sum_q f_q\frac{2n}q\le2n\beta\sum_{q\le Q}q^{d-2}+\frac{2n}Q\Lambda\le2n\beta Q^{d-1}+\frac{2n\Lambda}Q .
\]
If $\Lambda<\beta$, take $Q=1$: then $n^d/2<4n\beta$, so $s>k\,n^{d-1}/(8d\,3^{d-1})$, and the claim follows since $8d\,3^{d-1}\le X_d$ and $k\,n^{d-1}\ge k^{(3d-2)/(2d-1)}n^{\alpha_d}$; the last inequality is equivalent to $k^{d-1}\le n^{(d-1)^2}$. If $\Lambda\ge\beta$, take $Q=\lceil(\Lambda/\beta)^{1/d}\rceil\le2(\Lambda/\beta)^{1/d}$. Then
\[
\frac{n^d}2<2^dn\beta^{1/d}\Lambda^{(d-1)/d}+2n\beta^{1/d}\Lambda^{(d-1)/d}=(2^d+2)\,n\,\beta^{1/d}\Lambda^{(d-1)/d}.
\]
We have $\beta^{1/d}\le3d^{1/d}(s/k)^{1/d}\le4.5\,(s/k)^{1/d}$, and $\Lambda\le512\max\{s^2/k^3,s/k\}$.

If $s\ge k^2$, then $\Lambda\le512s^2/k^3$ and $\beta^{1/d}\Lambda^{(d-1)/d}\le4.5\cdot512\,s^{(2d-1)/d}k^{-(3d-2)/d}$, so
\[
s^{(2d-1)/d}>\frac{k^{(3d-2)/d}\,n^{d-1}}{4608\,(2^d+2)}\quad\text{and}\quad s>\bigl(4608(2^d+2)\bigr)^{-d/(2d-1)}k^{(3d-2)/(2d-1)}n^{\alpha_d},
\]
which implies the claim because $4608(2^d+2)\le X_d$ and $d/(2d-1)\le1$. If $s<k^2$, then $\Lambda\le512s/k$ and $\beta^{1/d}\Lambda^{(d-1)/d}\le2304\,s/k$, so $s>k\,n^{d-1}/(4608(2^d+2))$, and we conclude as in the case $\Lambda<\beta$.
\end{proof}

\begin{remark}
We do not know whether the exponent $(3d-2)/(2d-1)$ of $k$ is correct for $d\ge3$. Our upper bound method for $d=3$ (Lemma~\ref{lem:cube3rec}) can be combined with the $k$-fold chord argument as in Lemma~\ref{lem:kfoldrec}, with directions of sup-norm about $m^{2/3}$ and corner prisms of width $T\approx km^{5/3}$; a heuristic balancing of the resulting recursion suggests an upper bound of order $k^{9/5}n^{6/5}$, but we have not carried out the details, and the two exponents of $k$ differ.
\end{remark}

\subsection{Remarks}

\begin{remark}[why $k^{4/3}$]
The exponent $4/3$ of $k$ appears on both sides for related reasons. In the construction, the sublattice must meet the chord through every point in $k$ points, which forces chords of parameter length $km$, hence $m\approx(n/k)^{2/3}$ and $(n/m)^2\approx k^{4/3}n^{2/3}$. In the lower bound, the naive count uses only that $s$ points determine at most $s^2/k^2$ lines with $k$ points each, which leads to $s\gtrsim kn^{2/3}$; the Szemer\'edi--Trotter theorem improves the number of $k$-rich lines to $O(s^2/k^3+s/k)$ \cite{SzemerediTrotter1983,Szekely1997,ClarksonEtAl1990}, and this improvement is exactly what is needed. Conversely, the proof shows that $k$-dominating sets of near-optimal size are near-extremal configurations for the Szemer\'edi--Trotter theorem: if $S$ is $k$-dominating with $s=\abs S\le Ck^{4/3}n^{2/3}$ and $nk\ge16s$, then taking $Q=\lfloor nk/(16s)\rfloor$ in \eqref{eq:countQ} (so that the first term contributes at most $n^2/4$) shows that $S$ determines at least $n^2Q/(4n)\ge c(C)\,s^2/k^3$ lines with $k$ or more points.
\end{remark}

\begin{remark}[$k$ close to $n$]
For $k=n$ the theorem says $\Dk n_n=\Theta(n^2)$. This is also easy to see directly: a point outside an $n$-dominating set $S$ must lie on a line containing $n$ points of $S$, and the only lines with $n$ grid points are the rows, the columns and the two main diagonals, so every point outside $S$ lies on a row, column or main diagonal entirely contained in $S$. For $k=\kappa n$ with $0<\kappa\le1$ fixed, the theorem gives $\Dk k_n=\Theta_\kappa(n^2)$.
\end{remark}

\begin{remark}[comparison with no-$(k+1)$-in-line sets]
Corollary~\ref{cor:maximal} concerns the \emph{smallest} maximal subsets of $G_n$ with no $k+1$ collinear points, which one obtains, for example, by a greedy algorithm run by an adversary. The \emph{largest} such subsets have $kn$ points for every fixed $k\ge3$ and $n\ge n_0(k)$ by the theorem of Ghosal, Goenka, Grebennikov, Keevash, Kwan and Pham \cite{GhosalEtAl2026}, extending earlier results for large $k$ \cite{KovacsNagySzabo2025,GrebennikovKwan2025} and randomised algebraic constructions \cite{KovacsNagySzabo2026}; for $k=2$ the question whether $2n$ points are possible for all large $n$ is the classical no-three-in-line problem. We do not know whether the lower bound of Corollary~\ref{cor:maximal} is of the right order: the $k$-dominating sets constructed in Proposition~\ref{prop:kfoldupper} contain many more than $k$ points on some lines (for instance on the rows through points of the sublattice), and it is not clear whether one can find maximal no-$(k+1)$-in-line sets of size $O_k(n^{2/3})$. For $k=2$ this is the question of Adena, Holton and Kelly \cite{AdenaHoltonKelly1974} and Gardner \cite{Gardner1976}, discussed by Aichholzer, Eppstein and Hainzl \cite{AEH2023}, whether $I_n=o(n)$; the best known upper bounds are of the form $I_n\le(2-o(1))n$ \cite{AEH2023}. See Problem~\ref{prob:independent}.
\end{remark}

\begin{remark}[other notions of domination]
In the theory of domination in graphs \cite{HaynesHedetniemiSlater1998}, $k$-tuple and $k$-fold domination require every vertex outside the set to have at least $k$ neighbours in the set. Geometric $k$-domination as defined here is the analogue for the hypergraph of collinear $(k+1)$-sets, and the queens graph on a chessboard \cite{Cockayne1990,OstergardWeakley2001,Watkins2004} is the graph-theoretic shadow of the case where only horizontal, vertical and diagonal lines are used; for that restricted version of the minimum no-three-in-line problem see Cooper, Pikhurko, Schmitt and Warrington \cite{CooperPikhurkoSchmittWarrington2014}. A different, visibility-based notion was studied recently by Korsky \cite{Korsky2026guarding}: a subset $S$ of a finite set $X$ \emph{guards} $X$ if every point of $X$ sees a point of $S$, that is, the open segment between them contains no point of $X$. Korsky shows that every noncollinear set of $N$ points can be guarded by $O(N^{1/3})$ of its points; for the grid $G_n$, with $N=n^2$, this is of the same order $n^{2/3}$ as $\D_n$, although the two notions are quite different (guarding uses visibility along segments, domination uses incidence with lines spanned by $S$).
\end{remark}

\section{No-three-in-line in lattice simplices}\label{sec:simplex}

In this section we prove Theorem~\ref{thm:F}. For $n,d\ge1$ let
\[
\Delta(n,d)=\{x\in\Z_{\ge0}^{d+1}:x_1+\dots+x_{d+1}=n-1\},
\]
the lattice simplex with $n$ points on each edge; it has $\binom{n+d-1}d$ points. For $d=2$, $\Delta(n,2)$ is affinely equivalent to $\Delta_n$ and to the triangular array of side $n$ in the triangular lattice. The sets $\{x\in\Delta(n,d):x_i=c\}$, $1\le i\le d+1$, $0\le c\le n-1$, are the intersections of $\Delta(n,d)$ with the hyperplanes parallel to its facets; for $d=2$ they are the lines parallel to the three sides.

\subsection{The counting argument}

\begin{theorem}\label{thm:simplex}
Let $k\ge1$ and let $S\subseteq\Delta(n,d)$ meet each set $\{x_i=c\}$ in at most $k$ points. Then
\[
\abs S\le\frac{k(2n+d-1)}{d+1}.
\]
\end{theorem}

\begin{proof}
Write $M=\abs S=k\mu+\rho$ with integers $\mu\ge0$ and $0\le\rho<k$, and put $N=n-1$ and $D=d+1$.

\emph{Step 1.} Fix a coordinate $i$. The multiset $\{x_i(p):p\in S\}$ consists of $M$ non-negative integers in which each value occurs at most $k$ times. Its sum is therefore at least the sum of the $M$ smallest elements of the multiset containing each of $0,1,2,\dots$ exactly $k$ times, namely $k$ copies each of $0,\dots,\mu-1$ and $\rho$ copies of $\mu$:
\[
\sum_{p\in S}x_i(p)\ge k\bigl(0+1+\dots+(\mu-1)\bigr)+\rho\mu=\frac{k\mu(\mu-1)}2+\rho\mu .
\]
Summing over the $D$ coordinates and using $\sum_ix_i(p)=N$ for every $p$ we obtain
\begin{equation}\label{eq:simplexstar}
(k\mu+\rho)N\ge D\Bigl[\frac{k\mu(\mu-1)}2+\rho\mu\Bigr].
\end{equation}

\emph{Step 2.} We show that \eqref{eq:simplexstar} implies $k\mu+\rho\le k(1+2N/D)$, which is the claim since $k(1+2N/D)=k(2n+d-1)/(d+1)$. If $\mu=0$ then $M=\rho\le k-1$ and there is nothing to prove. Let $\mu\ge1$ and define $\eta=1+2N/D-\mu$, so that $D(\mu-1)/2=N-D\eta/2$. Substituting this into \eqref{eq:simplexstar} and cancelling $k\mu N$ gives
\begin{equation}\label{eq:simplexss}
\rho(D\mu-N)\le\frac{k\mu D\eta}2 .
\end{equation}
Note that $D\mu=D+2N-D\eta$.
\begin{itemize}
\item If $\eta<0$, then $D\mu>D+2N>N$, so the left-hand side of \eqref{eq:simplexss} is non-negative while the right-hand side is negative, a contradiction.
\item If $\eta\ge1$, then $M\le k\mu+k-1<k(\mu+1)\le k(\mu+\eta)=k(1+2N/D)$.
\item If $0\le\eta<1$, then $D\mu=D(1-\eta)+2N>2N$, so $D\mu-N>N\ge0$ and $D\mu/(2(D\mu-N))\le1$ (which is equivalent to $D\mu\ge2N$). Hence \eqref{eq:simplexss} gives $\rho\le k\eta\cdot D\mu/(2(D\mu-N))\le k\eta$, and $M\le k(\mu+\eta)=k(1+2N/D)$.\qedhere
\end{itemize}
\end{proof}

\begin{corollary}\label{cor:triangle}
If $S\subseteq\Delta(n,2)$ contains no $k+1$ collinear points, then $\abs S\le k(2n+1)/3$. In particular, a subset of the triangular array of side $n$ with no three collinear points has at most $\lfloor(4n+2)/3\rfloor$ points.
\end{corollary}

\begin{proof}
For $d=2$ each set $\{x_i=c\}$ is contained in a line, so it contains at most $k$ points of $S$. Apply Theorem~\ref{thm:simplex}.
\end{proof}

\begin{corollary}\label{cor:simplexgp}
If $S\subseteq\Delta(n,d)$ contains no $d+1$ points on a common $(d-1)$-dimensional affine subspace of the hyperplane $\sum_ix_i=n-1$, then
\[
\abs S\le\frac{d(2n+d-1)}{d+1}<\frac{2d}{d+1}\,n+d .
\]
\end{corollary}

\begin{proof}
Each set $\{x_i=c\}\cap\{\sum_jx_j=n-1\}$ is a $(d-1)$-dimensional affine subspace, so it contains at most $d$ points of $S$. Apply Theorem~\ref{thm:simplex} with $k=d$, and note $d(d-1)/(d+1)<d$.
\end{proof}

\begin{remark}
Only the $d+1$ families of hyperplanes parallel to the facets are used. A single family gives the bound $\sum_{c=0}^{n-1}\min\{d,\binom{n-1-c+d-1}{d-1}\}\le dn$, and Theorem~\ref{thm:simplex} improves the leading constant from $d$ to $2d/(d+1)$; for the triangle, from $2$ to $4/3$. The argument can be read as a linear programming duality argument: with $\tau=1+2N/D$, assign to each set $\{x_i=c\}$ the weight $y_{i,c}=\max\{0,\tau-c\}/(D+N)$. Then every point $p$ satisfies $\sum_iy_{i,x_i(p)}\ge\sum_i(\tau-x_i(p))/(D+N)=1$, so $\abs S\le k\sum_{i,c}y_{i,c}=kD\sum_{0\le c<\tau}(\tau-c)/(D+N)$, which equals $(2/(d+1)+o(1))kn$ as $n\to\infty$. Step~2 of the proof replaces this fractional count by an exact integer optimisation. Similar weight arguments are used for variants of the no-three-in-line problem on the square grid, see for example \cite{PrellbergCheckerboard}.
\end{remark}

\subsection{Sharpness and the structure of extremal sets}
For the square grid the trivial bound $2n$ is attained for all $n\le46$ and $n\in\{48,50,52\}$ \cite{Flammenkamp1992,Flammenkamp1998}, and it is conjectured to fail for large $n$ \cite{GuyKelly1968,Guy2004,Voutier2026}. For the triangle, Theorem~\ref{thm:simplex} gives a bound strictly smaller than the trivial row bound $2n-1$, and it is attained for small $n$, as the following examples and the computations in Section~\ref{sec:computations} show.

\begin{example}\label{ex:smalltriangles}
We use coordinates $(x,y)$ with $z=n-1-x-y$.
\begin{itemize}
\item $n=2$: the three points $(0,0),(1,0),(0,1)$; bound $\lfloor10/3\rfloor=3$.
\item $n=3$: the four points $(0,0),(1,0),(0,1),(1,1)$; the six pairs span the six lines $y=0$, $x=0$, $y=x$, $x+y=1$, $x=1$ and $y=1$, each containing exactly two of the points; bound $\lfloor14/3\rfloor=4$.
\item $n=4$: the six points $(0,1),(0,2),(1,2),(2,1),(2,0),(1,0)$, the permutations of $(0,1,2)$ in the coordinates $(x,y,z)$. They are the vertices, in this order, of a hexagon with edge vectors $(0,1),(1,0),(1,-1),(0,-1),(-1,0),(-1,1)$; consecutive cross products all equal $-1$, so the hexagon is strictly convex and no three of its vertices are collinear. The bound is $\lfloor18/3\rfloor=6$.
\end{itemize}
\end{example}

Equality in Theorem~\ref{thm:simplex} forces a rigid structure when $n\equiv1\pmod 3$.

\begin{proposition}\label{prop:equality}
Let $n=3j+1$ and let $S\subseteq\Delta(n,2)$ have no three collinear points and $\abs S=4j+2=\lfloor(4n+2)/3\rfloor$. Then for each $i\in\{1,2,3\}$, the multiset $\{x_i(p):p\in S\}$ consists of exactly two copies of each of $0,1,\dots,2j$. In particular, each of the $3(2j+1)$ lines $\{x_i=c\}$ with $0\le c\le2j$ contains exactly two points of $S$, and the lines $\{x_i=c\}$ with $c>2j$ contain none.
\end{proposition}

\begin{proof}
Here $k=2$, $N=3j$, $D=3$, $M=4j+2$, $\mu=2j+1$ and $\rho=0$. The two sides of \eqref{eq:simplexstar} are $(4j+2)\cdot3j=12j^2+6j$ and $3\cdot(2j+1)\cdot2j=12j^2+6j$, so equality holds in \eqref{eq:simplexstar}, and therefore in Step~1 for each coordinate. Equality in Step~1 means that the multiset $\{x_i(p)\}$ is the multiset of the $M$ smallest available values, that is, two copies each of $0,\dots,2j$.
\end{proof}

For $n=3j$ and $n=3j+2$ the same computation leaves a slack of $2j$ and $j$, respectively, in \eqref{eq:simplexstar}, so extremal configurations are less constrained. Proposition~\ref{prop:equality} explains why the bound is harder to attain when $n\equiv1\pmod3$: our computations show that the maximum is $\lfloor(4n+2)/3\rfloor$ for $n\in\{4,7,16\}$ but only $\lfloor(4n+2)/3\rfloor-1$ for $n\in\{10,13\}$, while for $n\not\equiv1\pmod 3$, $n\le18$, the bound is always attained; see Table~\ref{tab:n3ltri} and Conjecture~\ref{conj:n3ltri}.

\subsection{The integral form of the bound}
The proof of Theorem~\ref{thm:simplex} shows more than its statement: $\abs S$ is at most the largest integer $M=k\mu+\rho$ ($0\le\rho<k$) satisfying \eqref{eq:simplexstar}. Rounding $k(2n+d-1)/(d+1)$ down loses this information in some residue classes. We record two cases.

\begin{proposition}\label{prop:simplexint}
\begin{enumerate}
\item[\rm(a)] Let $d=3$ and $k=2$. If $S\subseteq\Delta(n,3)$ meets every plane parallel to a facet in at most two points, then $\abs S\le2\lceil n/2\rceil$.
\item[\rm(b)] Let $d=2$ and $k=3$. If $S\subseteq\Delta_n$ meets every line parallel to a side in at most three points, then $\abs S\le2n+1$ if $n\equiv1\pmod3$, and $\abs S\le2n$ otherwise.
\end{enumerate}
\end{proposition}

\begin{proof}
In both cases Theorem~\ref{thm:simplex} gives the bound $n+1$, respectively $2n+1$, and we have to exclude $\abs S=n+1$ for even $n$ in (a) and $\abs S=2n+1$ for $n\not\equiv1\pmod3$ in (b). We use \eqref{eq:simplexstar} with $N=n-1$.

(a) Here $D=4$. If $n$ is even and $M=n+1$, then $\mu=n/2$ and $\rho=1$, and \eqref{eq:simplexstar} reads $(n+1)(n-1)\ge4\bigl[\frac n2(\frac n2-1)+\frac n2\bigr]=n^2$, which is false.

(b) Here $D=3$. If $n=3j$ and $M=6j+1$, then $\mu=2j$, $\rho=1$, and \eqref{eq:simplexstar} reads $(6j+1)(3j-1)\ge3\bigl[3j(2j-1)+2j\bigr]$, that is, $18j^2-3j-1\ge18j^2-3j$, which is false. If $n=3j+2$ and $M=6j+5$, then $\mu=2j+1$, $\rho=2$, and \eqref{eq:simplexstar} reads $(6j+5)(3j+1)\ge3\bigl[3j(2j+1)+2(2j+1)\bigr]$, that is, $18j^2+21j+5\ge18j^2+21j+6$, which is false.
\end{proof}

For $n=3j+1$ in (b), \eqref{eq:simplexstar} holds with equality at $M=6j+3$, as in Proposition~\ref{prop:equality}. Using SAT, we computed the largest subsets of $\Delta(n,3)$ meeting every plane parallel to a facet in at most $k$ points, for $k=2$ and $n\le9$ and for $k=3$ and $n\le8$, and the largest subsets of $\Delta_n$ with at most three points on each line parallel to a side, for $n\le13$. With one exception, every maximum equals the largest $M\le\abs{\Delta(n,d)}$ allowed by \eqref{eq:simplexstar}:
\begin{itemize}
\item for $d=3$ and $k=2$ the maxima are $2,4,4,6,6,8,8,10$ for $n=2,\dots,9$, which is $2\lceil n/2\rceil$, so Proposition~\ref{prop:simplexint}(a) is sharp in this range;
\item for $d=3$ and $k=3$ the maxima are $4,6,7,9,10,12,13$ for $n=2,\dots,8$, which is $\lfloor3(n+1)/2\rfloor$, the bound of Theorem~\ref{thm:simplex};
\item for $d=2$ and $k=3$ the maxima are $3,6,8,10,12,15,16,18,21,22,24,27$ for $n=2,\dots,13$, which agrees with Proposition~\ref{prop:simplexint}(b) for $3\le n\le13$, $n\ne4$ (for $n=2$ the array has only three points). For $n=4$ the bound $9$ is not attained: the three sides of $\Delta_4$ each contain four points, and removing a single point of the $10$-point array shortens at most two of them.
\end{itemize}
By contrast, for $d=2$ and $k=2$ the bound fails to be attained at $n=10$ and $n=13$ (Table~\ref{tab:n3ltri}), both in the equality case $n\equiv1\pmod3$. For $k=3$ the equality case $n\in\{7,10,13\}$ is attained. So the rigidity of Proposition~\ref{prop:equality} is an obstruction for $k=2$ but apparently not for $k=3$, where there is more room to arrange three points on each of the lines.

\begin{remark}[lower bounds]
The triangle $\Delta(n,2)$ contains an affine copy of the square grid $G_{\lceil n/2\rceil}$, namely $\{0\le x,y\le(n-1)/2\}$. Hence the construction of Hall, Jackson, Sudbery and Wild \cite{HallJacksonSudberyWild1975} yields no-three-in-line subsets of size $(3/4-o(1))n$, and the maximum lies between $(3/4-o(1))n$ and $(4/3)n+O(1)$. Using instead the modular constructions based on conics (going back to Erd\H{o}s, see \cite{Roth1951}) directly in the triangle one can improve the lower bound; we have not pursued this, and we do not know the asymptotic behaviour of the maximum (Problem~\ref{prob:n3ltri}).
\end{remark}

\section{Supersaturation of collinear tuples}\label{sec:supersat}

For a finite set $S\subset\Z^d$ and $k\ge2$ let $t_k(S)$ be the number of $k$-element subsets of $S$ contained in a line. In this section we prove Theorem~\ref{thm:G}.

\subsection{Background}
Supersaturation results state that a set which is larger than the extremal threshold for some configuration contains not just one but many copies of it; the classical examples are the Erd\H{o}s--Simonovits theorem for graphs and hypergraphs \cite{ErdosSimonovits1983} and Varnavides' theorem for arithmetic progressions \cite{Varnavides1959}. In discrete geometry, the structure of point sets spanning many collinear triples, or few ordinary lines, is a central theme; see for example Green and Tao \cite{GreenTao2013} and the survey \cite{BrassMoserPach2005}. Supersaturation statements are the key input of the hypergraph container method \cite{BaloghMorrisSamotij2015,SaxtonThomason2015,BaloghMorrisSamotijICM2018}. Balogh and Solymosi \cite{BaloghSolymosi2018} used containers to construct, for every $\varepsilon>0$, sets of $n$ points in the plane with no four on a line whose largest subset in general position has at most $n^{5/6+o(1)}$ points; this improved the upper bound $o(n)$ of F\"uredi \cite{Furedi1991}, which relied on the density Hales--Jewett theorem \cite{FurstenbergKatznelson1991,HalesJewett1963}. The construction projects a random subset of a hypergraph on the grid $[n]^3$ (or $[n]^k$) to the plane, and the crucial supersaturation lemma \cite[Section~4]{BaloghSolymosi2018} states that every set $S\subseteq[n]^3$ with $\abs S=n^{3-s}$, $0\le s<1$, spans at least
\[
\frac{n^{6-4s}}{3\cdot10^9\log n}
\]
collinear triples, for $n$ sufficiently large. Their proof uses a family of lines whose directions have a prime first coordinate in a dyadic range, and the factor $\log n$ comes from the density of the primes. Roche-Newton \cite[Theorem~4]{RocheNewton2026} recently showed that this is sharp up to the logarithm: for every prime $p\equiv3\pmod4$ and every $r\ge1$ there is a set $S\subseteq[pr]^3$ with $\abs S=p^2r^3$ and $t_3(S)=O(p^2r^6)$, namely the sum of the quadric $\{(x,y,x^2+y^2)\}\subset\mathbb F_p^3$, lifted to $\{0,\dots,p-1\}^3$, and the dilated cube $p\{0,\dots,r-1\}^3$. The quadric itself contains no three collinear points, which also gives the classical construction of large sets in general position in $[p]^3$ due to P\'or and Wood \cite{PorWood2007}. For $n=pr$ and $\abs S=M=p^2r^3$ we have $M^4/n^6=p^2r^6$, so Theorem~\ref{thm:G} shows that Roche-Newton's construction is optimal up to a constant factor.

\subsection{A family of directions}
For $j\ge0$ let $q=2^j$ and let $V_j$ be the set of vectors $v\in\Z^d$ with
\[
1\le v_1,v_2\le q,\qquad\gcd(v_1,v_2)=1,\qquad\max(v_1,v_2)>q/2,\qquad\abs{v_i}\le q\ (3\le i\le d).
\]
Put $V=\bigcup_{j\ge0}V_j$.

\begin{lemma}\label{lem:Vj}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every $v\in V_j$ is primitive, and $\norm v_1\le dq$.
\item The sets $V_j$ are pairwise disjoint, and no two distinct vectors of $V$ are parallel.
\item $\abs{V_j}\ge2^{d-4}q^d$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Already $\gcd(v_1,v_2)=1$, and each coordinate has absolute value at most $q$.

(b) The value $\max(v_1,v_2)$ lies in $(2^{j-1},2^j]$, which determines $j$. Parallel primitive vectors are equal or opposite, and $v_1>0$ excludes opposite vectors.

(c) The number of pairs $(a,b)\in[q]^2$ with a common prime factor $p$ is $\lfloor q/p\rfloor^2\le q^2/p^2$. Hence the number $c(q)$ of coprime pairs in $[q]^2$ satisfies $c(q)\ge q^2(1-\sum_pp^{-2})$, the sum running over all primes. Now
\[
\sum_pp^{-2}<\frac14+\frac19+\frac1{25}+\sum_{\substack{k\ge7\\ k\text{ odd}}}\frac1{k^2}<\frac14+\frac19+\frac1{25}+\frac12\sum_{\substack{k\ge7\\ k\text{ odd}}}\Bigl(\frac1{k-1}-\frac1{k+1}\Bigr)=\frac14+\frac19+\frac1{25}+\frac1{12}<0.4845,
\]
so $c(q)>0.515\,q^2$. At most $(q/2)^2$ pairs have $\max(a,b)\le q/2$, so at least $0.265\,q^2\ge q^2/4$ coprime pairs have $\max(a,b)>q/2$; for $q=1$ the pair $(1,1)$ qualifies. The remaining $d-2$ coordinates can be chosen in $(2q+1)^{d-2}\ge(2q)^{d-2}$ ways. Hence $\abs{V_j}\ge(q^2/4)(2q)^{d-2}=2^{d-4}q^d$.
\end{proof}

The true value of $\sum_pp^{-2}$ is $0.4522\ldots$ \cite{HardyWright2008}, but the crude bound suffices.

\subsection{Lines in a given direction}

\begin{lemma}\label{lem:Nv}
Let $v\in\Z^d$ be primitive. The number $N_v$ of lines with direction $v$ that meet $[n]^d$ satisfies $N_v\le\norm v_1n^{d-1}$.
\end{lemma}

\begin{proof}
The lines with direction $v$ meeting $[n]^d$ partition $[n]^d$. Each such line $\ell$ meets $[n]^d$ in consecutive terms of an arithmetic progression with difference $v$ (Lemma~\ref{lem:linepoints}), so it contains exactly one point $p\in[n]^d$ with $p-v\notin[n]^d$. If $p\in[n]^d$ and $p-v\notin[n]^d$, then $p_i-v_i\notin[1,n]$ for some $i$ with $v_i\ne0$, which restricts $p_i$ to at most $\abs{v_i}$ values. Hence $N_v\le\sum_i\abs{v_i}n^{d-1}$.
\end{proof}

\subsection{Convexity}
Let $f(x)=x(x-1)\cdots(x-k+1)/k!$ for $x\ge k-1$ and $f(x)=0$ for $x\le k-1$. On $[k-1,\infty)$, $f$ is a polynomial all of whose roots lie in $[0,k-1]$, so by the Gauss--Lucas theorem (or Rolle's theorem) all roots of $f'$ and $f''$ lie in $[0,k-1]$ as well; hence $f$, $f'$ and $f''$ are non-negative on $[k-1,\infty)$. Since $f(k-1)=0$ and $f'(k-1)\ge0$, $f$ is convex and non-decreasing on $\R$, and $f(m)=\binom mk$ for every integer $m\ge0$. As $f$ is convex with $f(0)=0$, the function $x\mapsto f(x)/x$ is non-decreasing on $(0,\infty)$; equivalently, $N\mapsto Nf(M/N)=M\cdot f(M/N)/(M/N)$ is non-increasing in $N>0$. Finally, for $x\ge2k$ we have $f(x)\ge(x-k+1)^k/k!\ge(x/2)^k/k!$.

\begin{lemma}\label{lem:tv}
Let $S\subseteq[n]^d$ with $\abs S=M$, let $v\in V_j$ with $q=2^j$, and let $t_v$ be the number of $k$-subsets of $S$ contained in a line of direction $v$. If $M\ge2kd\,q\,n^{d-1}$, then
\[
t_v\ge\frac{M^k}{2^kk!\,(dq)^{k-1}n^{(d-1)(k-1)}} .
\]
\end{lemma}

\begin{proof}
Let $\ell_1,\dots,\ell_N$ ($N=N_v$) be the lines of direction $v$ meeting $[n]^d$, and $x_i=\abs{S\cap\ell_i}$, so that $\sum_ix_i=M$. By Jensen's inequality and the monotonicity of $N\mapsto Nf(M/N)$, with $N'=dqn^{d-1}\ge N$ (Lemmas~\ref{lem:Vj}(a) and~\ref{lem:Nv}),
\[
t_v=\sum_{i=1}^Nf(x_i)\ge Nf(M/N)\ge N'f(M/N').
\]
Since $M/N'\ge2k$, we get $t_v\ge N'(M/(2N'))^k/k!$, which is the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:G}}
A collinear $k$-subset with $k\ge2$ lies on exactly one line, so it is counted in $t_v$ for at most one $v\in V$, by Lemma~\ref{lem:Vj}(b). Hence $t_k(S)\ge\sum_{v\in V}t_v$.

Let $J\ge0$ be the largest integer with $2^J\le M/(2kd\,n^{d-1})$; it exists by the hypothesis $M\ge2kd\,n^{d-1}$, and $2^J>M/(4kd\,n^{d-1})$. For $0\le j\le J$ Lemma~\ref{lem:tv} applies with $q=2^j$, and together with Lemma~\ref{lem:Vj}(c) it gives
\[
\sum_{v\in V_j}t_v\ge2^{d-4}2^{jd}\cdot\frac{M^k}{2^kk!\,d^{k-1}2^{j(k-1)}n^{(d-1)(k-1)}}=A\,\frac{M^k}{n^{(d-1)(k-1)}}\,2^{j(d-k+1)},
\]
with $A=2^{d-4-k}/(k!\,d^{k-1})$. Therefore
\[
t_k(S)\ge A\,\frac{M^k}{n^{(d-1)(k-1)}}\sum_{j=0}^J2^{j(d-k+1)} .
\]
\begin{enumerate}[label=(\roman*)]
\item If $k\le d$, the sum is at least its last term $2^{J(d-k+1)}>(M/(4kd\,n^{d-1}))^{d-k+1}$, and we use $M^kM^{d-k+1}=M^{d+1}$ and $n^{(d-1)(k-1)}n^{(d-1)(d-k+1)}=n^{d(d-1)}$.
\item If $k=d+1$, the sum equals $J+1>\log_2(M/(4kd\,n^{d-1}))+1=\log_2(M/(2kd\,n^{d-1}))$, and $M^k/n^{(d-1)(k-1)}=M^{d+1}/n^{d(d-1)}$.
\item If $k\ge d+2$, the sum is at least its first term $1$.
\end{enumerate}
This proves Theorem~\ref{thm:G}. For $d=k=3$ we have $A=2^{-4}/(6\cdot9)=1/864$, $(4kd)^{-1}=1/36$ and $864\cdot36=31104$, with threshold $2kd\,n^{d-1}=18n^2$; for $d=2$ and $k=3$ (case (ii)) we have $A=2^{-5}/(6\cdot4)=1/768$ and threshold $12n$. \qed

\subsection{Sharpness}
\begin{remark}
\begin{enumerate}[label=(\alph*)]
\item For $S=[n]^d$, i.e.\ $M=n^d$, the three bounds of Theorem~\ref{thm:G} read $\Omega(n^{2d})$, $\Omega(n^{2d}\log n)$ and $\Omega(n^{k+d-1})$, respectively, and these orders are correct: Balogh and Solymosi \cite[Claim~4.1]{BaloghSolymosi2018} show by a dyadic decomposition according to the number of points per line that the hypergraph of collinear $k$-subsets of $[n]^d$ has $O(n^{2d})$, $O(n^{2d}\log n)$ and $O(n^{k+d-1})$ edges in the three ranges (their parameters $r$ and $k$ correspond to our $k$ and $d$; their claim is stated for $k\le2d$, and for larger $k$ the same dyadic count applies). In particular the logarithm in case (ii) cannot be removed. For $d=2$ and $k=3$, the number of collinear triples in $G_n$ is $\Theta(n^4\log n)$; an exact formula in terms of a gcd sum is recorded in \cite{OEISA000938}.
\item For $d=k=3$ and Roche-Newton's sets with $n=pr$ and $M=p^2r^3$ we have $M\ge18n^2$ as soon as $r\ge18$, and the bound $M^4/(31104\,n^6)=p^2r^6/31104$ matches $t_3(S)=O(p^2r^6)$ up to the constant.
\item Some threshold of order $n^{d-1}$ is necessary, at least for $k=3$ and $d\in\{2,3\}$: there are subsets of $G_n$ of size $(3/2-o(1))n$ with no three collinear points \cite{HallJacksonSudberyWild1975}, and subsets of $[n]^3$ of size $\Omega(n^2)$ with no three collinear points \cite{PorWood2007}; see \cite{Lefmann2008,BrassKnauer2003} for related constructions of lattice sets with few points on lines or hyperplanes in higher dimensions.
\end{enumerate}
\end{remark}

\begin{remark}
The improvement over \cite{BaloghSolymosi2018} has two sources. First, primitivity of the direction vectors is obtained from coprimality of the first two coordinates, which holds for a positive proportion of pairs, instead of from primality of the first coordinate, which holds only for a proportion $1/\log q$. Second, all dyadic scales $q\le M/(2kd\,n^{d-1})$ are summed; for $k\le d$ the largest scale dominates, for $k=d+1$ all scales contribute equally (whence the logarithm), and for $k\ge d+2$ the smallest scale dominates. Since the container method only needs supersaturation at the level of exponents, Theorem~\ref{thm:G} does not change the exponent $5/6$ in the Balogh--Solymosi theorem; it removes logarithmic factors from intermediate estimates and shows that the supersaturation input cannot be improved, in accordance with Roche-Newton's conclusion that a better exponent requires a different method \cite{RocheNewton2026}.
\end{remark}

\section{Sets without non-degenerate parallelograms}\label{sec:parallelogram}

A \emph{non-degenerate parallelogram} is a set of four distinct points $a,b,b',a'\in\R^d$, not all on a line, with $a-b=a'-b'$. Let $F_d(n)$ be the largest size of a subset of $[n]^d$ containing no non-degenerate parallelogram. If degenerate parallelograms (four collinear points, or three-term progressions counted with multiplicity) are also excluded, the condition becomes: all sums $x+y$ with $x,y\in S$ are distinct up to order. Such sets are \emph{Sidon sets} (or $B_2$-sets) in $\Z^d$. Their theory goes back to Sidon and Erd\H{o}s and Tur\'an \cite{ErdosTuran1941}; see O'Bryant's bibliography \cite{OBryant2004} and \cite[Chapter~4]{TaoVu2006}. The largest Sidon subset of $[n]$ has $(1+o(1))\sqrt n$ elements by the constructions of Singer \cite{Singer1938} and Bose and Chowla \cite{BoseChowla1962} and the upper bound of Erd\H{o}s and Tur\'an \cite{ErdosTuran1941}; Lindstr\"om \cite{Lindstrom1972} and Cilleruelo \cite{Cilleruelo2010} studied Sidon sets in $[n]^d$, whose maximum size is of order $n^{d/2}$. In the plane, Jánosik, Nádor, Nagy and Simon \cite{JanosikNadorNagySimon2026} recently proved $F_2(n)=2n-1$, whereas Sidon subsets of $[n]^2$ have at most $n+O(n^{2/3})$ points \cite{Lindstrom1972}; so in the plane, allowing degenerate parallelograms changes the answer by a constant factor close to $2$. In this section we prove Theorem~\ref{thm:H}: for $d\ge3$ the largest parallelogram-free sets are, up to a constant factor, no larger than Sidon sets.

\subsection{The upper bound}
Let $P\subseteq[n]^d$ contain no non-degenerate parallelogram. For $w\in\Z^d\setminus\{0\}$ let $r(w)=\#\{(a,b)\in P^2:a-b=w\}$; then $\sum_{w\ne0}r(w)=\abs P(\abs P-1)$.

\begin{lemma}\label{lem:paraline}
Let $w\ne0$. All pairs $(a,b)\in P^2$ with $a-b=w$ lie on one common line parallel to $w$.
\end{lemma}

\begin{proof}
Each such pair spans a line parallel to $w$. Suppose $(a,b)$ and $(a',b')$ are two such pairs on different lines $\ell\ne\ell'$. Then $a,b\in\ell$ and $a',b'\in\ell'$; the lines are parallel and distinct, so the four points are distinct and not all collinear, and $a-b=a'-b'$: a non-degenerate parallelogram in $P$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:parapairs}
Write $w=kv$ with $v$ primitive and $k\ge1$, let $q=\norm v_\infty$ and $L(v)=\lfloor(n-1)/q\rfloor+1$. Then $r(kv)\le\max\{L(v)-k,0\}$.
\end{lemma}

\begin{proof}
A line of direction $v$ contains at most $L(v)$ points of $[n]^d$, and they are consecutive terms $x_0,x_0+v,\dots,x_0+(L'-1)v$ of a progression, $L'\le L(v)$ (Lemma~\ref{lem:linepoints}). The ordered pairs among them with difference $kv$ are $(x_0+(i+k)v,x_0+iv)$, $0\le i\le L'-k-1$, so there are $\max\{L'-k,0\}$ of them. By Lemma~\ref{lem:paraline} all pairs of $P$ with difference $kv$ lie on one such line.
\end{proof}

\begin{proposition}\label{prop:paraupper}
For $d\ge3$ and $n\ge1$, $F_d(n)<\sqrt{2d\,3^{d-1}}\,n^{d/2}+1$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:parapairs},
\[
\abs P(\abs P-1)=\sum_{v}\sum_{k\ge1}r(kv)\le\sum_v\sum_{k=1}^{L(v)-1}(L(v)-k)=\sum_v\binom{L(v)}2,
\]
where $v$ runs over the primitive vectors with $1\le\norm v_\infty\le n-1$ (for $\norm v_\infty\ge n$ we have $L(v)=1$). For such $v$ with $\norm v_\infty=q$ we have $L(v)-1\le(n-1)/q$ and $L(v)\le2(n-1)/q$, so $\binom{L(v)}2\le(n-1)^2/q^2$. By Lemma~\ref{lem:directions} there are at most $2d\,3^{d-1}q^{d-1}$ vectors of sup-norm $q$. Hence, using $d\ge3$,
\[
\abs P(\abs P-1)\le2d\,3^{d-1}(n-1)^2\sum_{q=1}^{n-1}q^{d-3}\le2d\,3^{d-1}(n-1)^2(n-1)^{d-2}<2d\,3^{d-1}n^d.
\]
So $(\abs P-1)^2<2d\,3^{d-1}n^d$, which is the claim.
\end{proof}

\begin{remark}
For $d=2$ the same argument gives only $\abs P^2\lesssim n^2\sum_{q<n}q^{-1}\approx n^2\log n$, that is $F_2(n)=O(n\sqrt{\log n})$; the sharp bound $2n-1$ of \cite{JanosikNadorNagySimon2026} requires a different argument. The weak point is Lemma~\ref{lem:parapairs}: in the plane, a line with many points of $P$ contributes many pairs with the same difference, and these are not excluded by the definition. For $d\ge3$ there are so many directions that the trivial bound per direction already suffices.
\end{remark}

\subsection{The lower bound}

\begin{lemma}[Erd\H{o}s--Tur\'an]\label{lem:erdosturan}
Let $p$ be an odd prime. For $0\le k\le p-1$ let $s_k\in\{0,\dots,p-1\}$ be the residue of $k^2$ modulo $p$ and $a_k=2pk+s_k$. Then $A_p=\{a_0,\dots,a_{p-1}\}$ is a set of $p$ integers in $[0,2p^2-p-1]$ such that $a_i+a_j=a_k+a_l$ implies $\{i,j\}=\{k,l\}$.
\end{lemma}

\begin{proof}
If $a_i+a_j=a_k+a_l$, then $2p(i+j-k-l)=s_k+s_l-s_i-s_j$, and the right-hand side has absolute value at most $2(p-1)<2p$. So both sides vanish: $i+j=k+l$ and $i^2+j^2\equiv k^2+l^2\pmod p$. Squaring the first relation and subtracting the second gives $2ij\equiv2kl$, so $ij\equiv kl$ as $p$ is odd. Then
\[
(i-k)(i-l)=i^2-i(k+l)+kl\equiv i^2-i(i+j)+ij=0\pmod p,
\]
so $p$ divides $i-k$ or $i-l$; since $0\le i,k,l<p$, we get $i=k$ or $i=l$, and then $j$ is the other element. Finally $a_{p-1}\le2p(p-1)+p-1=2p^2-p-1$.
\end{proof}

\begin{proposition}\label{prop:paralower}
For $d\ge1$ and $n\ge1$, $[n]^d$ contains a Sidon set, and in particular a set without any (degenerate or non-degenerate) parallelogram, with more than $n^{d/2}/(2\sqrt2)$ elements, unless $n^{d/2}/(2\sqrt2)<2$, in which case it contains one with $\min(n^d,2)>n^{d/2}/(2\sqrt2)$ elements.
\end{proposition}

\begin{proof}
Let $\delta:\{0,\dots,n^d-1\}\to\{0,\dots,n-1\}^d$ be the base-$n$ digit map; it is a bijection whose inverse is the restriction of the linear map $\Lambda(y)=\sum_iy_in^{i-1}$. If $A\subseteq[0,n^d-1]$ has the property of Lemma~\ref{lem:erdosturan}, then $P=\delta(A)+(1,\dots,1)\subseteq[n]^d$ contains no four distinct points $a,b,b',a'$ with $a-b=a'-b'$: such points would give $a+b'=a'+b$, and applying $\Lambda$ after subtracting $(1,\dots,1)$ would give a relation $x_1+x_2=x_3+x_4$ in $A$ with $\{x_1,x_2\}\ne\{x_3,x_4\}$. Similarly $P$ has no relation $a+b=2c$ with $a\ne b$, so $P$ is a Sidon set.

If $n^d<32$, then $n^{d/2}/(2\sqrt2)<2$, and any set of $\min(n^d,2)$ points will do (for $n=1$ the bound $1/(2\sqrt2)$ is less than $1$). If $n^d\ge32$, let $Y=(n^d/2)^{1/2}\ge4$ and $k=\lfloor Y/2\rfloor\ge2$. By Bertrand's postulate there is a prime $p$ with $k<p\le2k\le Y$; then $p\ge3$ is odd, $p\ge k+1>Y/2$, and $2p^2\le2Y^2=n^d$, so $A_p\subseteq[0,n^d-1]$. Hence $\abs P=p>Y/2=n^{d/2}/(2\sqrt2)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:H}]
Combine Propositions~\ref{prop:paraupper} and~\ref{prop:paralower}.
\end{proof}

\begin{remark}
The proof of Proposition~\ref{prop:paralower} transfers any Sidon set $A\subseteq[0,n^d-1]$ to a Sidon set of the same size in $[n]^d$. Using the Sidon sets of size $(1-o(1))\sqrt N$ in $[0,N-1]$ constructed by Singer \cite{Singer1938} and Bose and Chowla \cite{BoseChowla1962}, with $N=n^d$, one obtains $F_d(n)\ge(1-o(1))n^{d/2}$; for upper bounds on Sidon sets in $[n]^d$ see \cite{Lindstrom1972,Cilleruelo2010}. The upper bound $\sqrt{2d\,3^{d-1}}\,n^{d/2}$ is far from these, and we do not know whether $F_d(n)/n^{d/2}$ tends to a limit, or whether this limit coincides with the corresponding quantity for Sidon sets (Problem~\ref{prob:para}). The difference between the two problems lies in the lines containing three or more points of $P$: a parallelogram-free set may contain long arithmetic progressions, while a Sidon set may not contain any three-term progression. In dimension $d\ge3$ our argument shows that the contribution of such lines is negligible up to a constant factor.
\end{remark}

\begin{remark}
Questions of this type, about the largest subsets of grids avoiding a fixed small configuration, have been studied systematically in recent years; we mention the work of Jánosik, Nádor, Nagy and Simon \cite{JanosikNadorNagySimon2026} on configurations of four points, and the general position problem in graphs and grids surveyed in \cite{ChandranKlavzarTuite2025}, which also covers the classical no-three-in-line problem and its variants \cite{Eppstein2018,BrassMoserPach2005}. The Sidon property is also closely related to additive energy and to the Szemer\'edi--Trotter type estimates used in Section~\ref{sec:kfold}; see \cite{TaoVu2006,Ruzsa1993}.
\end{remark}

\section{General finite sets}\label{sec:general}

The lower bound arguments of this paper use only the size of the set $X$ and the size of a grid containing it, so they apply to arbitrary dense sets of lattice points. In this section we record this, together with a few simple facts about the largest possible domination number and about the computational problem.

\begin{proposition}\label{prop:dense}
Let $N\ge1$ and let $X$ be a subset of a translate of $G_N$ with $\abs X\ge\alpha N^2$, where $\alpha>0$. Then
\[
\D(X)\ge\Bigl(\frac{\alpha N}6\Bigr)^{2/3}.
\]
More generally, for $2\le k\le N$, $\Dk k(X)\ge\frac{\alpha}{384}\,k^{4/3}N^{2/3}$ whenever $\alpha\le1$.
\end{proposition}

\begin{proof}
Let $S$ be a dominating set of $X$ and $s=\abs S$. If $\abs X\le1$, then $\alpha N\le1/N\le1$ and the claim is trivial since $s\ge1$; so assume $\abs X\ge2$, hence $s\ge2$. If $s\ge\alpha N^2/2$, then $s\ge(\alpha N/6)^{2/3}$: with $t=\alpha N^2\ge1$ we have $(\alpha N/6)^{2/3}\le(t/6)^{2/3}\le t/2$. Otherwise more than $\alpha N^2/2$ points of $X\setminus S$ lie on lines determined by $S$, and each such line $\ell$ contains fewer than $N/q(\ell)$ of them by Lemma~\ref{lem:linepoints}. Lemma~\ref{lem:count} with $\lambda=s/2$ and $\Lambda=s^2/2$ gives $\sum_\ell1/q(\ell)\le\max\{3s^{3/2},4s\}=3s^{3/2}$, since $s\ge2$. Hence $\alpha N^2/2<3Ns^{3/2}$, which is the claim. The proof of the second statement is the same as that of Theorem~\ref{thm:kfoldpoly}, with $N$ in place of $(W+1)n$ and $\alpha N^2$ in place of $\alpha n^2$.
\end{proof}

The argument of Theorem~\ref{thm:lowersquare} also applies to dominating sets that are not contained in $X$: if $X$ is as in Proposition~\ref{prop:dense} and $S\subset\R^2$ is a finite set such that every point of $X$ lies in $S$ or on a line through two points of $S$, then $\abs S>(\alpha N/8)^{2/3}$. Indeed, as in that proof, $\alpha N^2\le\abs X\le s+\binom s2+3(N-1)s^{3/2}$ (for $s\ge2$); if $s\le(\alpha N/8)^{2/3}$, then $3(N-1)s^{3/2}<\frac38\alpha N^2$ and $s+\binom s2\le s^2\le(\alpha N/8)^{4/3}\le\frac12\alpha N^2$, using $\alpha\le1$, a contradiction.

The proof of Proposition~\ref{prop:asymlower} gives an asymptotic version: if $X_N$ is a subset of a translate of $G_N$ with $\abs{X_N}\ge\alpha N^2$ for a fixed $\alpha\in(0,1]$, then $\D^*(X_N)\ge(1-o(1))\,(\alpha\pi/\sqrt{12})^{2/3}N^{2/3}$ as $N\to\infty$. Indeed, \eqref{eq:asymcount} holds with $n^d$ replaced by $\abs{X_N}$ and $n$ by $N$. For the triangles $\Delta_n$ (with $N=n$ and $\alpha\to\frac12$) this gives
\[
\liminf_{n\to\infty}\frac{\D(\Delta_n)}{n^{2/3}}\ge\Bigl(\frac{\pi}{4\sqrt3}\Bigr)^{2/3}=0.590\ldots,
\]
compared with the bound $1/6$ valid for all $n$ (Proposition~\ref{prop:polylower}).

For example, every subset of $G_N$ of size at least $N^2/2$ has domination number at least $(N/12)^{2/3}$, and every set $X$ of $M$ lattice points in a translate of $G_N$ has $\D(X)\ge(M/(6N))^{2/3}$. The latter bound is of the right order for the grids $G_n$, for lattice polygons and, by Theorem~\ref{thm:C}, for rectangles $[a]\times[b]$ with $a\le b\le a^2$ (where we may take $N=b$, $M=ab$, giving $(a/6)^{2/3}$, which is weaker than the truth $(ab)^{1/3}$ unless $a\asymp b$; for thin rectangles the bound of Proposition~\ref{prop:rectlower} is better because it uses the shape of the rectangle).

\begin{proposition}\label{prop:maxdom}
For every $N\ge1$ and every $X\subseteq G_N$ we have $\D(X)\le2N$. Consequently
\[
\max_{X\subseteq G_N}\D(X)
\]
lies between the largest size of a subset of $G_N$ with no three collinear points and $2N$. In particular, it equals $2N$ for every $N\le46$.
\end{proposition}

\begin{proof}
Let $S$ consist of the two leftmost points of $X$ in each row (all of them if the row contains at most two points of $X$). Then $\abs S\le2N$, and every point of $X\setminus S$ lies in a row containing two points of $S$, so $S$ dominates $X$. Conversely, if $X$ has no three collinear points then $\D(X)=\abs X$, since a point of $X\setminus S$ on a line through two points of $S\subseteq X$ would give three collinear points of $X$. Flammenkamp \cite{Flammenkamp1992,Flammenkamp1998} found subsets of $G_N$ of size $2N$ with no three collinear points for all $N\le46$, which gives the last statement.
\end{proof}

By the construction of Hall, Jackson, Sudbery and Wild \cite{HallJacksonSudberyWild1975}, the maximum in Proposition~\ref{prop:maxdom} is at least $(3/2-o(1))N$ for all $N$, so the largest domination number of a subset of $G_N$ is of order $N$, in contrast to the domination number $\Theta(N^{2/3})$ of $G_N$ itself. The extremal sets are sparse; by Proposition~\ref{prop:dense} dense sets have domination number at least of order $N^{2/3}$, and it is natural to ask whether this is also an upper bound.

\begin{problem}\label{prob:dense}
Is there, for every $\alpha>0$, a constant $C(\alpha)$ such that every $X\subseteq G_N$ with $\abs X\ge\alpha N^2$ satisfies $\D(X)\le C(\alpha)N^{2/3}$? What is the largest $\D(X)$ over all $X\subseteq G_N$ with $\abs X=M$, as a function of $N$ and $M$?
\end{problem}

The difficulty in Problem~\ref{prob:dense} is that a dense set may avoid a given sublattice $L_m+a$ entirely, and that the points of $X$ on a line in a short direction need not be spread out along the line. Theorems~\ref{thm:A}, \ref{thm:C} and~\ref{thm:D} answer the question for convex sets, where the chord argument applies.

\subsection{Computational aspects}
Our constructions are explicit: given $n$, a dominating set of $G_n$ of size at most $1100n^{2/3}$ can be listed in time $O(n^{2/3}\log\log n)$, using the sieve of Eratosthenes up to $n^{2/3}$ to find the primes required by the recursion; apart from the sieve, the running time is proportional to the size of the output. By contrast, computing $\D(X)$ for a given finite set $X\subset\Z^2$ seems hard. The decision problem ``is $\D(X)\le K$?'' is in NP, since a dominating set can be checked in polynomial time, but we do not know whether it is NP-hard. The related problem of covering a given finite point set by $K$ lines is NP-hard by a result of Megiddo and Tamir \cite{MegiddoTamir1982}, and so is finding a largest subset in general position \cite{FroeseKanjNichterleinNiedermeier2017}; both reductions use point sets with many collinearities, which suggests that geometric domination is NP-hard as well.

\begin{problem}\label{prob:np}
Is it NP-hard to decide whether $\D(X)\le K$, for a finite set $X\subset\Z^2$ and an integer $K$ given as input?
\end{problem}

\section{Computations}\label{sec:computations}

\subsection{Methods}
We computed exact values of the various domination numbers by encoding the decision problem ``is there a $k$-dominating set of size at most $K$?'' as a Boolean satisfiability problem. For a finite set $X$ we first list all lines containing at least three points of $X$ (lines with two points are irrelevant for $k=2$ unless both points are in $S$, in which case they dominate nothing new). We introduce a variable $x_p$ for each $p\in X$ (``$p\in S$'') and a variable $w_\ell$ for each such line $\ell$ (``$\ell$ contains at least $k$ points of $S$''), and the clauses
\begin{itemize}
\item $\neg w_\ell\vee\bigvee_{p\in\ell}x_p$ and, for $k=2$, $\neg w_\ell\vee\bigvee_{p\in\ell\setminus\{q\}}x_p$ for every $q\in\ell$ (so that $w_\ell$ forces two points of $S$ on $\ell$); for $k\ge3$ an encoding of $w_\ell\Rightarrow\sum_{p\in\ell}x_p\ge k$ by a sequential counter \cite{Sinz2005};
\item $x_p\vee\bigvee_{\ell\ni p}w_\ell$ for every $p\in X$ (every point is in $S$ or on a line with $k$ points of $S$);
\item a sequential counter encoding of $\sum_px_p\le K$ \cite{Sinz2005}; see also \cite{BailleuxBoufkhad2003} for alternative cardinality encodings.
\end{itemize}
For $k\ge3$ only lines with at least $k+1$ points of $X$ are needed, since a line with exactly $k$ points dominates nothing outside $S$. We solved these instances with the solver CaDiCaL (version~1.5, as bundled with the PySAT toolkit \cite{IgnatievMorgadoMarquesSilva2018}; see \cite{BiereEtAl2024} for the current version of the solver). For the no-three-in-line problem in triangles we used the analogous encoding with the constraints $\sum_{p\in\ell}x_p\le2$ for every line $\ell$ with at least three points and $\sum_px_p\ge K$. For comparison, some instances were also solved as integer programs with the HiGHS solver \cite{HuangfuHall2018}; the SAT approach was considerably faster on our instances. For example, with one thread the integer program determined $\D_8=8$ in about $450$ seconds, while the SAT solver proved that $G_8$ has no dominating set of size $7$ in about $70$ seconds; for $n=7$ the times were about $19$ and $4$ seconds, respectively. Every set found by a solver was verified by an independent program which checks the definition directly, using exact integer arithmetic. We note that related optimisation problems on finite point sets are computationally hard in general; for example, finding a largest subset in general position is NP-hard \cite{FroeseKanjNichterleinNiedermeier2017}; see \cite{PayneWood2013} for combinatorial bounds on that problem. The use of SAT solvers for exhaustive searches in combinatorics is by now standard; see for example \cite{HeuleKullmannMarek2016}, and \cite{Prellberg2027} for a recent application of constraint programming to the no-three-in-line problem.

\subsection{Square grids}
Table~\ref{tab:square} lists the values of $\D_n$ for $n\le12$. Our SAT computations prove the values for $n\le9$ and the lower bound $\D_{10}\ge8$ (unsatisfiability for $K=7$ took about $440$ seconds). The remaining values follow from the computations of Aichholzer, Eppstein and Hainzl \cite[Section~4]{AEH2023}, who determined the independent domination numbers $I_n$ for $n\le12$ by exhaustive search and observed that $\D_n=I_n$ for all $n\le12$ except $n=7$, where $\D_7=7<8=I_7$; our computations confirm this for $n\le10$. The table also lists the lower bound of Theorem~\ref{thm:lowersquare}.

\begin{table}[ht]
\centering
\begin{tabular}{r|cccccccccccc}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12\\
\midrule
$\D_n$ & 1 & 4 & 4 & 4 & 6 & 6 & 7 & 8 & 8 & 8 & 10 & 10\\
$I_n$ & 1 & 4 & 4 & 4 & 6 & 6 & 8 & 8 & 8 & 8 & 10 & 10\\
$\lceil n^{2/3}/4\rceil$ & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 2 & 2 & 2 & 2\\
\bottomrule
\end{tabular}
\caption{Geometric domination numbers $\D_n$ and independent domination numbers $I_n$ of $G_n$. Values of $\D_n$ for $n\le9$ and the bound $\D_{10}\ge8$ were computed by us; the others are from \cite{AEH2023}.}
\label{tab:square}
\end{table}

The dominating sets found by the solver for small $n$ tend to cluster in the middle of the grid; for example,
\[
\{(3,4),(3,6),(4,3),(4,5),(5,5),(5,7),(6,4),(6,6)\}
\]
is a dominating set of $G_9$ of size $8$, contained in the central $4\times5$ box. This is consistent with the heuristic that, for small $n$, the best dominating sets consist of a small ``core'' whose determined lines fan out in many directions, a feature which is also visible in the sublattice construction of Section~\ref{sec:square}.

\subsection{Triangles}
Table~\ref{tab:triangle} lists $\D(\Delta_n)$ for $n\le13$, computed by SAT; each value $K$ was obtained by proving unsatisfiability for $K-1$ and exhibiting a dominating set of size $K$, which was then checked independently. For example, the sets
\[
\{(1,1),(1,2),(2,1),(2,2),(3,3),(3,4),(4,3)\}
\]
and
\[
\{(1,9),(1,12),(2,9),(2,10),(3,7),(3,9),(4,7),(4,9)\}
\]
are minimum dominating sets of $\Delta_{10}$ and $\Delta_{12}$, respectively. The values grow roughly like $1.5\,n^{2/3}$ in this range, well within the bounds of Theorem~\ref{thm:D}.

\begin{table}[ht]
\centering
\begin{tabular}{r|ccccccccccccc}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13\\
\midrule
$\D(\Delta_n)$ & 1 & 3 & 3 & 4 & 4 & 5 & 5 & 6 & 6 & 7 & 8 & 8 & 9\\
\bottomrule
\end{tabular}
\caption{Geometric domination numbers of the triangles $\Delta_n$ with $n$ points on each side.}
\label{tab:triangle}
\end{table}

\subsection{Independent domination in triangles}
For the square grids, Aichholzer, Eppstein and Hainzl observed that $\D_n=I_n$ for all $n\le12$ except $n=7$. We computed the analogous independent domination numbers $I(\Delta_n)$ of the triangles, that is, the smallest sizes of maximal subsets of $\Delta_n$ with no three collinear points, by adding to the SAT encoding the clauses $\neg x_p\vee\neg x_q\vee\neg x_r$ for all collinear triples. For $n\le12$ we found
\[
I(\Delta_n)=\D(\Delta_n)\qquad(1\le n\le12),
\]
so for the triangles no example like $G_7$ occurs in this range. The minimum dominating set of $\Delta_{10}$ displayed above is not in general position (it contains $(1,1),(2,2),(3,3)$), but
\[
\{(1,1),(1,10),(3,4),(4,4),(4,5),(5,3),(10,1)\}
\]
is a minimum dominating set of $\Delta_{10}$ with no three collinear points, consisting of the three corners of $\Delta_{10}$ and four points near its centre. By Corollary~\ref{cor:maximal} and Theorem~\ref{thm:kfoldpoly}, $I(\Delta_n)\ge cn^{2/3}$, but we do not know whether $I(\Delta_n)=o(n)$; this is the triangular analogue of Problem~\ref{prob:independent}.

\subsection{The hexagonal array}
For the hexagon $H$ of Example~\ref{ex:hexagon}, $nH\cap\Z^2$ is affinely equivalent to the hexagonal array of the triangular lattice with $n+1$ points on each side, and has $3n^2+3n+1$ points. We found
\[
\D(nH\cap\Z^2)=4,\,5,\,6,\,6,\,8\qquad(n=1,2,3,4,5).
\]
For example, for $n=4$ the six points $(2,2),(2,4),(4,2),(4,6),(6,4),(6,6)$ form a minimum dominating set of the $61$-point array $\{(x,y):0\le x,y\le8,\ \abs{x-y}\le4\}$; they are the vertices of a hexagon homothetic to $H$, with centre $(4,4)$. For $n=5$ the $91$-point array needs $8$ points.

\subsection{Rectangles}
Table~\ref{tab:rect} lists $\D(a,b)$ for $1\le a\le6$ and $a\le b\le14$. For $a=1$ we have $\D(1,b)=\min(b,2)$, for $a=2$ we have $\D(2,b)=4$ for all $b\ge2$, and for $a=3$ the value is $2a=6$ for $b\ge7$. For $a\in\{4,5,6\}$ the values are below $2a$ in most of the range; Theorem~\ref{thm:C} predicts that $\D(a,b)$ is of order $a$ once $b\ge a^2$.

\begin{table}[ht]
\centering
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|cccccccccccccc}
\toprule
$a\backslash b$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14\\
\midrule
1 & 1 & 2 & 2 & 2 & 2 & 2 & 2 & 2 & 2 & 2 & 2 & 2 & 2 & 2\\
2 &   & 4 & 4 & 4 & 4 & 4 & 4 & 4 & 4 & 4 & 4 & 4 & 4 & 4\\
3 &   &   & 4 & 4 & 5 & 5 & 6 & 6 & 6 & 6 & 6 & 6 & 6 & 6\\
4 &   &   &   & 4 & 5 & 6 & 6 & 6 & 6 & 6 & 7 & 7 & 7 & 8\\
5 &   &   &   &   & 6 & 6 & 6 & 6 & 7 & 7 & 7 & 8 & 8 & 8\\
6 &   &   &   &   &   & 6 & 6 & 7 & 8 & 8 & 8 & 8 & 8 & 8\\
\bottomrule
\end{tabular}
\caption{Geometric domination numbers $\D(a,b)$ of the rectangular grids $[a]\times[b]$.}
\label{tab:rect}
\end{table}

\subsection{Cubes and multiple domination}
For the cube we found $\D_3(2)=\D_3(3)=\D_3(4)=8$ and $\D_3(5)\ge11$ (the instance with $K=10$ is unsatisfiable; it took about $20$ minutes); we did not complete the computation of $\D_3(5)$. For $n=2$ every point is needed. For $n=3$ and $n=4$ the cube $\{2,3\}^3$ (a corner subcube of $[3]^3$ and the central subcube of $[4]^3$) is a minimum dominating set; for instance, for $n=4$ the corner $(1,1,4)$ lies on the line through $(2,2,3)$ and $(3,3,2)$, and $(1,2,4)$ on the line through $(2,2,3)$ and $(3,2,2)$.

For triple domination ($k=3$) in the square grid we obtained $\Dk3_3=\Dk3_4=\Dk3_5=9$, $\Dk3_6=\Dk3_7=12$ and $\Dk3_8=13$; for $n=5$, the set $\{1,3,5\}^2$ is a minimum $3$-dominating set.

\subsection{No three in line in triangles}
Table~\ref{tab:n3ltri} lists the largest sizes of subsets of $\Delta_n$ with no three collinear points, for $n\le18$, together with the bound $\lfloor(4n+2)/3\rfloor$ of Corollary~\ref{cor:triangle}. The bound is attained for every $n\le18$ except $n=10$ and $n=13$, where the maximum is one less. For $n=16\equiv1\pmod3$ the bound $22$ is attained, so by Proposition~\ref{prop:equality} there is a no-three-in-line set in $\Delta_{16}$ which meets each of the $33$ lines $\{x_i=c\}$, $0\le c\le10$, in exactly two points; one such set, in the coordinates $(x,y)$ of $\Delta_n=\{x,y\ge1,\ x+y\le n+1\}$, is
\[
\begin{aligned}
&(1,6),(1,9),(2,6),(2,9),(3,10),(3,11),(4,4),(4,5),(5,2),(5,4),(6,10),\\
&(6,11),(7,5),(7,8),(8,7),(8,8),(9,1),(9,3),(10,1),(10,7),(11,2),(11,3).
\end{aligned}
\]
The counts of all no-three-in-line sets in small triangular arrays computed by Hardin \cite{OEISA194136} agree with our values for $n\le6$.

\begin{table}[ht]
\centering
\begin{tabular}{r|ccccccccc}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
\midrule
max & 1 & 3 & 4 & 6 & 7 & 8 & 10 & 11 & 12\\
bound & 1 & 3 & 4 & 6 & 7 & 8 & 10 & 11 & 12\\
\midrule
$n$ & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18\\
\midrule
max & 13 & 15 & 16 & 17 & 19 & 20 & 22 & 23 & 24\\
bound & 14 & 15 & 16 & 18 & 19 & 20 & 22 & 23 & 24\\
\bottomrule
\end{tabular}
\caption{Largest subsets of the triangular array $\Delta_n$ with no three collinear points, and the bound $\lfloor(4n+2)/3\rfloor$ of Corollary~\ref{cor:triangle}.}
\label{tab:n3ltri}
\end{table}

\subsection{Collinear triples in the grid}
To see how far the constant in Theorem~\ref{thm:G} is from the truth, we computed the number $t_3(G_n)$ of collinear triples in the full grid exactly (this is sequence A000938 of \cite{OEISA000938}; for instance $t_3(G_3)=8$ and $t_3(G_4)=44$). Every collinear triple is counted once by its two outer points $p,q$, and the segment $[p,q]$ contains $\gcd(\abs{q_1-p_1},\abs{q_2-p_2})-1$ grid points in its interior; hence
\[
t_3(G_n)=\sum_{(a,b)}\bigl(\gcd(a,\abs b)-1\bigr)(n-a)(n-\abs b),
\]
where $(a,b)$ runs over the vectors with $0\le a\le n-1$, $\abs b\le n-1$ and either $a>0$ or $b>0$. For $d=2$ and $k=3$ (the case $k=d+1$), Theorem~\ref{thm:G} with $S=G_n$, $M=n^2$ and $A=1/768$ gives $t_3(G_n)\ge n^4\log_2(n/12)/768$. Table~\ref{tab:triples} compares the two.

\begin{table}[ht]
\centering
\begin{tabular}{r|rrrr}
\toprule
$n$ & $t_3(G_n)$ & bound of Theorem~\ref{thm:G} & ratio & $t_3(G_n)/(n^4\log_2n)$\\
\midrule
24 & 235\,600 & 432 & 545 & 0.155\\
50 & 5\,839\,616 & 16\,755 & 349 & 0.166\\
100 & 114\,521\,980 & 398\,293 & 288 & 0.172\\
200 & 2\,169\,623\,920 & 8\,456\,029 & 257 & 0.177\\
400 & 40\,107\,005\,384 & 168\,629\,790 & 238 & 0.181\\
\bottomrule
\end{tabular}
\caption{The number of collinear triples in $G_n$ and the lower bound of Theorem~\ref{thm:G}.}
\label{tab:triples}
\end{table}

The order of magnitude $n^4\log n$ is correct, as it must be (see the remarks after the proof of Theorem~\ref{thm:G}), and the constant in Theorem~\ref{thm:G} is off by a factor of a few hundred in this range. The loss comes from the crude estimates in the proof, notably the restriction to dyadic families of directions and the resulting constant $A=2^{d-4-k}/(k!\,d^{k-1})$.

\subsection{Verification of the constructions}\label{subsec:verify}
Since the constants in Theorems~\ref{thm:A}--\ref{thm:E} are large, the constructions are only efficient for very large grids, and we cannot verify them directly in the regime where they are used. Instead we verified the underlying lemmas, which do not depend on the size of the parameters, by brute force.
\begin{itemize}
\item \emph{Short direction lemma.} Lemma~\ref{lem:short} says that the lines $\{tv\bmod m:t\in\Z/m\Z\}$, where $v$ runs over the primitive vectors with $\norm v_\infty\le\lfloor m^{(d-1)/d}\rfloor$, cover $(\Z/m\Z)^d$. We checked this for all primes $m\le2000$ when $d=2$, $m\le100$ when $d=3$, $m\le30$ when $d=4$ and $m\le11$ when $d=5$.
\item \emph{Squares and $k$-fold domination.} For each of the pairs $(n,m)=(10,2)$, $(20,3)$, $(25,5)$, $(40,5)$, $(60,7)$, $(80,11)$, $(100,13)$, $(140,17)$ and $(160,19)$ we computed all points of $G_n$ not dominated by $L_m\cap G_n$; all of them lie in the four corner squares of side $T=2m\lfloor\sqrt m\rfloor$, as predicted by Proposition~\ref{prop:boxdom}, and the full construction (with the corners filled by trivial dominating sets) dominates $G_n$. In practice the undominated points lie much closer to the boundary than the proof guarantees; see Figure~\ref{fig:undominated}. The same holds for $k$-domination with $T=km\lfloor\sqrt m\rfloor$ for $(k,n,m)=(3,30,2)$, $(3,50,3)$, $(4,60,3)$, $(3,100,5)$, $(5,120,5)$ and $(4,150,7)$.
\item \emph{Rectangles.} For several rectangles and anisotropic radii $(r_1,r_2)$, for example $a=25$, $b=400$, $m=11$, $(r_1,r_2)=(1,5)$, all points not dominated by $L_m$ lie in the corner rectangles of Lemma~\ref{lem:rectrec}.
\item \emph{Polygons.} For the triangles $\Delta_n$ and for the polygons $P_2$, $P_3$, $H$ of Examples~\ref{ex:hexagon} and~\ref{ex:T31} and the quadrilateral $\conv\{(0,0),(3,0),(2,2),(0,1)\}$, with $n\le160$, we checked that all points not dominated by $L_m$ lie in the corner regions of Proposition~\ref{prop:polydom}, that the corner regions are covered by the squares $Q_{j,i}$ of Lemma~\ref{lem:cornercover} built from the unimodular subdivisions of Lemma~\ref{lem:subdivision}, and, for $\Delta_n$ and for $P_2$ with $n=110$, that the full construction dominates.
\item \emph{Cubes.} For $(n,m)=(8,2)$, $(14,2)$, $(16,3)$, $(24,5)$ and $(44,7)$, all points of $[n]^3$ not dominated by $L_m\cap[n]^3$ lie within distance $T-1$ of two facets in different directions, as predicted by Proposition~\ref{prop:boxdom}.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.065]
\draw[gray] (1,1) rectangle (100,100);
\foreach \x in {13,26,...,91} \foreach \y in {13,26,...,91} \fill[black] (\x,\y) circle (0.9);
\foreach \p in {(1,12),(1,25),(1,79),(1,92),(2,9),(2,11),(2,12),(2,22),(2,24),(2,25),(2,29),(2,35),(2,42),(2,48),(2,56),(2,62),(2,69),(2,75),(2,79),(2,80),(2,82),(2,92),(2,93),(2,95),(3,10),(3,23),(3,81),(3,94),(4,5),(4,9),(4,16),(4,18),(4,22),(4,24),(4,31),(4,32),(4,38),(4,40),(4,44),(4,51),(4,53),(4,60),(4,64),(4,66),(4,72),(4,73),(4,80),(4,82),(4,86),(4,88),(4,95),(4,99),(5,4),(5,8),(5,17),(5,21),(5,29),(5,42),(5,62),(5,75),(5,83),(5,87),(5,96),(5,100),(6,7),(6,20),(6,84),(6,97),(7,6),(7,19),(7,85),(7,98),(8,5),(8,18),(8,28),(8,76),(8,86),(8,99),(9,2),(9,4),(9,15),(9,17),(9,34),(9,70),(9,87),(9,89),(9,100),(10,3),(10,16),(10,19),(10,32),(10,72),(10,85),(10,88),(11,2),(11,15),(11,89),(12,1),(12,2),(12,14),(12,15),(12,16),(12,20),(12,28),(12,29),(12,42),(12,44),(12,60),(12,62),(12,75),(12,76),(12,84),(12,88),(12,89),(12,90),(14,12),(14,24),(14,80),(14,92),(15,9),(15,11),(15,12),(15,22),(15,82),(15,92),(15,93),(15,95),(16,4),(16,10),(16,12),(16,92),(16,94),(16,100),(17,5),(17,9),(17,95),(17,99),(18,4),(18,8),(18,96),(18,100),(19,7),(19,10),(19,94),(19,97),(20,6),(20,12),(20,92),(20,98),(21,5),(21,99),(22,2),(22,4),(22,15),(22,89),(22,100),(23,3),(24,2),(24,4),(24,14),(24,90),(24,100),(25,1),(25,2),(28,8),(28,12),(28,92),(28,96),(29,2),(29,5),(29,12),(29,92),(29,99),(31,4),(31,100),(32,4),(32,10),(32,94),(32,100),(34,9),(34,95),(35,2),(38,4),(38,100),(40,4),(40,100),(42,2),(42,5),(42,12),(42,92),(42,99),(44,4),(44,12),(44,92),(44,100),(48,2),(51,4),(51,100),(53,4),(53,100),(56,2),(60,4),(60,12),(60,92),(60,100),(62,2),(62,5),(62,12),(62,92),(62,99),(64,4),(64,100),(66,4),(66,100),(69,2),(70,9),(70,95),(72,4),(72,10),(72,94),(72,100),(73,4),(73,100),(75,2),(75,5),(75,12),(75,92),(75,99),(76,8),(76,12),(76,92),(76,96),(79,1),(79,2),(80,2),(80,4),(80,14),(80,90),(80,100),(81,3),(82,2),(82,4),(82,15),(82,89),(82,100),(83,5),(83,99),(84,6),(84,12),(84,92),(84,98),(85,7),(85,10),(85,94),(85,97),(86,4),(86,8),(86,96),(86,100),(87,5),(87,9),(87,95),(87,99),(88,4),(88,10),(88,12),(88,92),(88,94),(88,100),(89,9),(89,11),(89,12),(89,22),(89,82),(89,92),(89,93),(89,95),(90,12),(90,24),(90,80),(90,92),(92,1),(92,2),(92,14),(92,15),(92,16),(92,20),(92,28),(92,29),(92,42),(92,44),(92,60),(92,62),(92,75),(92,76),(92,84),(92,88),(92,89),(92,90),(93,2),(93,15),(93,89),(94,3),(94,16),(94,19),(94,32),(94,72),(94,85),(94,88),(95,2),(95,4),(95,15),(95,17),(95,34),(95,70),(95,87),(95,89),(95,100),(96,5),(96,18),(96,28),(96,76),(96,86),(96,99),(97,6),(97,19),(97,85),(97,98),(98,7),(98,20),(98,84),(98,97),(99,4),(99,8),(99,17),(99,21),(99,29),(99,42),(99,62),(99,75),(99,83),(99,87),(99,96),(99,100),(100,5),(100,9),(100,16),(100,18),(100,22),(100,24),(100,31),(100,32),(100,38),(100,40),(100,44),(100,51),(100,53),(100,60),(100,64),(100,66),(100,72),(100,73),(100,80),(100,82),(100,86),(100,88),(100,95),(100,99)} \fill[red!70!black] \p circle (0.45);
\end{tikzpicture}
\caption{The sublattice $L_{13}\cap G_{100}$ (large dots, $49$ points) and the $368$ points of $G_{100}$ that it does not dominate (small dots). All of them lie within distance $14$ of the boundary of the square. Proposition~\ref{prop:boxdom} only guarantees that they lie within distance $T-1=77$ of two sides in different directions, which for $n=100$ is no restriction; the figure illustrates that the chord argument is far from tight in practice.}
\label{fig:undominated}
\end{figure}

\subsection{The recursion for the square in practice}
Table~\ref{tab:recvalues} in Section~\ref{sec:square} shows the sizes of the dominating sets produced by the recursion of Proposition~\ref{prop:squarerec}, optimised over the choice of the prime at each level, with the sets of Aichholzer, Eppstein and Hainzl as base. The first grid for which the recursion gives a dominating set smaller than $2\lceil n/2\rceil$ is $G_{428\,769}$, where one step with $m=1021$, $T=63\,302$ produces a set of size $\lfloor n/m\rfloor^2+4\cdot63\,302=428\,769$.

To illustrate how the recursion operates, here is the optimal choice for $n=10^8$, for which the recursion gives a dominating set of size $35\,570\,708$, about $0.36\,n$ (compared with $2\lceil n/2\rceil=n$ for the construction of \cite{AEH2023}). At the top level the prime $m=27\,541$ is used; the sublattice $L_m\cap G_n$ has $\lfloor n/m\rfloor^2=13\,176\,900$ points, and the four corner squares have side $T=2m\lfloor\sqrt m\rfloor=9\,088\,530$. In each corner square the recursion uses $m=6221$, with $2\,131\,600$ sublattice points and corner squares of side $970\,476$; at the third level $m=1597$, with $368\,449$ sublattice points and corner squares of side $124\,566$, which are dominated by the sets of \cite{AEH2023} of size $124\,566$. In total the set consists of $13\,176\,900+4\cdot2\,131\,600+16\cdot368\,449+64\cdot124\,566=35\,570\,708$ points. The ratio to $n^{2/3}\approx215\,443$ is about $165$. Along the values of Table~\ref{tab:recvalues} this ratio is still increasing (it is about $130$ for $n=10^7$ and $180$ for $n\approx3.16\cdot10^8$), and by the argument of Remark~\ref{rem:nagura}(b) its $\limsup$ is at most $108\cdot2^{4/3}\approx272$. Thus the recursion improves on linear constructions only for very large $n$, while its constant is moderate.

\subsection{Dilates of a triangle}
As a test case for Theorem~\ref{thm:D} with a non-unimodular polygon we computed $\D(nP_2\cap\Z^2)$ for the triangle $P_2=\conv\{(0,0),(2,0),(0,1)\}$ of Example~\ref{ex:T31}; here $nP_2\cap\Z^2=\{(x,y):x,y\ge0,\ x+2y\le2n\}$ has $(n+1)^2$ points. The values are listed in Table~\ref{tab:P2}.

\begin{table}[ht]
\centering
\begin{tabular}{r|ccccccccc}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
\midrule
$\abs{nP_2\cap\Z^2}$ & 4 & 9 & 16 & 25 & 36 & 49 & 64 & 81 & 100\\
$\D(nP_2\cap\Z^2)$ & 3 & 4 & 4 & 5 & 6 & 6 & 8 & 8 & 8\\
\bottomrule
\end{tabular}
\caption{Geometric domination numbers of the dilates $nP_2\cap\Z^2$ of the triangle $P_2=\conv\{(0,0),(2,0),(0,1)\}$.}
\label{tab:P2}
\end{table}

\section{Related covering and collinearity problems}\label{sec:related}

Geometric domination sits at the intersection of several classical themes: covering lattice points by lines, the structure of the lines determined by a point set, and extremal problems for collinear configurations. In this section we briefly explain these connections and how our results fit in.

\subsection{Covering lattice points by lines}
A dominating set $S$ of a finite set $X$ yields a covering of $X\setminus S$ by the at most $\binom{\abs S}2$ lines determined by $S$. The minimum number of lines needed to cover all of $G_n$ is $n$, since each line contains at most $n$ grid points; more generally, covering problems for lattice points of convex bodies by lines, by $k$-flats, or by subspaces were studied by Bárány, Harcos, Pach and Tardos \cite{BaranyHarcosPachTardos2001}, and in greater generality by Balko, Cibulka and Valtr \cite{BalkoCibulkaValtr2019}, who connected them to the counting of point--hyperplane incidences, and by Sudakov and Tomon \cite{SudakovTomon2024} through evasive sets; see also Brass and Knauer \cite{BrassKnauer2003}. Classical results on covering finite grids or finite geometries by hyperplanes include the theorems of Jamison \cite{Jamison1977} and Brouwer and Schrijver \cite{BrouwerSchrijver1978} on blocking sets in affine spaces, and of Alon and F\"uredi \cite{AlonFuredi1993} on covering all but one point of a grid by hyperplanes. In geometric domination the lines are not free but must be spanned by a small set; Theorem~\ref{thm:A} says that one can afford to cover $G_n$ by the $\Theta(n^{4/3})$ lines spanned by $\Theta(n^{2/3})$ points, and that this is optimal. Note the contrast with the optimal covering by $n$ parallel lines: these are spanned only by a set of size at least $2n$.

\subsection{Lines determined by a point set}
The number and structure of the lines determined by a finite point set is one of the oldest topics in combinatorial geometry. Beck's theorem \cite{Beck1983} states that a set of $s$ points in the plane either has $cs$ points on a line or determines at least $cs^2$ lines; it appeared at the same time as, and is closely related to, the Szemer\'edi--Trotter theorem \cite{SzemerediTrotter1983}. For dominating sets of grids the relevant quantity is not the number of determined lines but the number of grid points they cover, $\sum_\ell\abs{\ell\cap G_n}$, and Lemma~\ref{lem:count} shows that this is at most $O(n\,s^{3/2})$ for any set of $s$ points. In the extremal configurations of Theorem~\ref{thm:A}, the sum is of order $n^2$ with $s\approx n^{2/3}$: the lines determined by the sublattice $L_m\cap G_n$ contain on average about $n^{2/3}$ grid points. The problem of estimating $\D_n$ itself was raised by Erd\H{o}s and Purdy, as reported by Alon \cite{Alon1991} with reference to Guy's problem book \cite{Guy1981}; Erd\H{o}s and Purdy \cite{ErdosPurdy1971} also initiated the systematic study of extremal problems for configurations determined by finite point sets; see also \cite{BrassMoserPach2005,PachAgarwal1995}.

\subsection{Collinear configurations in dense sets}
By the multidimensional Szemer\'edi theorem of Furstenberg and Katznelson \cite{FurstenbergKatznelson1978}, which generalises Szemer\'edi's theorem on arithmetic progressions \cite{Szemeredi1975}, every subset of $[n]^d$ of positive density contains $k$ collinear points forming an arithmetic progression, for every fixed $k$ and $n$ large; the density Hales--Jewett theorem \cite{FurstenbergKatznelson1991} gives the stronger combinatorial-line version, which F\"uredi \cite{Furedi1991} used to construct sets of $n$ points with no four on a line whose subsets in general position have only $o(n)$ points. Varnavides' averaging argument \cite{Varnavides1959} then gives a positive proportion of all progressions. Theorem~\ref{thm:G} is of a different nature: it concerns sets of density tending to zero (as small as $n^{-1}$ times a constant), and the configurations counted are arbitrary collinear $k$-sets, not progressions. For such sparse sets, convexity along each direction (Lemma~\ref{lem:tv}) replaces the density increment arguments.

\subsection{Heilbronn's problem and general position}
The no-three-in-line problem is closely related to Heilbronn's triangle problem, which asks for $n$ points in the unit square maximising the smallest area of a triangle they form: Erd\H{o}s's construction of $p$ points in $G_p$ in general position, reported by Roth \cite{Roth1951}, gives the lower bound $\Omega(1/n^2)$ for Heilbronn's problem, and Komlós, Pintz and Szemerédi \cite{KomlosPintzSzemeredi1982} improved this to $\Omega(\log n/n^2)$. Conversely, large subsets in general position are the subject of the general position subset selection problem \cite{PayneWood2013,FroeseKanjNichterleinNiedermeier2017}, which also has a well-studied graph-theoretic analogue \cite{ChandranKlavzarTuite2025}. Small dominating sets in general position, i.e.\ small maximal no-three-in-line sets, are in a sense dual to these: they are sets in general position that are ``saturated''. Corollary~\ref{cor:maximal} and Theorem~\ref{thm:kfoldpoly} give the first lower bounds of the right order of magnitude in $n$ for saturated sets with respect to $k+1$ collinear points, and the question whether these bounds are attained (Problem~\ref{prob:independent}) seems difficult.

\subsection{Higher-dimensional and algebraic analogues}
Several recent works study no-three-in-line and general position problems in higher-dimensional grids and in finite fields: the quadric construction of P\'or and Wood \cite{PorWood2007} in $[p]^3$, which also underlies Roche-Newton's construction \cite{RocheNewton2026}; improved bounds for three-dimensional grids by Usta \cite{Usta2026} and certified computations by Kudriashov \cite{Kudriashov2026}; and the extensible versions of the problem \cite{NagyNagyWoodroofe2023,Ghosal2026extensible,Korsky2026extensible,GabrielEtAl2026}. A natural analogue of geometric domination in $\mathbb F_p^d$ asks for the smallest set whose determined lines cover $\mathbb F_p^d$. In $\mathbb F_p^2$, which is the discrete torus of prime side length, every two points determine a line with $p$ points, so counting gives the lower bound $\sqrt{2p}-O(1)$, and Aichholzer, Eppstein and Hainzl \cite{AEH2023} gave the upper bound $O(\sqrt{p\log p})$. The difference between $\sqrt p$ in the affine plane and $n^{2/3}$ in the grid reflects the fact that in the grid, lines in directions of sup-norm $q$ have only about $n/q$ points.

\section{Open problems}\label{sec:open}

We collect some questions suggested by our results.

\begin{problem}[Alon's question in higher dimensions]\label{prob:dge4}
Is $t(n,d)=\D_d(n)=O(n^{d(d-1)/(2d-1)})$ for every fixed $d\ge4$? By Theorems~\ref{thm:A} and~\ref{thm:B} the answer is positive for $d\le3$. As explained in Remarks~\ref{rem:dge4} and~\ref{rem:dgeneral}, our method leaves a neighbourhood of the codimension-two skeleton of the cube undominated, and for $d\ge4$ this neighbourhood is too large to be handled by cubes of a smaller scale. A recursion over boxes of varying shapes, using the anisotropic Lemma~\ref{lem:short}, might work if the contribution of flat boxes can be controlled.
\end{problem}

To make the obstruction quantitative, choose $m=\theta n^{d/(2d-1)}$, so that $\abs{L_m\cap[n]^d}\approx\theta^{-d}n^{\alpha_d}$ and $T=2m\lfloor m^{(d-1)/d}\rfloor\approx2\theta^{(2d-1)/d}n$. Covering the exceptional set by cubes of side $T$ and dominating each cube recursively with $CT^{\alpha_d}$ points costs about
\[
2d(d-1)\Bigl(\frac nT\Bigr)^{d-2}CT^{\alpha_d}=2d(d-1)\,C\,n^{\alpha_d}\Bigl(\frac nT\Bigr)^{d-2-\alpha_d},\qquad d-2-\alpha_d=\frac{d^2-4d+2}{2d-1}.
\]
The exponent $d^2-4d+2$ is negative for $d\in\{2,3\}$ and positive for $d\ge4$; its larger root is $2+\sqrt2\approx3.41$. So for $d\le3$ a small $\theta$ makes the recursive term a small multiple of $Cn^{\alpha_d}$, while for $d\ge4$ it grows as $\theta\to0$, and no choice of $\theta$ closes the induction. Any proof for $d\ge4$ must therefore dominate most of the neighbourhood of the codimension-two skeleton without splitting it into cubes.

\begin{problem}[multiple domination in higher dimensions]\label{prob:kfoldd}
Determine the order of magnitude of $\Dk k_d(n)$ for $d\ge3$ as a function of $k$ and $n$. By Proposition~\ref{prop:kfoldd} it is at least of order $k^{(3d-2)/(2d-1)}n^{\alpha_d}$. Is this the truth for $d=3$, that is, is $\Dk k_3(n)=\Theta(k^{7/5}n^{6/5})$ for $2\le k\le n$?
\end{problem}

\begin{problem}[asymptotics]\label{prob:asymp}
Does $\lim_{n\to\infty}\D_n/n^{2/3}$ exist? What is its value? Our bounds give $0.93\lesssim\liminf\D_n/n^{2/3}\le\limsup\D_n/n^{2/3}\le272$, and both bounds are probably far from the truth. More modestly: is $\D_n$ non-decreasing in $n$? (For $\D^*_n$ this is trivial, since a set dominating $G_{n+1}$ also dominates $G_n\subset G_{n+1}$; the same argument gives $\D^*_n\le\D_{n+1}$.) This was asked by Aichholzer, Eppstein and Hainzl \cite[Section~6]{AEH2023} and is still open; Table~\ref{tab:square} is consistent with monotonicity.
\end{problem}

The lower bound $(\pi^2/12)^{1/3}$ of Proposition~\ref{prop:asymlower} would be attained only by a set whose determined lines are as long and as evenly spread over the directions of small sup-norm as possible (Remark~\ref{rem:asymcompare}); it is not clear whether such sets exist. For $5\le n\le12$ the ratio $\D_n/n^{2/3}$ fluctuates between $1.72$ (at $n=10$) and $2.05$ (at $n=5$), while the recursive construction gives the ratio $165$ at $n=10^8$ (Section~\ref{sec:computations}). Any improvement of the constant $272$ would require dominating the corner regions more economically than by recursion, or replacing the sublattice by a set whose determined lines are richer.

\begin{problem}[domination by sets in general position]\label{prob:independent}
Is the independent domination number $I_n$ (the smallest size of a maximal no-three-in-line subset of $G_n$) of order $o(n)$? Is it of order $n^{2/3}$? More generally, is the smallest maximal no-$(k+1)$-in-line subset of $G_n$ of order $k^{4/3}n^{2/3}$, matching Corollary~\ref{cor:maximal}? The question whether $I_n\le(2-c)n$ for some $c>0$ is one of the problems of \cite[Section~6]{AEH2023}. The sublattice constructions of this paper are very far from being in general position.
\end{problem}

For the triangles, our computations show $I(\Delta_n)=\D(\Delta_n)$ for all $n\le12$, in contrast with $I_7=8>7=\D_7$ for the square grid.

\begin{problem}
Is $I(\Delta_n)=\D(\Delta_n)$ for all $n$? Is $I(nP\cap\Z^2)=O(\D(nP\cap\Z^2))$ for every convex lattice polygon $P$?
\end{problem}

A positive answer to the second question would in particular give $I_n=O(n^{2/3})$ and answer Problem~\ref{prob:independent}. A natural approach is to perturb the sublattice $L_m\cap G_n$ into general position, for instance by replacing each point $mx$ by a point $mx+\varphi(x)$ with a small displacement $\varphi(x)$, chosen so that no three of the new points are collinear while most lines of the short directions of Lemma~\ref{lem:short} through two new points survive. The difficulty is that domination needs \emph{exact} collinearity of a grid point with two points of $S$, so any perturbation destroys most of the dominating lines.

\begin{problem}[points outside the grid]
By Theorem~\ref{thm:A}, $\D^*_n=\Theta(\D_n)$. Is $\D^*_n/\D_n\to1$? Aichholzer, Eppstein and Hainzl found small examples in which allowing points outside the grid leads to smaller dominating sets \cite[Section~4]{AEH2023}.
\end{problem}

\begin{problem}[the torus]
For the discrete torus $\Z_n\times\Z_n$, Aichholzer, Eppstein and Hainzl \cite[Section~5]{AEH2023} proved that the domination number is $O(\sqrt{n\log n})$ for all $n$, at most $4$ when $n$ is divisible by $2$ or $3$, and $\Omega(\sqrt n)$ when $n$ is prime. Is it $\Theta(\sqrt n)$ for prime $n$? For prime $n$ the torus is the affine plane $\mathbb F_n^2$, which has no non-trivial sublattices, so the method of this paper does not apply; see \cite{FowlerGrootPandyaSnapp2012,MisiakEtAl2016,Skotnica2019,KuWong2018} for the no-three-in-line problem on tori.
\end{problem}

\begin{problem}[general convex sets]
Let $K\subset\R^2$ be a convex body. Is $\D(nK\cap\Z^2)=\Theta_K(n^{2/3})$? Theorem~\ref{thm:D} answers this for lattice polygons. For a disc, the boundary is curved and the slack functions of Section~\ref{sec:polygon} have no analogue. Similarly, is $\D(nP\cap\Z^3)=\Theta_P(n^{6/5})$ for every lattice polytope $P\subset\R^3$?
\end{problem}

The lower bound $\Omega_K(n^{2/3})$ follows from Proposition~\ref{prop:dense}, so only the upper bound is open. The following calculation explains why the method of Section~\ref{sec:polygon} does not extend directly to the disc $K=\{x:\norm x_2\le1\}$. Let $Q\in nK$ be at distance $\delta\le n$ from the boundary circle, and let $u$ be a unit vector making an angle $\phi$ with the tangent direction at the nearest boundary point. The chord of $nK$ through $Q$ in direction $u$ has length $2\sqrt{n^2-(n-\delta)^2\cos^2\phi}\approx2\sqrt{2n\delta+n^2\phi^2}$ for small $\delta/n$ and $\phi$. With $m=\theta n^{2/3}$, the direction $v$ of Lemma~\ref{lem:short} has length about $\sqrt m$, and the chord argument needs a chord of length about $2m\norm v_2\approx2\theta^{3/2}n$. This fails when $2\delta/n+\phi^2<\theta^3$, roughly. The direction $v$ depends only on $Q$ modulo $m$; if the directions are equidistributed, then a proportion of order $\theta^{3/2}$ of the points in the annulus of width about $\theta^3n/2$ along the boundary is not dominated by $L_m$. These are of order $\theta^{9/2}n^2$ points, spread along the whole circle and not concentrated near finitely many corners, so they cannot be covered by a bounded number of smaller grids as in Lemma~\ref{lem:cornercover}. A proof for the disc would need either a different covering of a boundary annulus or a dominating set adapted to the curvature, for example one built from several sublattices.

\begin{problem}[rectangles and boxes]\label{prob:boxes}
Determine the order of magnitude of $\D(B)$ for boxes $B=[a_1]\times\dots\times[a_d]$ with arbitrary side lengths. For $d=2$ the answer is $\Theta(\min\{a,(ab)^{1/3}\})$ (Theorem~\ref{thm:C}). A natural conjecture is
\[
\D(B)\asymp_d\min_{1\le j\le d}\Bigl(\prod_{i\le d-j}a_i\Bigr)\Bigl(\prod_{i>d-j}a_i\Bigr)^{(j-1)/(2j-1)}\qquad(a_1\le a_2\le\dots\le a_d),
\]
where the term with index $j$ corresponds to slicing $B$ into $(\prod_{i\le d-j}a_i)$ copies of the $j$-dimensional box formed by the $j$ longest sides and dominating each slice separately. For $d=2$ this is Theorem~\ref{thm:C}.
\end{problem}

\begin{problem}[no three in line in triangles]\label{prob:n3ltri}
Determine the asymptotic behaviour of the largest no-three-in-line subset of the triangular array $\Delta_n$. It lies between $(3/4-o(1))n$ and $(4n+2)/3$ by Section~\ref{sec:simplex}.
\end{problem}

\begin{conjecture}\label{conj:n3ltri}
The bound $\lfloor(4n+2)/3\rfloor$ of Corollary~\ref{cor:triangle} is attained for infinitely many $n$, but not for all large $n$.
\end{conjecture}

The data of Table~\ref{tab:n3ltri} show that the bound is attained for all $n\le18$ except $n\in\{10,13\}$. The second half of the conjecture is suggested by the analogy with the Guy--Kelly heuristic for the square grid \cite{GuyKelly1968,Voutier2026}: the bound requires about two points on each of the $2n$ lines parallel to the sides near the middle of each direction, and a random-model calculation in the spirit of \cite{GuyKelly1968} suggests that this becomes impossible for large $n$; we have not carried out such a calculation carefully.

\begin{problem}[parallelograms]\label{prob:para}
For $d\ge3$, does $F_d(n)/n^{d/2}$ converge? Is $F_d(n)=(1+o(1))\,s_d(n)$, where $s_d(n)$ is the largest size of a Sidon set in $[n]^d$?
\end{problem}

\begin{problem}[domination by planes]\label{prob:planes}
Let $\D^{\mathrm{pl}}(n)$ be the smallest size of a set $S\subseteq[n]^3$ such that every point of $[n]^3$ lies in $S$ or on a plane spanned by three non-collinear points of $S$. Determine the order of magnitude of $\D^{\mathrm{pl}}(n)$.
\end{problem}

Three non-collinear points on each of the planes $\{x_3=c\}$ show $\D^{\mathrm{pl}}(n)\le3n$. A heuristic count in the spirit of Theorem~\ref{thm:cubelower} suggests the order $n^{3/7}$: a set of $s$ points spans at most $s^3/6$ planes, at most $s/3$ of them with a given normal vector, and a lattice plane whose primitive normal has sup-norm $h$ should contain about $n^2/h$ points of $[n]^3$. Using the normals of sup-norm at most $H\approx s^{2/3}$ covers at most about $s\,n^2H^2\approx n^2s^{7/3}$ points, which is less than $n^3$ unless $s\gtrsim n^{3/7}$. On the constructive side, the analogue of Lemma~\ref{lem:short} for planes is easy. Let $m$ be prime. For every $Q\in\Z^3$ the pigeonhole principle, applied to the values $\langle\nu,Q\rangle$ modulo $m$ for $\nu\in\{0,\dots,\lfloor m^{1/3}\rfloor\}^3$, gives a non-zero $\nu$ with $\norm\nu_\infty\le m^{1/3}$ and $\langle\nu,Q\rangle\equiv0\pmod m$. If $g=\gcd(\nu)$, then $g<m$ is prime to $m$ and divides $\langle\nu,Q\rangle$, so $\langle\nu,Q\rangle\in mg\Z$, and the plane through $Q$ with normal $\nu$ contains a two-dimensional coset of a sublattice of $L_m$, namely $\{my:\langle\nu/g,y\rangle=\langle\nu,Q\rangle/(mg)\}$. With $m\approx n^{6/7}$ the sublattice has about $n^{3/7}$ points. The difficulty is again the boundary: here a plane through a point near a facet may meet the cube in a thin strip which contains no three non-collinear points of $L_m$, and the exceptional set is a neighbourhood of the facets, which is too large for a recursion.

\begin{problem}[supersaturation below the threshold]
Theorem~\ref{thm:G} requires $\abs S\ge2kd\,n^{d-1}$. What is the minimum number of collinear $k$-subsets of a set $S\subseteq[n]^d$ of size $cn^{d-1}$ for a large constant $c$? For $d=2$ and $k=3$ this is related to the no-three-in-line problem and to the number of collinear triples forced in sets slightly larger than $2n$.
\end{problem}

\section*{Acknowledgements and use of AI tools}
We thank the authors of the papers cited here for making their work publicly available, in particular as preprints, and the developers of the open-source software used for the computations: CaDiCaL, PySAT, HiGHS and NumPy.

The research and the writing of this paper were carried out with substantial assistance from AI systems (large language models). The text was drafted, audited and typeset with Anthropic's Claude, which was also used to re-check the proofs and the arithmetic of the constants, to search and check the literature, and to write and run the programs described in Section~\ref{sec:computations}.

\appendix
\section{Witness sets}\label{app:witnesses}
For the reader who wishes to check the upper bounds in Section~\ref{sec:computations} by hand or by an independent program, we list minimum dominating sets found by the solver. All sets were verified by an independent checker. Lower bounds are certified only by the solver (unsatisfiability of the corresponding instance); see Section~\ref{sec:computations} for the methods.

\subsection{Square grids}
Minimum dominating sets of $G_n=[n]^2$:
\begin{itemize}
\item $n=2$, size $4$: $(1,1)$, $(1,2)$, $(2,1)$, $(2,2)$;
\item $n=3$, size $4$: $(2,2)$, $(2,3)$, $(3,2)$, $(3,3)$;
\item $n=4$, size $4$: $(2,2)$, $(2,3)$, $(3,2)$, $(3,3)$;
\item $n=5$, size $6$: $(1,1)$, $(1,2)$, $(2,1)$, $(2,2)$, $(2,3)$, $(3,2)$;
\item $n=6$, size $6$: $(2,3)$, $(2,4)$, $(3,2)$, $(3,3)$, $(4,2)$, $(4,4)$;
\item $n=7$, size $7$: $(3,4)$, $(3,5)$, $(4,3)$, $(4,4)$, $(4,5)$, $(5,4)$, $(5,5)$;
\item $n=8$, size $8$: $(3,4)$, $(4,2)$, $(4,5)$, $(5,3)$, $(5,4)$, $(6,2)$, $(6,5)$, $(7,3)$;
\item $n=9$, size $8$: $(3,4)$, $(3,6)$, $(4,3)$, $(4,5)$, $(5,5)$, $(5,7)$, $(6,4)$, $(6,6)$.
\end{itemize}
For $n\in\{3,4\}$ the central $2\times2$ square dominates; for $n=7$ the seven points lie in the central $3\times3$ square, which they fill except for the two corners $(3,3)$ and $(5,3)$; they determine $15$ lines in $8$ different directions. Figure~\ref{fig:witness} shows the sets for $n=9$ and the no-three-in-line set of size $22$ in $\Delta_{16}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.42]
\foreach \x in {1,...,9} \foreach \y in {1,...,9} \fill[gray!60] (\x,\y) circle (0.08);
\foreach \p in {(3,4),(3,6),(4,3),(4,5),(5,5),(5,7),(6,4),(6,6)} \fill[black] \p circle (0.22);
\node at (5,-0.2) {$G_9$, $\D_9=8$};
\end{tikzpicture}
\qquad
\begin{tikzpicture}[scale=0.42]
\foreach \x in {1,...,16} { \pgfmathtruncatemacro{\m}{17-\x} \foreach \y in {1,...,\m} \fill[gray!60] (\x,\y) circle (0.08); }
\foreach \p in {(1,6),(1,9),(2,6),(2,9),(3,10),(3,11),(4,4),(4,5),(5,2),(5,4),(6,10),(6,11),(7,5),(7,8),(8,7),(8,8),(9,1),(9,3),(10,1),(10,7),(11,2),(11,3)} \fill[black] \p circle (0.22);
\node at (8.5,-0.2) {$\Delta_{16}$, $22$ points, no three in line};
\end{tikzpicture}
\caption{Left: a minimum dominating set of $G_9$. Right: a largest no-three-in-line subset of $\Delta_{16}$, attaining the bound of Corollary~\ref{cor:triangle}; each of the $33$ lines $x=c$, $y=c$, $x+y=c'$ meeting it does so in exactly two points.}
\label{fig:witness}
\end{figure}

\subsection{Triangles}
Minimum dominating sets of $\Delta_n=\{(x,y)\in\Z^2:x,y\ge1,\ x+y\le n+1\}$:
\begin{itemize}
\item $n=1$, size $1$: $(1,1)$;
\item $n=2$, size $3$: $(1,1)$, $(1,2)$, $(2,1)$;
\item $n=3$, size $3$: $(1,1)$, $(1,3)$, $(3,1)$;
\item $n=4$, size $4$: $(2,2)$, $(3,1)$, $(3,2)$, $(4,1)$;
\item $n=5$, size $4$: $(3,2)$, $(4,1)$, $(4,2)$, $(5,1)$;
\item $n=6$, size $5$: $(1,1)$, $(1,6)$, $(2,4)$, $(2,5)$, $(5,1)$;
\item $n=7$, size $5$: $(1,1)$, $(1,7)$, $(3,3)$, $(5,1)$, $(5,3)$;
\item $n=8$, size $6$: $(1,1)$, $(1,2)$, $(2,2)$, $(2,3)$, $(3,1)$, $(3,3)$;
\item $n=9$, size $6$: $(1,1)$, $(1,9)$, $(2,2)$, $(2,7)$, $(7,2)$, $(9,1)$;
\item $n=10$, size $7$: $(1,1)$, $(1,2)$, $(2,1)$, $(2,2)$, $(3,3)$, $(3,4)$, $(4,3)$;
\item $n=11$, size $8$: $(1,1)$, $(1,2)$, $(1,3)$, $(2,1)$, $(2,4)$, $(3,2)$, $(3,3)$, $(3,4)$;
\item $n=12$, size $8$: $(1,9)$, $(1,12)$, $(2,9)$, $(2,10)$, $(3,7)$, $(3,9)$, $(4,7)$, $(4,9)$;
\item $n=13$, size $9$: $(1,4)$, $(1,13)$, $(8,3)$, $(8,4)$, $(9,3)$, $(10,1)$, $(11,2)$, $(12,1)$, $(12,2)$.
\end{itemize}

\subsection{Rectangles}
Minimum dominating sets of $G(a,b)=[a]\times[b]$ for the entries of Table~\ref{tab:rect} with $3\le a\le6$ and $\D(a,b)<2a$ (for the other entries, two points on each of the $a$ long lines are optimal):
\begin{itemize}
\item $(a,b)=(3,3)$, size $4$: $(2,2)$, $(2,3)$, $(3,2)$, $(3,3)$;
\item $(a,b)=(3,4)$, size $4$: $(1,2)$, $(1,3)$, $(2,2)$, $(2,3)$;
\item $(a,b)=(3,5)$, size $5$: $(1,1)$, $(1,2)$, $(1,3)$, $(2,2)$, $(2,3)$;
\item $(a,b)=(3,6)$, size $5$: $(1,2)$, $(1,3)$, $(2,2)$, $(2,3)$, $(2,4)$;
\item $(a,b)=(4,4)$, size $4$: $(2,2)$, $(2,3)$, $(3,2)$, $(3,3)$;
\item $(a,b)=(4,5)$, size $5$: $(1,2)$, $(1,4)$, $(3,2)$, $(3,4)$, $(4,3)$;
\item $(a,b)=(4,6)$, size $6$: $(3,3)$, $(3,4)$, $(4,2)$, $(4,3)$, $(4,4)$, $(4,5)$;
\item $(a,b)=(4,7)$, size $6$: $(1,3)$, $(1,4)$, $(1,5)$, $(2,3)$, $(2,4)$, $(2,5)$;
\item $(a,b)=(4,8)$, size $6$: $(1,2)$, $(1,4)$, $(2,3)$, $(2,4)$, $(3,3)$, $(3,5)$;
\item $(a,b)=(4,9)$, size $6$: $(1,4)$, $(1,9)$, $(2,5)$, $(2,7)$, $(4,1)$, $(4,9)$;
\item $(a,b)=(4,10)$, size $6$: $(1,2)$, $(1,7)$, $(2,4)$, $(2,6)$, $(4,2)$, $(4,10)$;
\item $(a,b)=(4,11)$, size $7$: $(2,5)$, $(2,7)$, $(3,6)$, $(3,9)$, $(4,1)$, $(4,8)$, $(4,9)$;
\item $(a,b)=(4,12)$, size $7$: $(1,1)$, $(1,10)$, $(3,6)$, $(3,11)$, $(4,1)$, $(4,7)$, $(4,10)$;
\item $(a,b)=(4,13)$, size $7$: $(2,5)$, $(2,9)$, $(3,5)$, $(3,7)$, $(4,3)$, $(4,7)$, $(4,11)$;
\item $(a,b)=(5,5)$, size $6$: $(1,1)$, $(1,2)$, $(2,1)$, $(2,2)$, $(2,3)$, $(3,2)$;
\item $(a,b)=(5,6)$, size $6$: $(1,3)$, $(1,4)$, $(2,3)$, $(2,4)$, $(3,3)$, $(3,4)$;
\item $(a,b)=(5,7)$, size $6$: $(1,1)$, $(1,2)$, $(2,1)$, $(2,2)$, $(3,2)$, $(3,4)$;
\item $(a,b)=(5,8)$, size $6$: $(1,4)$, $(1,8)$, $(3,2)$, $(3,4)$, $(5,4)$, $(5,8)$;
\item $(a,b)=(5,9)$, size $7$: $(1,1)$, $(1,2)$, $(2,1)$, $(2,2)$, $(3,2)$, $(3,4)$, $(3,5)$;
\item $(a,b)=(5,10)$, size $7$: $(2,5)$, $(2,7)$, $(3,4)$, $(3,5)$, $(3,7)$, $(4,5)$, $(4,7)$;
\item $(a,b)=(5,11)$, size $7$: $(1,2)$, $(1,10)$, $(3,2)$, $(3,4)$, $(3,8)$, $(5,2)$, $(5,10)$;
\item $(a,b)=(5,12)$, size $8$: $(1,5)$, $(1,8)$, $(2,8)$, $(2,9)$, $(3,3)$, $(3,8)$, $(4,5)$, $(4,9)$;
\item $(a,b)=(5,13)$, size $8$: $(2,6)$, $(2,7)$, $(3,9)$, $(3,11)$, $(4,8)$, $(4,10)$, $(5,9)$, $(5,10)$;
\item $(a,b)=(5,14)$, size $8$: $(1,13)$, $(1,14)$, $(2,10)$, $(2,11)$, $(3,12)$, $(3,13)$, $(4,8)$, $(4,10)$;
\item $(a,b)=(6,6)$, size $6$: $(2,3)$, $(2,4)$, $(3,2)$, $(3,3)$, $(4,2)$, $(4,4)$;
\item $(a,b)=(6,7)$, size $6$: $(3,3)$, $(3,4)$, $(3,5)$, $(4,3)$, $(4,4)$, $(4,5)$;
\item $(a,b)=(6,8)$, size $7$: $(2,5)$, $(3,6)$, $(3,7)$, $(4,4)$, $(4,5)$, $(6,6)$, $(6,7)$;
\item $(a,b)=(6,9)$, size $8$: $(2,3)$, $(2,4)$, $(2,5)$, $(2,6)$, $(2,7)$, $(3,4)$, $(3,5)$, $(3,6)$;
\item $(a,b)=(6,10)$, size $8$: $(2,4)$, $(2,5)$, $(2,6)$, $(2,7)$, $(3,4)$, $(3,5)$, $(3,6)$, $(3,7)$;
\item $(a,b)=(6,11)$, size $8$: $(2,2)$, $(2,4)$, $(2,8)$, $(3,10)$, $(4,2)$, $(4,10)$, $(6,4)$, $(6,8)$;
\item $(a,b)=(6,12)$, size $8$: $(3,5)$, $(3,8)$, $(4,6)$, $(4,7)$, $(5,5)$, $(5,8)$, $(6,2)$, $(6,11)$;
\item $(a,b)=(6,13)$, size $8$: $(1,3)$, $(1,10)$, $(2,2)$, $(2,11)$, $(5,2)$, $(5,11)$, $(6,3)$, $(6,10)$;
\item $(a,b)=(6,14)$, size $8$: $(1,4)$, $(1,11)$, $(2,3)$, $(2,12)$, $(5,3)$, $(5,12)$, $(6,4)$, $(6,11)$.
\end{itemize}

\subsection{Triple domination}
Minimum $3$-dominating sets of $G_n$:
\begin{itemize}
\item $n=3$, size $9$: $(1,1)$, $(1,2)$, $(1,3)$, $(2,1)$, $(2,2)$, $(2,3)$, $(3,1)$, $(3,2)$, $(3,3)$;
\item $n=4$, size $9$: $(1,1)$, $(1,2)$, $(1,3)$, $(2,1)$, $(2,2)$, $(2,3)$, $(3,1)$, $(3,2)$, $(3,3)$;
\item $n=5$, size $9$: $(1,1)$, $(1,3)$, $(1,5)$, $(3,1)$, $(3,3)$, $(3,5)$, $(5,1)$, $(5,3)$, $(5,5)$;
\item $n=6$, size $12$: $(2,3)$, $(2,4)$, $(2,6)$, $(3,1)$, $(3,3)$, $(3,4)$, $(5,1)$, $(5,4)$, $(5,6)$, $(6,1)$, $(6,3)$, $(6,6)$;
\item $n=7$, size $12$: $(1,1)$, $(1,3)$, $(1,7)$, $(3,1)$, $(3,3)$, $(3,5)$, $(5,3)$, $(5,5)$, $(5,7)$, $(7,1)$, $(7,5)$, $(7,7)$;
\item $n=8$, size $13$: $(1,2)$, $(1,6)$, $(1,8)$, $(3,2)$, $(3,4)$, $(3,8)$, $(5,2)$, $(5,4)$, $(5,6)$, $(6,3)$, $(7,4)$, $(7,6)$, $(7,8)$.
\end{itemize}

\subsection{No three in line in triangles}
Largest subsets of $\Delta_n$ with no three collinear points, for $10\le n\le18$ (for $n\le9$ such sets are easy to find by hand):
\begin{itemize}
\item $n=10$, size $13$: $(1,6)$, $(1,7)$, $(2,4)$, $(2,6)$, $(3,7)$, $(3,8)$, $(4,1)$, $(4,2)$, $(5,4)$, $(5,5)$, $(6,1)$, $(6,3)$, $(8,3)$;
\item $n=11$, size $15$: $(1,5)$, $(1,7)$, $(2,4)$, $(2,6)$, $(3,2)$, $(3,8)$, $(4,3)$, $(4,5)$, $(5,6)$, $(5,7)$, $(6,1)$, $(6,3)$, $(8,2)$, $(8,4)$, $(9,1)$;
\item $n=12$, size $16$: $(1,8)$, $(1,9)$, $(2,4)$, $(2,11)$, $(3,4)$, $(3,6)$, $(4,6)$, $(4,9)$, $(5,1)$, $(5,2)$, $(6,2)$, $(6,5)$, $(7,1)$, $(7,5)$, $(8,3)$, $(9,3)$;
\item $n=13$, size $17$: $(1,2)$, $(1,7)$, $(2,5)$, $(2,9)$, $(3,9)$, $(3,10)$, $(4,2)$, $(4,6)$, $(5,1)$, $(5,4)$, $(6,5)$, $(6,8)$, $(7,1)$, $(7,3)$, $(8,6)$, $(9,3)$, $(9,4)$;
\item $n=14$, size $19$: $(1,9)$, $(1,14)$, $(2,4)$, $(2,6)$, $(3,5)$, $(3,7)$, $(4,7)$, $(4,9)$, $(5,2)$, $(5,8)$, $(6,1)$, $(6,3)$, $(7,2)$, $(7,8)$, $(8,4)$, $(8,6)$, $(9,3)$, $(9,5)$, $(10,1)$;
\item $n=15$, size $20$: $(1,5)$, $(1,6)$, $(2,8)$, $(2,11)$, $(3,5)$, $(3,6)$, $(4,3)$, $(4,11)$, $(5,9)$, $(5,10)$, $(6,2)$, $(6,3)$, $(7,4)$, $(7,7)$, $(8,4)$, $(8,8)$, $(9,7)$, $(10,1)$, $(10,2)$, $(12,1)$;
\item $n=16$, size $22$: $(1,6)$, $(1,9)$, $(2,6)$, $(2,9)$, $(3,10)$, $(3,11)$, $(4,4)$, $(4,5)$, $(5,2)$, $(5,4)$, $(6,10)$, $(6,11)$, $(7,5)$, $(7,8)$, $(8,7)$, $(8,8)$, $(9,1)$, $(9,3)$, $(10,1)$, $(10,7)$, $(11,2)$, $(11,3)$;
\item $n=17$, size $23$: $(1,10)$, $(1,11)$, $(2,7)$, $(2,10)$, $(3,2)$, $(3,8)$, $(4,3)$, $(4,5)$, $(5,11)$, $(5,13)$, $(6,4)$, $(6,8)$, $(7,1)$, $(7,9)$, $(8,6)$, $(8,9)$, $(9,1)$, $(9,4)$, $(10,5)$, $(10,7)$, $(11,2)$, $(12,3)$, $(12,6)$;
\item $n=18$, size $24$: $(1,7)$, $(1,10)$, $(2,6)$, $(2,10)$, $(3,4)$, $(3,7)$, $(4,11)$, $(4,14)$, $(5,6)$, $(5,12)$, $(6,8)$, $(6,9)$, $(7,2)$, $(7,3)$, $(8,1)$, $(8,11)$, $(9,8)$, $(10,3)$, $(10,9)$, $(11,1)$, $(11,5)$, $(12,2)$, $(12,4)$, $(13,5)$.
\end{itemize}

\subsection{Further polygons}
Minimum dominating sets of $nP_2\cap\Z^2=\{(x,y)\in\Z^2:x,y\ge0,\ x+2y\le2n\}$ (Table~\ref{tab:P2}), for $6\le n\le9$:
\begin{itemize}
\item $n=6$, size $6$: $(3,2)$, $(4,1)$, $(5,1)$, $(5,2)$, $(6,0)$, $(7,0)$;
\item $n=7$, size $8$: $(0,1)$, $(0,2)$, $(1,0)$, $(1,3)$, $(2,0)$, $(2,1)$, $(2,2)$, $(2,3)$;
\item $n=8$, size $8$: $(7,3)$, $(9,2)$, $(9,3)$, $(12,1)$, $(12,2)$, $(13,1)$, $(14,0)$, $(16,0)$;
\item $n=9$, size $8$: $(6,2)$, $(6,3)$, $(7,2)$, $(8,0)$, $(8,3)$, $(9,1)$, $(10,0)$, $(10,1)$.
\end{itemize}
A minimum dominating set of the $91$-point hexagonal array $\{(x,y):0\le x,y\le10,\ \abs{x-y}\le5\}$ (the case $n=5$ of Section~\ref{sec:computations}) is
$(1,3)$, $(2,2)$, $(2,5)$, $(5,2)$, $(5,8)$, $(8,5)$, $(8,8)$, $(9,7)$.
The six points $(2,2)$, $(2,5)$, $(5,2)$, $(5,8)$, $(8,5)$, $(8,8)$ are the vertices of a hexagon homothetic to $H$ with centre $(5,5)$, as for $n=4$; the remaining two points $(1,3)$ and $(9,7)$ are symmetric with respect to the centre.


\begin{thebibliography}{115}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Ackerman(2019)]{Ackerman2019}
Eyal Ackerman.
\newblock On topological graphs with at most four crossings per edge.
\newblock \emph{Computational Geometry}, 85:\penalty0 Paper No. 101574, 2019.
\newblock \doi{10.1016/j.comgeo.2019.101574}.

\bibitem[Adena et~al.(1974)Adena, Holton, and Kelly]{AdenaHoltonKelly1974}
Michael~A. Adena, Derek~A. Holton, and Patrick~A. Kelly.
\newblock Some thoughts on the no-three-in-line problem.
\newblock In \emph{Combinatorial Mathematics (Proc. Second Australian Conf.)},
  volume 403 of \emph{Lecture Notes in Mathematics}, pages 6--17. Springer,
  Berlin, 1974.
\newblock \doi{10.1007/BFb0057371}.

\bibitem[Aichholzer et~al.(2023)Aichholzer, Eppstein, and Hainzl]{AEH2023}
Oswin Aichholzer, David Eppstein, and Eva-Maria Hainzl.
\newblock Geometric dominating sets -- a minimum version of the
  {No-Three-In-Line} {Problem}.
\newblock \emph{Computational Geometry}, 108:\penalty0 Paper No. 101913, 2023.
\newblock \doi{10.1016/j.comgeo.2022.101913}.
\newblock Preprint: arXiv:2203.13170.

\bibitem[Aigner and Ziegler(2018)]{AignerZiegler2018}
Martin Aigner and G{\"u}nter~M. Ziegler.
\newblock \emph{Proofs from {THE BOOK}}.
\newblock Springer, Berlin, sixth edition, 2018.
\newblock \doi{10.1007/978-3-662-57265-8}.

\bibitem[Ajtai et~al.(1982)Ajtai, Chv{\'a}tal, Newborn, and
  Szemer{\'e}di]{AjtaiChvatalNewbornSzemeredi1982}
M.~Ajtai, V.~Chv{\'a}tal, M.~M. Newborn, and E.~Szemer{\'e}di.
\newblock Crossing-free subgraphs.
\newblock In \emph{Theory and Practice of Combinatorics}, volume~60 of
  \emph{North-Holland Mathematics Studies}, pages 9--12. North-Holland,
  Amsterdam, 1982.
\newblock \doi{10.1016/S0304-0208(08)73484-4}.

\bibitem[Alon(1991)]{Alon1991}
Noga Alon.
\newblock Economical coverings of sets of lattice points.
\newblock \emph{Geometric and Functional Analysis}, 1\penalty0 (3):\penalty0
  225--230, 1991.
\newblock \doi{10.1007/BF01896202}.

\bibitem[Alon and F{\"u}redi(1993)]{AlonFuredi1993}
Noga Alon and Zolt{\'a}n F{\"u}redi.
\newblock Covering the cube by affine hyperplanes.
\newblock \emph{European Journal of Combinatorics}, 14\penalty0 (2):\penalty0
  79--83, 1993.
\newblock \doi{10.1006/eujc.1993.1011}.

\bibitem[Bailleux and Boufkhad(2003)]{BailleuxBoufkhad2003}
Olivier Bailleux and Yacine Boufkhad.
\newblock Efficient {CNF} encoding of {Boolean} cardinality constraints.
\newblock In \emph{Principles and Practice of Constraint Programming -- CP
  2003}, volume 2833 of \emph{Lecture Notes in Computer Science}, pages
  108--122. Springer, Berlin, 2003.
\newblock \doi{10.1007/978-3-540-45193-8_8}.

\bibitem[Baker et~al.(2001)Baker, Harman, and Pintz]{BakerHarmanPintz2001}
R.~C. Baker, G.~Harman, and J.~Pintz.
\newblock The difference between consecutive primes, {II}.
\newblock \emph{Proceedings of the London Mathematical Society}, 83\penalty0
  (3):\penalty0 532--562, 2001.
\newblock \doi{10.1112/plms/83.3.532}.

\bibitem[Balko et~al.(2019)Balko, Cibulka, and Valtr]{BalkoCibulkaValtr2019}
Martin Balko, Josef Cibulka, and Pavel Valtr.
\newblock Covering lattice points by subspaces and counting point--hyperplane
  incidences.
\newblock \emph{Discrete \& Computational Geometry}, 61\penalty0 (2):\penalty0
  325--354, 2019.
\newblock \doi{10.1007/s00454-018-9970-7}.

\bibitem[Balogh and Solymosi(2018)]{BaloghSolymosi2018}
J{\'o}zsef Balogh and J{\'o}zsef Solymosi.
\newblock On the number of points in general position in the plane.
\newblock \emph{Discrete Analysis}, pages Paper No. 16, 20 pp., 2018.
\newblock \doi{10.19086/da.4438}.
\newblock Preprint: arXiv:1704.05089.

\bibitem[Balogh et~al.(2015)Balogh, Morris, and
  Samotij]{BaloghMorrisSamotij2015}
J{\'o}zsef Balogh, Robert Morris, and Wojciech Samotij.
\newblock Independent sets in hypergraphs.
\newblock \emph{Journal of the American Mathematical Society}, 28\penalty0
  (3):\penalty0 669--709, 2015.
\newblock \doi{10.1090/S0894-0347-2014-00816-X}.

\bibitem[Balogh et~al.(2019)Balogh, Morris, and
  Samotij]{BaloghMorrisSamotijICM2018}
J{\'o}zsef Balogh, Robert Morris, and Wojciech Samotij.
\newblock The method of hypergraph containers.
\newblock In \emph{Proceedings of the International Congress of Mathematicians
  (ICM 2018)}, volume~4, pages 3059--3092. World Scientific, Singapore, 2019.
\newblock \doi{10.1142/9789813272880_0172}.

\bibitem[B{\'a}r{\'a}ny et~al.(2001)B{\'a}r{\'a}ny, Harcos, Pach, and
  Tardos]{BaranyHarcosPachTardos2001}
Imre B{\'a}r{\'a}ny, Gergely Harcos, J{\'a}nos Pach, and G{\'a}bor Tardos.
\newblock Covering lattice points by subspaces.
\newblock \emph{Periodica Mathematica Hungarica}, 43\penalty0 (1--2):\penalty0
  93--103, 2001.
\newblock \doi{10.1023/A:1015233631926}.

\bibitem[Beck(1983)]{Beck1983}
J{\'o}zsef Beck.
\newblock On the lattice property of the plane and some problems of {Dirac},
  {Motzkin} and {Erd\H{o}s} in combinatorial geometry.
\newblock \emph{Combinatorica}, 3\penalty0 (3--4):\penalty0 281--297, 1983.
\newblock \doi{10.1007/BF02579184}.

\bibitem[Beck and Robins(2015)]{BeckRobins2015}
Matthias Beck and Sinai Robins.
\newblock \emph{Computing the Continuous Discretely: Integer-Point Enumeration
  in Polyhedra}.
\newblock Undergraduate Texts in Mathematics. Springer, New York, second
  edition, 2015.
\newblock \doi{10.1007/978-1-4939-2969-6}.

\bibitem[Biere et~al.(2024)Biere, Faller, Fazekas, Fleury, Froleyks, and
  Pollitt]{BiereEtAl2024}
Armin Biere, Tobias Faller, Katalin Fazekas, Mathias Fleury, Nils Froleyks, and
  Florian Pollitt.
\newblock {CaDiCaL} 2.0.
\newblock In \emph{Computer Aided Verification (CAV 2024)}, volume 14681 of
  \emph{Lecture Notes in Computer Science}, pages 133--152. Springer, Cham,
  2024.
\newblock \doi{10.1007/978-3-031-65627-9_7}.

\bibitem[Bose and Chowla(1962)]{BoseChowla1962}
R.~C. Bose and S.~Chowla.
\newblock Theorems in the additive theory of numbers.
\newblock \emph{Commentarii Mathematici Helvetici}, 37:\penalty0 141--147,
  1962.
\newblock \doi{10.1007/BF02566968}.

\bibitem[Brass and Knauer(2003)]{BrassKnauer2003}
Peter Brass and Christian Knauer.
\newblock On counting point-hyperplane incidences.
\newblock \emph{Computational Geometry}, 25\penalty0 (1--2):\penalty0 13--20,
  2003.
\newblock \doi{10.1016/S0925-7721(02)00127-X}.

\bibitem[Brass et~al.(2005)Brass, Moser, and Pach]{BrassMoserPach2005}
Peter Brass, William Moser, and J{\'a}nos Pach.
\newblock \emph{Research Problems in Discrete Geometry}.
\newblock Springer, New York, 2005.
\newblock \doi{10.1007/0-387-29929-7}.

\bibitem[Brouwer and Schrijver(1978)]{BrouwerSchrijver1978}
A.~E. Brouwer and A.~Schrijver.
\newblock The blocking number of an affine space.
\newblock \emph{Journal of Combinatorial Theory, Series A}, 24\penalty0
  (2):\penalty0 251--253, 1978.
\newblock \doi{10.1016/0097-3165(78)90013-4}.

\bibitem[Cassels(1959)]{Cassels1959}
J.~W.~S. Cassels.
\newblock \emph{An Introduction to the Geometry of Numbers}, volume~99 of
  \emph{Grundlehren der mathematischen Wissenschaften}.
\newblock Springer-Verlag, Berlin, 1959.
\newblock \doi{10.1007/978-3-642-62035-5}.

\bibitem[Chandran~S. et~al.(2025)Chandran~S., Klav{\v{z}}ar, and
  Tuite]{ChandranKlavzarTuite2025}
Ullas Chandran~S., Sandi Klav{\v{z}}ar, and James Tuite.
\newblock The general position problem: a survey, 2025.
\newblock URL \url{https://arxiv.org/abs/2501.19385}.

\bibitem[Cilleruelo(2010)]{Cilleruelo2010}
Javier Cilleruelo.
\newblock Sidon sets in {$\mathbb{N}^d$}.
\newblock \emph{Journal of Combinatorial Theory, Series A}, 117\penalty0
  (7):\penalty0 857--871, 2010.
\newblock \doi{10.1016/j.jcta.2009.12.003}.

\bibitem[Clarkson et~al.(1990)Clarkson, Edelsbrunner, Guibas, Sharir, and
  Welzl]{ClarksonEtAl1990}
Kenneth~L. Clarkson, Herbert Edelsbrunner, Leonidas~J. Guibas, Micha Sharir,
  and Emo Welzl.
\newblock Combinatorial complexity bounds for arrangements of curves and
  spheres.
\newblock \emph{Discrete \& Computational Geometry}, 5\penalty0 (2):\penalty0
  99--160, 1990.
\newblock \doi{10.1007/BF02187783}.

\bibitem[Cockayne(1990)]{Cockayne1990}
E.~J. Cockayne.
\newblock Chessboard domination problems.
\newblock \emph{Discrete Mathematics}, 86\penalty0 (1--3):\penalty0 13--20,
  1990.
\newblock \doi{10.1016/0012-365X(90)90344-H}.

\bibitem[Cooper et~al.(2014)Cooper, Pikhurko, Schmitt, and
  Warrington]{CooperPikhurkoSchmittWarrington2014}
Alec~S. Cooper, Oleg Pikhurko, John~R. Schmitt, and Gregory~S. Warrington.
\newblock Martin {Gardner}'s minimum no-3-in-a-line problem.
\newblock \emph{The American Mathematical Monthly}, 121\penalty0 (3):\penalty0
  213--221, 2014.
\newblock \doi{10.4169/amer.math.monthly.121.03.213}.

\bibitem[Cox et~al.(2011)Cox, Little, and Schenck]{CoxLittleSchenck2011}
David~A. Cox, John~B. Little, and Henry~K. Schenck.
\newblock \emph{Toric Varieties}, volume 124 of \emph{Graduate Studies in
  Mathematics}.
\newblock American Mathematical Society, Providence, RI, 2011.
\newblock \doi{10.1090/gsm/124}.

\bibitem[Dudeney(1917)]{Dudeney1917}
Henry~Ernest Dudeney.
\newblock \emph{Amusements in Mathematics}.
\newblock Thomas Nelson and Sons, London, 1917.
\newblock URL \url{https://www.gutenberg.org/ebooks/16713}.
\newblock Reprinted by Dover Publications, New York, 1958.

\bibitem[Dusart(2018)]{Dusart2018}
Pierre Dusart.
\newblock Explicit estimates of some functions over primes.
\newblock \emph{The Ramanujan Journal}, 45\penalty0 (1):\penalty0 227--251,
  2018.
\newblock \doi{10.1007/s11139-016-9839-4}.

\bibitem[Eppstein(2018)]{Eppstein2018}
David Eppstein.
\newblock \emph{Forbidden Configurations in Discrete Geometry}.
\newblock Cambridge University Press, Cambridge, 2018.
\newblock \doi{10.1017/9781108539180}.

\bibitem[Erd{\H{o}}s and Tur{\'a}n(1941)]{ErdosTuran1941}
P.~Erd{\H{o}}s and P.~Tur{\'a}n.
\newblock On a problem of {Sidon} in additive number theory, and on some
  related problems.
\newblock \emph{Journal of the London Mathematical Society}, s1-16\penalty0
  (4):\penalty0 212--215, 1941.
\newblock \doi{10.1112/jlms/s1-16.4.212}.

\bibitem[Erd{\H{o}}s and Purdy(1971)]{ErdosPurdy1971}
Paul Erd{\H{o}}s and George Purdy.
\newblock Some extremal problems in geometry.
\newblock \emph{Journal of Combinatorial Theory, Series A}, 10\penalty0
  (3):\penalty0 246--252, 1971.
\newblock \doi{10.1016/0097-3165(71)90028-8}.

\bibitem[Erd{\H{o}}s and Simonovits(1983)]{ErdosSimonovits1983}
Paul Erd{\H{o}}s and Mikl{\'o}s Simonovits.
\newblock Supersaturated graphs and hypergraphs.
\newblock \emph{Combinatorica}, 3\penalty0 (2):\penalty0 181--192, 1983.
\newblock \doi{10.1007/BF02579292}.

\bibitem[Flammenkamp(1992)]{Flammenkamp1992}
Achim Flammenkamp.
\newblock Progress in the no-three-in-line-problem.
\newblock \emph{Journal of Combinatorial Theory, Series A}, 60\penalty0
  (2):\penalty0 305--311, 1992.
\newblock \doi{10.1016/0097-3165(92)90012-J}.

\bibitem[Flammenkamp(1998)]{Flammenkamp1998}
Achim Flammenkamp.
\newblock Progress in the no-three-in-line problem, {II}.
\newblock \emph{Journal of Combinatorial Theory, Series A}, 81\penalty0
  (1):\penalty0 108--113, 1998.
\newblock \doi{10.1006/jcta.1997.2829}.

\bibitem[Fowler et~al.(2012)Fowler, Groot, Pandya, and
  Snapp]{FowlerGrootPandyaSnapp2012}
Jim Fowler, Andrew Groot, Deven Pandya, and Bart Snapp.
\newblock The no-three-in-line problem on a torus, 2012.
\newblock URL \url{https://arxiv.org/abs/1203.6604}.

\bibitem[Froese et~al.(2017)Froese, Kanj, Nichterlein, and
  Niedermeier]{FroeseKanjNichterleinNiedermeier2017}
Vincent Froese, Iyad Kanj, Andr{\'e} Nichterlein, and Rolf Niedermeier.
\newblock Finding points in general position.
\newblock \emph{International Journal of Computational Geometry \&
  Applications}, 27\penalty0 (4):\penalty0 277--296, 2017.
\newblock \doi{10.1142/S021819591750008X}.

\bibitem[Fulton(1993)]{Fulton1993}
William Fulton.
\newblock \emph{Introduction to Toric Varieties}, volume 131 of \emph{Annals of
  Mathematics Studies}.
\newblock Princeton University Press, Princeton, NJ, 1993.
\newblock \doi{10.1515/9781400882526}.

\bibitem[F{\"u}redi(1991)]{Furedi1991}
Zolt{\'a}n F{\"u}redi.
\newblock Maximal independent subsets in {Steiner} systems and in planar sets.
\newblock \emph{SIAM Journal on Discrete Mathematics}, 4\penalty0 (2):\penalty0
  196--199, 1991.
\newblock \doi{10.1137/0404019}.

\bibitem[Furstenberg and Katznelson(1978)]{FurstenbergKatznelson1978}
H.~Furstenberg and Y.~Katznelson.
\newblock An ergodic {Szemer\'edi} theorem for commuting transformations.
\newblock \emph{Journal d'Analyse Math{\'e}matique}, 34:\penalty0 275--291,
  1978.
\newblock \doi{10.1007/BF02790016}.

\bibitem[Furstenberg and Katznelson(1991)]{FurstenbergKatznelson1991}
H.~Furstenberg and Y.~Katznelson.
\newblock A density version of the {Hales--Jewett} theorem.
\newblock \emph{Journal d'Analyse Math{\'e}matique}, 57:\penalty0 64--119,
  1991.
\newblock \doi{10.1007/BF03041066}.

\bibitem[G{\'a}briel et~al.(2026)G{\'a}briel, J{\'a}nosik, Melj{\'a}n, and
  N{\'a}dor]{GabrielEtAl2026}
Tam{\'a}s G{\'a}briel, M{\'a}t{\'e} J{\'a}nosik, D{\'a}vid Melj{\'a}n, and
  Benedek N{\'a}dor.
\newblock The extensible no-$(k(n)+1)$-in-line problem, 2026.
\newblock URL \url{https://arxiv.org/abs/2606.02843}.

\bibitem[Gardner(1976)]{Gardner1976}
Martin Gardner.
\newblock Mathematical games: Combinatorial problems, some old, some new and
  all newly attacked by computer.
\newblock \emph{Scientific American}, 235\penalty0 (4):\penalty0 131--137,
  1976.
\newblock URL \url{https://www.jstor.org/stable/24950467}.

\bibitem[Ghosal(2026)]{Ghosal2026extensible}
Anubhab Ghosal.
\newblock A note on the extensible no-three-in-line problem, 2026.
\newblock URL \url{https://arxiv.org/abs/2605.07000}.

\bibitem[Ghosal et~al.(2026)Ghosal, Goenka, Grebennikov, Keevash, Kwan, and
  Pham]{GhosalEtAl2026}
Anubhab Ghosal, Ritesh Goenka, Alexandr Grebennikov, Peter Keevash, Matthew
  Kwan, and Huy~Tuan Pham.
\newblock No-$(k+1)$-in-line problem for $k\geqslant 3$, 2026.
\newblock URL \url{https://arxiv.org/abs/2607.05255}.

\bibitem[Grebennikov and Kwan(2025)]{GrebennikovKwan2025}
Alexandr Grebennikov and Matthew Kwan.
\newblock No-$(k+1)$-in-line problem for large constant $k$, 2025.
\newblock URL \url{https://arxiv.org/abs/2510.17743}.

\bibitem[Green and Tao(2013)]{GreenTao2013}
Ben Green and Terence Tao.
\newblock On sets defining few ordinary lines.
\newblock \emph{Discrete \& Computational Geometry}, 50\penalty0 (2):\penalty0
  409--468, 2013.
\newblock \doi{10.1007/s00454-013-9518-9}.

\bibitem[Guth(2016)]{Guth2016}
Larry Guth.
\newblock \emph{Polynomial Methods in Combinatorics}, volume~64 of
  \emph{University Lecture Series}.
\newblock American Mathematical Society, Providence, RI, 2016.
\newblock \doi{10.1090/ulect/064}.

\bibitem[Guth and Katz(2015)]{GuthKatz2015}
Larry Guth and Nets~Hawk Katz.
\newblock On the {Erd\H{o}s} distinct distances problem in the plane.
\newblock \emph{Annals of Mathematics}, 181\penalty0 (1):\penalty0 155--190,
  2015.
\newblock \doi{10.4007/annals.2015.181.1.2}.

\bibitem[Guy(1981)]{Guy1981}
Richard~K. Guy.
\newblock \emph{Unsolved Problems in Number Theory}.
\newblock Problem Books in Mathematics. Springer-Verlag, New York--Berlin,
  1981.
\newblock \doi{10.1007/978-1-4757-1738-9}.

\bibitem[Guy(2004)]{Guy2004}
Richard~K. Guy.
\newblock \emph{Unsolved Problems in Number Theory}.
\newblock Problem Books in Mathematics. Springer, New York, third edition,
  2004.
\newblock \doi{10.1007/978-0-387-26677-0}.

\bibitem[Guy and Kelly(1968)]{GuyKelly1968}
Richard~K. Guy and Patrick~A. Kelly.
\newblock The no-three-in-line problem.
\newblock \emph{Canadian Mathematical Bulletin}, 11\penalty0 (4):\penalty0
  527--531, 1968.
\newblock \doi{10.4153/CMB-1968-062-3}.

\bibitem[Hales and Jewett(1963)]{HalesJewett1963}
A.~W. Hales and R.~I. Jewett.
\newblock Regularity and positional games.
\newblock \emph{Transactions of the American Mathematical Society},
  106\penalty0 (2):\penalty0 222--229, 1963.
\newblock \doi{10.1090/S0002-9947-1963-0143712-1}.

\bibitem[Hall et~al.(1975)Hall, Jackson, Sudbery, and
  Wild]{HallJacksonSudberyWild1975}
R.~R. Hall, T.~H. Jackson, A.~Sudbery, and K.~Wild.
\newblock Some advances in the no-three-in-line problem.
\newblock \emph{Journal of Combinatorial Theory, Series A}, 18\penalty0
  (3):\penalty0 336--341, 1975.
\newblock \doi{10.1016/0097-3165(75)90043-6}.

\bibitem[Hardin(2011)]{OEISA194136}
R.~H. Hardin.
\newblock Sequence {A194136}: number of ways to arrange $k$ indistinguishable
  points on an $n\times n\times n$ triangular grid so that no three points are
  collinear at any angle.
\newblock The On-Line Encyclopedia of Integer Sequences, 2011.
\newblock URL \url{https://oeis.org/A194136}.

\bibitem[Hardy and Wright(2008)]{HardyWright2008}
G.~H. Hardy and E.~M. Wright.
\newblock \emph{An Introduction to the Theory of Numbers}.
\newblock Oxford University Press, Oxford, sixth edition, 2008.
\newblock \doi{10.1093/oso/9780199219858.001.0001}.
\newblock Revised by D. R. Heath-Brown and J. H. Silverman.

\bibitem[Haynes et~al.(1998)Haynes, Hedetniemi, and
  Slater]{HaynesHedetniemiSlater1998}
Teresa~W. Haynes, Stephen~T. Hedetniemi, and Peter~J. Slater.
\newblock \emph{Fundamentals of Domination in Graphs}, volume 208 of
  \emph{Monographs and Textbooks in Pure and Applied Mathematics}.
\newblock Marcel Dekker, New York, 1998.
\newblock \doi{10.1201/9781482246582}.

\bibitem[Heule et~al.(2016)Heule, Kullmann, and Marek]{HeuleKullmannMarek2016}
Marijn J.~H. Heule, Oliver Kullmann, and Victor~W. Marek.
\newblock Solving and verifying the {Boolean} {Pythagorean} triples problem via
  cube-and-conquer.
\newblock In \emph{Theory and Applications of Satisfiability Testing -- SAT
  2016}, volume 9710 of \emph{Lecture Notes in Computer Science}, pages
  228--245. Springer, Cham, 2016.
\newblock \doi{10.1007/978-3-319-40970-2_15}.

\bibitem[Huangfu and Hall(2018)]{HuangfuHall2018}
Q.~Huangfu and J.~A.~J. Hall.
\newblock Parallelizing the dual revised simplex method.
\newblock \emph{Mathematical Programming Computation}, 10\penalty0
  (1):\penalty0 119--142, 2018.
\newblock \doi{10.1007/s12532-017-0130-5}.

\bibitem[Ignatiev et~al.(2018)Ignatiev, Morgado, and
  Marques-Silva]{IgnatievMorgadoMarquesSilva2018}
Alexey Ignatiev, Antonio Morgado, and Joao Marques-Silva.
\newblock {PySAT}: A {Python} toolkit for prototyping with {SAT} oracles.
\newblock In \emph{Theory and Applications of Satisfiability Testing -- SAT
  2018}, volume 10929 of \emph{Lecture Notes in Computer Science}, pages
  428--437. Springer, Cham, 2018.
\newblock \doi{10.1007/978-3-319-94144-8_26}.

\bibitem[Jamison(1977)]{Jamison1977}
Robert~E. Jamison.
\newblock Covering finite fields with cosets of subspaces.
\newblock \emph{Journal of Combinatorial Theory, Series A}, 22\penalty0
  (3):\penalty0 253--266, 1977.
\newblock \doi{10.1016/0097-3165(77)90001-2}.

\bibitem[J{\'a}nosik et~al.(2026)J{\'a}nosik, N{\'a}dor, Nagy, and
  Simon]{JanosikNadorNagySimon2026}
M{\'a}t{\'e} J{\'a}nosik, Art{\'u}r N{\'a}dor, Zolt{\'a}n~L{\'o}r{\'a}nt Nagy,
  and L{\'a}szl{\'o}~Bence Simon.
\newblock Avoiding configurations of small size in the square grid, 2026.
\newblock URL \url{https://arxiv.org/abs/2601.14465}.

\bibitem[Kamenetsky(2026)]{Kamenetsky2026}
Dmitry Kamenetsky.
\newblock A super-polylogarithmic excess in the no-three-in-line problem, 2026.
\newblock URL \url{https://arxiv.org/abs/2612.02903}.

\bibitem[Kaplan et~al.(2012)Kaplan, Matou{\v{s}}ek, and
  Sharir]{KaplanMatousekSharir2012}
Haim Kaplan, Ji{\v{r}}{\'\i} Matou{\v{s}}ek, and Micha Sharir.
\newblock Simple proofs of classical theorems in discrete geometry via the
  {Guth--Katz} polynomial partitioning technique.
\newblock \emph{Discrete \& Computational Geometry}, 48\penalty0 (3):\penalty0
  499--517, 2012.
\newblock \doi{10.1007/s00454-012-9443-3}.

\bibitem[Koml{\'o}s et~al.(1982)Koml{\'o}s, Pintz, and
  Szemer{\'e}di]{KomlosPintzSzemeredi1982}
J{\'a}nos Koml{\'o}s, J{\'a}nos Pintz, and Endre Szemer{\'e}di.
\newblock A lower bound for {Heilbronn's} problem.
\newblock \emph{Journal of the London Mathematical Society}, s2-25\penalty0
  (1):\penalty0 13--24, 1982.
\newblock \doi{10.1112/jlms/s2-25.1.13}.

\bibitem[Korsky(2026{\natexlab{a}})]{Korsky2026extensible}
Samuel Korsky.
\newblock A linear lower bound for the extensible no-three-in-line problem.
\newblock Hexagon, identifier 2611.00977, 2026{\natexlab{a}}.
\newblock URL \url{https://hexagonmath.org/abs/2611.00977}.

\bibitem[Korsky(2026{\natexlab{b}})]{Korsky2026guarding}
Samuel Korsky.
\newblock Guarding finite point sets in the plane.
\newblock Hexagon, identifier 2612.00664, 2026{\natexlab{b}}.
\newblock URL \url{https://hexagonmath.org/abs/2612.00664}.

\bibitem[Kov{\'a}cs et~al.(2025)Kov{\'a}cs, Nagy, and
  Szab{\'o}]{KovacsNagySzabo2025}
Benedek Kov{\'a}cs, Zolt{\'a}n~L{\'o}r{\'a}nt Nagy, and D{\'a}vid~R. Szab{\'o}.
\newblock Settling the no-$(k+1)$-in-line problem when $k$ is not small, 2025.
\newblock URL \url{https://arxiv.org/abs/2502.00176}.

\bibitem[Kov{\'a}cs et~al.(2026)Kov{\'a}cs, Nagy, and
  Szab{\'o}]{KovacsNagySzabo2026}
Benedek Kov{\'a}cs, Zolt{\'a}n~L{\'o}r{\'a}nt Nagy, and D{\'a}vid~R. Szab{\'o}.
\newblock Randomised algebraic constructions for the no-$(k+1)$-in-line
  problem.
\newblock \emph{Advances in Combinatorics}, page Paper No. 7, 2026.
\newblock \doi{10.19086/aic.2026.7}.
\newblock Preprint: arXiv:2508.07632.

\bibitem[Ku and Wong(2018)]{KuWong2018}
Cheng~Yeaw Ku and Kok~Bin Wong.
\newblock On no-three-in-line problem on $m$-dimensional torus.
\newblock \emph{Graphs and Combinatorics}, 34\penalty0 (2):\penalty0 355--364,
  2018.
\newblock \doi{10.1007/s00373-018-1878-8}.

\bibitem[Kudriashov(2026)]{Kudriashov2026}
Aleksei Kudriashov.
\newblock Certified computations on no-three-in-line problems: exact values and
  witnesses in the cube, and the {Guy--Kelly} count in the plane, 2026.
\newblock URL \url{https://arxiv.org/abs/2609.25133}.

\bibitem[Lefmann(2008)]{Lefmann2008}
Hanno Lefmann.
\newblock No $l$ grid-points in spaces of small dimension.
\newblock In \emph{Algorithmic Aspects in Information and Management (AAIM
  2008)}, volume 5034 of \emph{Lecture Notes in Computer Science}, pages
  259--270. Springer, Berlin, 2008.
\newblock \doi{10.1007/978-3-540-68880-8_25}.

\bibitem[Leighton(1983)]{Leighton1983}
Frank~Thomson Leighton.
\newblock \emph{Complexity Issues in {VLSI}: Optimal Layouts for the
  Shuffle-Exchange Graph and Other Networks}.
\newblock Foundations of Computing Series. MIT Press, Cambridge, MA, 1983.
\newblock ISBN 0-262-12104-2.
\newblock URL \url{https://openlibrary.org/books/OL3165964M}.

\bibitem[Lindstr{\"o}m(1972)]{Lindstrom1972}
Bernt Lindstr{\"o}m.
\newblock On {$B_2$}-sequences of vectors.
\newblock \emph{Journal of Number Theory}, 4\penalty0 (3):\penalty0 261--265,
  1972.
\newblock \doi{10.1016/0022-314X(72)90052-2}.

\bibitem[Mathar(2008)]{Mathar2008}
Richard~J. Mathar.
\newblock Finite square lattice vertex cover by a baseline set defined with a
  minimum sublattice, 2008.
\newblock URL \url{https://arxiv.org/abs/0811.2434}.

\bibitem[Matou{\v{s}}ek(2002)]{Matousek2002}
Ji{\v{r}}{\'\i} Matou{\v{s}}ek.
\newblock \emph{Lectures on Discrete Geometry}, volume 212 of \emph{Graduate
  Texts in Mathematics}.
\newblock Springer-Verlag, New York, 2002.
\newblock \doi{10.1007/978-1-4613-0039-7}.

\bibitem[Megiddo and Tamir(1982)]{MegiddoTamir1982}
Nimrod Megiddo and Arie Tamir.
\newblock On the complexity of locating linear facilities in the plane.
\newblock \emph{Operations Research Letters}, 1\penalty0 (5):\penalty0
  194--197, 1982.
\newblock \doi{10.1016/0167-6377(82)90039-6}.

\bibitem[Misiak et~al.(2016)Misiak, St{\c{e}}pie{\'n}, Szymaszkiewicz,
  Szymaszkiewicz, and Zwierzchowski]{MisiakEtAl2016}
Aleksander Misiak, Zofia St{\c{e}}pie{\'n}, Alicja Szymaszkiewicz, Lucjan
  Szymaszkiewicz, and Maciej Zwierzchowski.
\newblock A note on the no-three-in-line problem on a torus.
\newblock \emph{Discrete Mathematics}, 339\penalty0 (1):\penalty0 217--221,
  2016.
\newblock \doi{10.1016/j.disc.2015.08.006}.

\bibitem[Nagura(1952)]{Nagura1952}
Jitsuro Nagura.
\newblock On the interval containing at least one prime number.
\newblock \emph{Proceedings of the Japan Academy}, 28\penalty0 (4):\penalty0
  177--181, 1952.
\newblock \doi{10.3792/pja/1195570997}.

\bibitem[Nagy et~al.(2023)Nagy, Nagy, and Woodroofe]{NagyNagyWoodroofe2023}
D{\'a}niel~T. Nagy, Zolt{\'a}n~L{\'o}r{\'a}nt Nagy, and Russ Woodroofe.
\newblock The extensible no-three-in-line problem.
\newblock \emph{European Journal of Combinatorics}, 114:\penalty0 Paper No.
  103796, 2023.
\newblock \doi{10.1016/j.ejc.2023.103796}.

\bibitem[O'Bryant(2004)]{OBryant2004}
Kevin O'Bryant.
\newblock A complete annotated bibliography of work related to {Sidon}
  sequences.
\newblock \emph{The Electronic Journal of Combinatorics}, DS11:\penalty0
  Dynamic Survey 11, 2004.
\newblock \doi{10.37236/32}.

\bibitem[{OEIS Foundation Inc.}(2026)]{OEISA000938}
{OEIS Foundation Inc.}
\newblock Sequence {A000938}: number of collinear point-triples in an $n\times
  n$ grid.
\newblock The On-Line Encyclopedia of Integer Sequences, 2026.
\newblock URL \url{https://oeis.org/A000938}.
\newblock Accessed 2026.

\bibitem[{\"O}sterg{\aa}rd and Weakley(2001)]{OstergardWeakley2001}
Patric R.~J. {\"O}sterg{\aa}rd and William~D. Weakley.
\newblock Values of domination numbers of the queen's graph.
\newblock \emph{The Electronic Journal of Combinatorics}, 8\penalty0
  (1):\penalty0 Research Paper 29, 2001.
\newblock \doi{10.37236/1573}.

\bibitem[Pach and Agarwal(1995)]{PachAgarwal1995}
J{\'a}nos Pach and Pankaj~K. Agarwal.
\newblock \emph{Combinatorial Geometry}.
\newblock Wiley-Interscience Series in Discrete Mathematics and Optimization.
  John Wiley \& Sons, New York, 1995.
\newblock \doi{10.1002/9781118033203}.

\bibitem[Pach and Sharir(2009)]{PachSharir2009}
J{\'a}nos Pach and Micha Sharir.
\newblock \emph{Combinatorial Geometry and Its Algorithmic Applications: The
  {Alcal\'a} Lectures}, volume 152 of \emph{Mathematical Surveys and
  Monographs}.
\newblock American Mathematical Society, Providence, RI, 2009.
\newblock \doi{10.1090/surv/152}.

\bibitem[Pach and T{\'o}th(1997)]{PachToth1997}
J{\'a}nos Pach and G{\'e}za T{\'o}th.
\newblock Graphs drawn with few crossings per edge.
\newblock \emph{Combinatorica}, 17\penalty0 (3):\penalty0 427--439, 1997.
\newblock \doi{10.1007/BF01215922}.

\bibitem[Pach et~al.(2006)Pach, Radoi{\v{c}}i{\'c}, Tardos, and
  T{\'o}th]{PachRadoicicTardosToth2006}
J{\'a}nos Pach, Rado{\v{s}} Radoi{\v{c}}i{\'c}, G{\'a}bor Tardos, and G{\'e}za
  T{\'o}th.
\newblock Improving the crossing lemma by finding more crossings in sparse
  graphs.
\newblock \emph{Discrete \& Computational Geometry}, 36\penalty0 (4):\penalty0
  527--552, 2006.
\newblock \doi{10.1007/s00454-006-1264-9}.

\bibitem[Payne and Wood(2013)]{PayneWood2013}
Michael~S. Payne and David~R. Wood.
\newblock On the general position subset selection problem.
\newblock \emph{SIAM Journal on Discrete Mathematics}, 27\penalty0
  (4):\penalty0 1727--1733, 2013.
\newblock \doi{10.1137/120897493}.

\bibitem[P{\'o}r and Wood(2007)]{PorWood2007}
Attila P{\'o}r and David~R. Wood.
\newblock No-three-in-line-in-{3D}.
\newblock \emph{Algorithmica}, 47\penalty0 (4):\penalty0 481--488, 2007.
\newblock \doi{10.1007/s00453-006-0158-9}.

\bibitem[Prellberg(2026{\natexlab{a}})]{PrellbergCheckerboard}
Thomas Prellberg.
\newblock No-three-in-line sets on the checkerboard grid, 2026{\natexlab{a}}.
\newblock URL \url{https://arxiv.org/abs/2605.09215}.

\bibitem[Prellberg(2026{\natexlab{b}})]{PrellbergWavefront}
Thomas Prellberg.
\newblock A discrete wavefront construction for the no-three-in-line problem,
  2026{\natexlab{b}}.
\newblock URL \url{https://arxiv.org/abs/2612.12629}.

\bibitem[Prellberg(2027)]{Prellberg2027}
Thomas Prellberg.
\newblock Constraint satisfaction programming for the no-three-in-line problem.
\newblock \emph{Journal of Combinatorial Theory, Series A}, 225:\penalty0 Paper
  No. 106244, 2027.
\newblock \doi{10.1016/j.jcta.2026.106244}.
\newblock Preprint: arXiv:2602.07751.

\bibitem[Roche-Newton(2026)]{RocheNewton2026}
Oliver Roche-Newton.
\newblock A general-position problem for planar line arrangements, 2026.
\newblock URL \url{https://arxiv.org/abs/2607.25742}.

\bibitem[Rosser and Schoenfeld(1962)]{RosserSchoenfeld1962}
J.~Barkley Rosser and Lowell Schoenfeld.
\newblock Approximate formulas for some functions of prime numbers.
\newblock \emph{Illinois Journal of Mathematics}, 6\penalty0 (1):\penalty0
  64--94, 1962.
\newblock \doi{10.1215/ijm/1255631807}.

\bibitem[Roth(1951)]{Roth1951}
K.~F. Roth.
\newblock On a problem of {Heilbronn}.
\newblock \emph{Journal of the London Mathematical Society}, s1-26\penalty0
  (3):\penalty0 198--204, 1951.
\newblock \doi{10.1112/jlms/s1-26.3.198}.

\bibitem[Ruzsa(1993)]{Ruzsa1993}
Imre~Z. Ruzsa.
\newblock Solving a linear equation in a set of integers {I}.
\newblock \emph{Acta Arithmetica}, 65\penalty0 (3):\penalty0 259--282, 1993.
\newblock \doi{10.4064/aa-65-3-259-282}.

\bibitem[Saxton and Thomason(2015)]{SaxtonThomason2015}
David Saxton and Andrew Thomason.
\newblock Hypergraph containers.
\newblock \emph{Inventiones Mathematicae}, 201\penalty0 (3):\penalty0 925--992,
  2015.
\newblock \doi{10.1007/s00222-014-0562-8}.

\bibitem[Schmidt(1980)]{Schmidt1980}
Wolfgang~M. Schmidt.
\newblock \emph{Diophantine Approximation}, volume 785 of \emph{Lecture Notes
  in Mathematics}.
\newblock Springer-Verlag, Berlin, 1980.
\newblock \doi{10.1007/978-3-540-38645-2}.

\bibitem[Schoenfeld(1976)]{Schoenfeld1976}
Lowell Schoenfeld.
\newblock Sharper bounds for the {Chebyshev} functions $\theta(x)$ and
  $\psi(x)$. {II}.
\newblock \emph{Mathematics of Computation}, 30\penalty0 (134):\penalty0
  337--360, 1976.
\newblock \doi{10.1090/S0025-5718-1976-0457374-X}.

\bibitem[Singer(1938)]{Singer1938}
James Singer.
\newblock A theorem in finite projective geometry and some applications to
  number theory.
\newblock \emph{Transactions of the American Mathematical Society}, 43\penalty0
  (3):\penalty0 377--385, 1938.
\newblock \doi{10.1090/S0002-9947-1938-1501951-4}.

\bibitem[Sinz(2005)]{Sinz2005}
Carsten Sinz.
\newblock Towards an optimal {CNF} encoding of {Boolean} cardinality
  constraints.
\newblock In \emph{Principles and Practice of Constraint Programming -- CP
  2005}, volume 3709 of \emph{Lecture Notes in Computer Science}, pages
  827--831. Springer, Berlin, 2005.
\newblock \doi{10.1007/11564751_73}.

\bibitem[Skotnica(2019)]{Skotnica2019}
Michael Skotnica.
\newblock No-three-in-line problem on a torus: periodicity.
\newblock \emph{Discrete Mathematics}, 342\penalty0 (12):\penalty0 Paper No.
  111611, 2019.
\newblock \doi{10.1016/j.disc.2019.111611}.

\bibitem[Sudakov and Tomon(2024)]{SudakovTomon2024}
Benny Sudakov and Istv{\'a}n Tomon.
\newblock Evasive sets, covering by subspaces, and point-hyperplane incidences.
\newblock \emph{Discrete \& Computational Geometry}, 72\penalty0 (3):\penalty0
  1333--1347, 2024.
\newblock \doi{10.1007/s00454-023-00601-1}.

\bibitem[Sz{\'e}kely(1997)]{Szekely1997}
L{\'a}szl{\'o}~A. Sz{\'e}kely.
\newblock Crossing numbers and hard {Erd\H{o}s} problems in discrete geometry.
\newblock \emph{Combinatorics, Probability and Computing}, 6\penalty0
  (3):\penalty0 353--358, 1997.
\newblock \doi{10.1017/S0963548397002976}.

\bibitem[Szemer{\'e}di(1975)]{Szemeredi1975}
E.~Szemer{\'e}di.
\newblock On sets of integers containing no $k$ elements in arithmetic
  progression.
\newblock \emph{Acta Arithmetica}, 27:\penalty0 199--245, 1975.
\newblock \doi{10.4064/aa-27-1-199-245}.

\bibitem[Szemer{\'e}di and Trotter(1983)]{SzemerediTrotter1983}
Endre Szemer{\'e}di and William~T. Trotter.
\newblock Extremal problems in discrete geometry.
\newblock \emph{Combinatorica}, 3\penalty0 (3--4):\penalty0 381--392, 1983.
\newblock \doi{10.1007/BF02579194}.

\bibitem[Tao and Vu(2006)]{TaoVu2006}
Terence Tao and Van~H. Vu.
\newblock \emph{Additive Combinatorics}, volume 105 of \emph{Cambridge Studies
  in Advanced Mathematics}.
\newblock Cambridge University Press, Cambridge, 2006.
\newblock \doi{10.1017/CBO9780511755149}.

\bibitem[Tchebichef(1852)]{Chebyshev1852}
P.~Tchebichef.
\newblock M{\'e}moire sur les nombres premiers.
\newblock \emph{Journal de Math{\'e}matiques Pures et Appliqu{\'e}es},
  17:\penalty0 366--390, 1852.
\newblock URL \url{https://www.numdam.org/item/JMPA_1852_1_17__366_0/}.

\bibitem[Tidor(2026)]{Tidor2026}
Jonathan Tidor.
\newblock A structural theorem for tight {Szemer\'edi--Trotter} configurations.
\newblock Hexagon, identifier 2612.06239, 2026.
\newblock URL \url{https://hexagonmath.org/abs/2612.06239}.

\bibitem[Usta(2026)]{Usta2026}
Umit~Kaan Usta.
\newblock Improved bounds for the no-three-in-line problem in three-dimensional
  grids.
\newblock Hexagon, identifier 2612.03406, 2026.
\newblock URL \url{https://hexagonmath.org/abs/2612.03406}.

\bibitem[Varnavides(1959)]{Varnavides1959}
P.~Varnavides.
\newblock On certain sets of positive density.
\newblock \emph{Journal of the London Mathematical Society}, s1-34\penalty0
  (3):\penalty0 358--360, 1959.
\newblock \doi{10.1112/jlms/s1-34.3.358}.

\bibitem[Voutier(2026)]{Voutier2026}
Paul~M. Voutier.
\newblock On the {Guy--Kelly} conjecture for the no-three-in-line problem,
  2026.
\newblock URL \url{https://arxiv.org/abs/2603.00215}.

\bibitem[Watkins(2004)]{Watkins2004}
John~J. Watkins.
\newblock \emph{Across the Board: The Mathematics of Chessboard Problems}.
\newblock Princeton University Press, Princeton, NJ, 2004.
\newblock \doi{10.1515/9781400840922}.

\bibitem[Zhang et~al.(2026)Zhang, Zhuang, Wang, and
  Kaplan]{ZhangZhuangWangKaplan2026}
Luoning Zhang, Xu~Zhuang, Tianhao Wang, and Nathan Kaplan.
\newblock Geometry-aware {MCTS} for extremal problems in combinatorial
  geometry, 2026.
\newblock URL \url{https://arxiv.org/abs/2606.26399}.

\end{thebibliography}
\end{document}